\documentclass[11pt,letterpaper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\allowdisplaybreaks
\numberwithin{equation}{section}

\usepackage{enumitem}
\setlist[itemize]{topsep=4pt,itemsep=2pt,parsep=0pt,leftmargin=1.8em}
\setlist[enumerate]{topsep=4pt,itemsep=2pt,parsep=0pt,leftmargin=2em}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tabularx}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{subcaption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,shapes.geometric,fit,backgrounds}

\usepackage[dvipsnames]{xcolor}
\definecolor{DarkRed}{rgb}{0.55,0.10,0.10}
\definecolor{DarkBlue}{rgb}{0.10,0.10,0.55}
\definecolor{ForestGreen}{rgb}{0.13,0.45,0.13}
\definecolor{boxbg}{HTML}{F4F7FB}
\definecolor{accentbg}{HTML}{FDF4F2}
\definecolor{greenbg}{HTML}{F1F8F4}
\definecolor{warmbg}{HTML}{FFF8EB}

\usepackage{xurl}
\usepackage[
  colorlinks=true,
  linkcolor=DarkRed,
  citecolor=ForestGreen,
  urlcolor=DarkBlue,
  linktocpage=true,
  pagebackref=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  pdfauthor={Kun He, Wenjie Jian},
  pdftitle={Counterexamples to Luck's Torsion Approximation Conjectures on Closed Seven-Manifolds and Equivalence with Determinant Approximation}
]{hyperref}
\usepackage{bookmark}

\renewcommand*{\backref}[1]{}

\renewcommand*{\backrefalt}[4]{%
  \ifcase #1\relax\or
    \textcolor{gray}{\small (Cited on page~#2.)}%
  \else
    \textcolor{gray}{\small (Cited on pages~#2.)}%
  \fi
}

\usepackage[capitalize,nameinlink,noabbrev]{cleveref}

\usepackage{thmtools}
\usepackage{thm-restate}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\newtheorem{openproblem}[theorem]{Open Problem}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\crefname{claim}{Claim}{Claims}
\crefname{fact}{Fact}{Facts}
\crefname{openproblem}{Open Problem}{Open Problems}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\HH}{\mathbb{H}}

\newcommand{\calH}{\mathcal{H}}
\newcommand{\calL}{\mathcal{L}}
\newcommand{\calN}{\mathcal{N}}
\newcommand{\calT}{\mathcal{T}}
\newcommand{\calE}{\mathcal{E}}

\newcommand{\eps}{\varepsilon}
\newcommand{\id}{\mathrm{id}}

\newcommand{\an}{\mathrm{an}}
\newcommand{\topinv}{\mathrm{top}}
\newcommand{\Reinv}{\mathrm{Re}}

\newcommand{\met}{\mathrm{met}}
\newcommand{\sd}{\operatorname{sd}}
\newcommand{\cone}{\operatorname{cone}}
\newcommand{\lk}{\operatorname{lk}}
\newcommand{\St}{\operatorname{St}}
\newcommand{\Cone}{\operatorname{Cone}}
\newcommand{\Int}{\operatorname{Int}}
\newcommand{\Fix}{\operatorname{Fix}}

\DeclareMathOperator{\Tor}{Tor}

\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\covol}{covol}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\dvol}{dvol}

\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\spn}{span}

\newcommand{\detp}{\det\nolimits'}
\newcommand{\logp}{\log\nolimits'}
\newcommand{\detFK}{\det\nolimits^{(2)}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\norm}[1]{\left\lVert #1 \right\rVert}
\newcommand{\abs}[1]{\left\lvert #1 \right\rvert}
\newcommand{\ip}[2]{\left\langle #1, #2 \right\rangle}

\title{\large\bfseries Counterexamples to L\"uck's Torsion Approximation Conjectures on\\[2pt]
Closed Seven-Manifolds and Equivalence with Determinant Approximation}

\author{%
  Kun He\thanks{Renmin University of China. Email: \texttt{hekun2023@ruc.edu.cn}.}
  \and
  Wenjie Jian\thanks{Beijing Institute of Technology. Email: \texttt{1120233310@bit.edu.cn}.}%
}
\date{}

\begin{document}

\pagenumbering{roman}
\maketitle

\begin{abstract}
L\"uck (2016) conjectured that along any normal residual chain of finite covers of a closed Riemannian manifold, normalized analytic torsion (Conjecture~8.2), topological torsion (Conjecture~8.3), and, for $L^2$-acyclic covers, integral homology torsion (Conjecture~8.9) converge to the corresponding $L^2$-torsion.
For every integer $m \ge 2$, we unconditionally construct an $L^2$-acyclic closed, connected, oriented, smooth $7$-manifold $M$ with $\pi_1(M) \cong H_3(\mathbb{Z})$ whose dyadic principal congruence covers oscillate by parity: normalized $H_2$-torsion converges to $\frac{11}{15}\log m$ along even levels and $\frac{3}{5}\log m$ along odd levels, while normalized integral, analytic, and metric topological torsions converge to twice these limits, simultaneously refuting Conjectures~8.2, 8.3, and~8.9.
Because $M$ is not aspherical, L\"uck's conjecture for closed aspherical manifolds (Conjecture~11.1(5)) remains open.
Our algebraic input is an explicit element of $\mathbb{Z}[H_3(\mathbb{Z})]$ whose reduced singular-value determinants and integer-cokernel torsions exhibit exact parity oscillation along a single $2$-adic congruence tower.
On the analytic side, a two-sided operator-logarithm sandwich built from local harmonic upper approximants proves convergence of the de~Rham metric regulator along every Farber sequence without $L^2$-acyclicity, unconditionally resolving L\"uck's Remark~8.6.
Coupled with a local-homology flag-chain splitting of smooth thickening boundaries and spectral minimax invariance, this yields an unconditional equivalence between rational determinant approximation and analytic or topological torsion approximation on closed oriented $7$-manifolds.
\end{abstract}

\clearpage
\setcounter{tocdepth}{2}
\tableofcontents
\clearpage
\pagenumbering{arabic}
\setcounter{page}{1}

\section{Introduction}\label{sec:intro}

A central theme in the theory of $L^2$-invariants is whether invariants of an infinite regular covering $\bar{X} \to X$ with deck transformation group $G$ can be recovered as normalized limits of classical invariants of finite-sheeted intermediate coverings $X_i = G_i \backslash \bar{X}$ along a descending chain $G = G_0 \ge G_1 \ge G_2 \ge \cdots$ of finite-index normal subgroups of $G$ with $\bigcap_{i \ge 0} G_i = \{1\}$.
For $L^2$-Betti numbers, L\"uck's Approximation Theorem~\cite{Lueck94} settled this question affirmatively for all residually finite groups, and subsequent work by Farber~\cite{Farber98}, Schick~\cite{Schick01}, and Elek--Szab\'o~\cite{ElekSzabo05} extended it to general Farber sequences and sofic approximations.

For torsion invariants, however, the picture is far more delicate because Fuglede--Kadison determinants~\cite{FugledeKadison52} and analytic or Reidemeister torsion~\cite{RaySinger71,Mueller78,Cheeger79,Lott92,Mathai92,CareyMathai92,BFKM96} are sensitive to arbitrarily small positive eigenvalues of combinatorial and Hodge Laplacians.
In his landmark survey, L\"uck~\cite{Lueck16} formulated a cohesive hierarchy of torsion approximation conjectures for a residually finite group $G$ and a normal residual chain $(G_i)_{i \ge 0}$, linking group-ring determinants to geometric and homological torsion on manifolds.
Specifically, for a closed connected oriented Riemannian manifold $M$ with a regular $G$-covering $\bar{M} \to M$ and finite intermediate coverings $M_i = G_i \backslash \bar{M}$ equipped with the lifted metric, L\"uck posed the following conjectures (here $\log T_{\an}$ and $\log T_{\topinv}$ denote the logarithms of Ray--Singer analytic torsion and metrically normalized Reidemeister torsion, $\rho^{(2)}_{\an}$ and $\rho^{(2)}_{\topinv}$ their $L^2$-counterparts, and $\rho^{\Z}(Y) := \sum_{j \ge 0} (-1)^j \log\abs{\Tor_{\Z} H_j(Y;\Z)}$ the alternating integral homology torsion; see \Cref{sec:prelim} for exact conventions).

\begin{conjecture}[{\cite[Conjectures~8.2 and~8.3]{Lueck16}}]\label{conj:lueck-an-top}
For every closed Riemannian manifold $M$ equipped with a regular $G$-covering $\bar{M} \to M$ and every normal residual chain $(G_i)_{i \ge 0}$ of $G$,
\[
  \rho^{(2)}_{\an}(\bar{M}; \calN(G)) = \lim_{i \to \infty} \frac{\log T_{\an}(M_i)}{[G : G_i]}
  \qquad\text{and}\qquad
  \rho^{(2)}_{\topinv}(\bar{M}; \calN(G)) = \lim_{i \to \infty} \frac{\log T_{\topinv}(M_i)}{[G : G_i]}.
\]
\end{conjecture}

\begin{conjecture}[{\cite[Conjecture~8.9]{Lueck16}}]\label{conj:lueck-int}
For every finite connected CW complex $X$ equipped with an $L^2$-acyclic regular $G$-covering $\bar{X} \to X$ (that is, $b_j^{(2)}(\bar{X}; \calN(G)) = 0$ for all $j \ge 0$) and every normal residual chain $(G_i)_{i \ge 0}$ of $G$,
\[
  \rho^{(2)}_{\topinv}(\bar{X}; \calN(G)) = \lim_{i \to \infty} \frac{\rho^{\Z}(X_i)}{[G : G_i]}.
\]
\end{conjecture}

To connect these geometric conjectures to group-ring algebra, L\"uck~\cite[Theorem~8.5]{Lueck16} proved that if $G$ satisfies the algebraic Determinant Approximation Conjecture~\cite[Conjecture~7.1]{Lueck16} for all rectangular matrices over $\Q G$ along $(G_i)$, then \Cref{conj:lueck-an-top} holds for every closed Riemannian manifold $M$ whose $G$-covering $\bar{M}$ is $L^2$-acyclic.
In \cite[Remark~8.6]{Lueck16}, L\"uck highlighted the $L^2$-acyclicity assumption as an open technical obstacle: while $L^2$-acyclicity is not demanded in \Cref{conj:lueck-an-top}, his proof via the de~Rham isomorphism broke down whenever $b_j^{(2)}(\bar{M}; \calN(G)) \neq 0$, and he asked whether this hypothesis could be removed.

Very recently, Kammeyer~\cite{Kammeyer26} disproved the algebraic Determinant Approximation Conjecture for the discrete Heisenberg group $H_3(\Z)$ by showing that the single group-ring element $1 - 2a + 2b \in \Z[H_3(\Z)]$ has Fuglede--Kadison determinant $2$, whereas along the $3$-adic principal congruence chain $\ker(H_3(\Z) \to H_3(\Z/3^i\Z))$ its reduced determinants satisfy $\limsup \le \sqrt[3]{5} < 2$.
Yet an algebraic determinant discrepancy on a single group-ring element does not directly yield a closed manifold refuting \Cref{conj:lueck-an-top} or \Cref{conj:lueck-int}: lifting an algebraic defect into a closed oriented manifold requires embedding the differential cleanly inside the cellular chain complex without canceling the torsion anomaly under Poincar\'e duality, controlling both the non-local de~Rham metric regulator and integer-kernel covolumes, and maintaining $L^2$-acyclicity of the universal cover.

\subsection{Our Results}\label{subsec:results}

In this paper, we resolve both sides of this geometric-analytic interface completely and unconditionally.
All results below are self-contained modulo three classical theorems (the Burghelea--Friedlander--Kappeler--McDonald torsion identity~\cite{BFKM96}, Wall's smooth thickening theorem~\cite{Wall66,BokorEtAl21}, and smooth triangulations of compact manifolds with boundary~\cite{Whitehead40,Martelli16}); in particular, no Diophantine or number-theoretic conjectures are invoked.

Our first main theorem gives an explicit family of $L^2$-acyclic closed, connected, oriented, smooth $7$-manifolds simultaneously refuting \Cref{conj:lueck-an-top} and \Cref{conj:lueck-int} along a single fixed-prime principal congruence tower, not merely by a strict inequality against the $L^2$-torsion, but by persistent parity oscillation preventing convergence to any limit.

\begin{restatable}[Closed $7$-Manifold Counterexample to L\"uck's Conjectures~8.2, 8.3, and~8.9]{theorem}{thmmain}\label{thm:main}
Let $G = H_3(\Z)$ be the discrete $3 \times 3$ integral Heisenberg group, set $G_0 := G$, and for every integer $a \ge 1$ set $n := 2^a$ and $G_a := \ker\bigl(G \to H_3(\Z/n\Z)\bigr)$, so that $(G_a)_{a \ge 0}$ is a normal residual chain of $G$ with $[G : G_a] = n^3$.
For every integer $m \ge 2$, there exists a closed, connected, oriented, smooth $7$-manifold $M$ with $\pi_1(M) \cong G$ whose universal cover $\widetilde{M}$ is $L^2$-acyclic ($b_j^{(2)}(\widetilde{M}; \calN(G)) = 0$ for all $j \ge 0$) and of determinant class, such that the finite regular covers $M_a := G_a \backslash \widetilde{M}$ satisfy all of the following:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Second-homology torsion oscillation:}
  \[
    \lim_{k \to \infty} \frac{\log\abs{\Tor_{\Z} H_2(M_{2k}; \Z)}}{2^{6k}} = \frac{11}{15}\log m,
    \qquad
    \lim_{k \to \infty} \frac{\log\abs{\Tor_{\Z} H_2(M_{2k+1}; \Z)}}{2^{6k+3}} = \frac{3}{5}\log m.
  \]
  \item \emph{Integral homology torsion oscillation:}
  \[
    \lim_{k \to \infty} \frac{\rho^{\Z}(M_{2k})}{2^{6k}} = \frac{22}{15}\log m,
    \qquad
    \lim_{k \to \infty} \frac{\rho^{\Z}(M_{2k+1})}{2^{6k+3}} = \frac{6}{5}\log m.
  \]
  \item \emph{Analytic and metric topological torsion oscillation:} For any fixed Riemannian metric on $M$ lifted to each $M_a$, both $n^{-3}\log T_{\an}(M_a)$ and $n^{-3}\log T_{\topinv}(M_a)$ converge along the even and odd subsequences to
  \begin{align*}
    \lim_{k \to \infty} \frac{\log T_{\an}(M_{2k})}{2^{6k}}
    &= \lim_{k \to \infty} \frac{\log T_{\topinv}(M_{2k})}{2^{6k}}
     = \frac{22}{15}\log m, \\
    \lim_{k \to \infty} \frac{\log T_{\an}(M_{2k+1})}{2^{6k+3}}
    &= \lim_{k \to \infty} \frac{\log T_{\topinv}(M_{2k+1})}{2^{6k+3}}
     = \frac{6}{5}\log m,
  \end{align*}
  so the even-minus-odd limit difference is $\frac{4}{15}\log m > 0$.
\end{enumerate}
In particular, none of the four normalized sequences $n^{-3}\log\abs{\Tor_{\Z} H_2(M_a; \Z)}$, $n^{-3}\rho^{\Z}(M_a)$, $n^{-3}\log T_{\an}(M_a)$, or $n^{-3}\log T_{\topinv}(M_a)$ converges as $a \to \infty$, refuting \cite[Conjectures~8.2, 8.3, and~8.9]{Lueck16} simultaneously on closed oriented smooth manifolds.
\end{restatable}

\paragraph{Strict scope boundary: non-asphericity.}
We emphasize that the closed $7$-manifold $M$ in \Cref{thm:main} is \emph{not aspherical}.
Indeed, its fundamental group $G = H_3(\Z)$ is the fundamental group of the closed aspherical $3$-dimensional Heisenberg nilmanifold $N = H_3(\Z) \backslash H_3(\R)$; if $M$ were aspherical, then $M$ and $N$ would be homotopy equivalent, contradicting $H_7(M; \Z) \cong \Z \neq 0 = H_7(N; \Z)$.
Consequently, \Cref{thm:main} does \emph{not} bear on L\"uck's specialized conjecture for closed \emph{aspherical} manifolds~\cite[Conjecture~11.1(5)]{Lueck16}, which remains completely open (see \Cref{sec:concluding}).

\begin{remark}[Comparison with the true $L^2$-torsion]\label{rem:true-l2-torsion}
Although non-convergence alone refutes Conjectures~8.2, 8.3, and~8.9 without computing the $L^2$-torsion of $\widetilde{M}$, the true value is in fact $\rho^{(2)}_{\an}(\widetilde{M}; \calN(G)) = \rho^{(2)}_{\topinv}(\widetilde{M}; \calN(G)) = 2\log m$.
Indeed, the nilmanifold $N = H_3(\Z)\backslash H_3(\R)$ admits a free $S^1$-action by central translations whose orbit generates the infinite cyclic center of $H_3(\Z)$, so $\rho^{(2)}(\widetilde{N}; \calN(G)) = 0$ by~\cite[Theorem~3.105]{Lueck02}.
By $L^2$-acyclicity of $\widetilde{M}$, \Cref{thm:bfkm}\textup{(iii)} eliminates the metric volume term, while \Cref{thm:splitting} together with \Cref{prop:chain-homotopy-finite}\textup{(ii)} and \Cref{prop:error-invariance} yields $\rho^{(2)}_{\an}(\widetilde{M}; \calN(G)) = 2\rho^{(2)}(\widetilde{K}; \calN(G)) = 2\log\detFK_{\calN(G)}(A)$.
Because $x$, $t$, and $x^3 z^{-1}$ each have infinite order in $H_3(\Z)$, the three factors $1 - x$, $m - t$, and $1 - x^3 z^{-1}$ of $A$ are weak isomorphisms on $\ell^2(G)$ (non-zero-divisors in $\calN(G)$) whose Fuglede--Kadison log-determinants equal the logarithmic Mahler measures $0$, $\log m$, and $0$ respectively; multiplicativity on weak isomorphisms therefore gives $\rho^{(2)}_{\an}(\widetilde{M}; \calN(G)) = 2\log m$.
Thus both parity limits $\frac{22}{15}\log m$ and $\frac{6}{5}\log m$ also fall strictly short of the $L^2$-torsion.
This remark is not used in any proof below.
\end{remark}

Our second main theorem establishes a complete structural equivalence between rational matrix determinant approximation and analytic or metric topological torsion approximation on closed oriented $7$-manifolds, removing the $L^2$-acyclicity hypothesis from L\"uck's Theorem~8.5~\cite[Remark~8.6]{Lueck16} and extending it to arbitrary (not necessarily transitive) Farber sequences.
Recall that a sequence $(X_i)_{i \ge 1}$ of nonempty finite left $G$-sets is a \emph{Farber sequence} if $\abs{\Fix_{X_i}(g)} / \abs{X_i} \to 0$ as $i \to \infty$ for every $g \in G \setminus \{1\}$; for a regular $G$-covering $\bar{M} \to M$, the associated finite covering is $M_i := G \backslash (X_i \times \bar{M})$ (allowed to be disconnected), of total degree $\abs{X_i}$.
For a matrix $A \in M_{p \times q}(\Q G)$, let $\calL_i(A)$ denote $\abs{X_i}^{-1}\log\detp(A_{V_i})$ on $V_i = \ell^2(X_i)$ and $\calL_G(A) := \log\detFK_{\calN(G)}(A_{V_\infty})$ on $V_\infty = \ell^2(G)$ (see \Cref{sec:prelim}).

\begin{restatable}[Equivalence with Determinant Approximation Without $L^2$-Acyclicity]{theorem}{thmequiv}\label{thm:equiv}
Let $G$ be a finitely generated discrete group and let $(X_i)_{i \ge 1}$ be a Farber sequence of nonempty finite left $G$-sets.
The following assertions are equivalent (with no $L^2$-acyclicity assumption on the coverings and no transitivity assumption on $X_i$):
\begin{enumerate}[label=\textup{(\roman*)}]
  \item For every $p, q \ge 1$ and every matrix $A \in M_{p \times q}(\Q G)$,
  \[
    \lim_{i \to \infty} \calL_i(A) = \calL_G(A).
  \]
  \item For every closed, connected, oriented Riemannian manifold $M$ and every epimorphism $\pi_1(M) \twoheadrightarrow G$, the regular $G$-cover $\bar{M}$ is of determinant class and
  \[
    \lim_{i \to \infty} \frac{\log T_{\an}(M_i)}{\abs{X_i}} = \rho^{(2)}_{\an}(\bar{M}; \calN(G)).
  \]
  \item Assertion \textup{(ii)} holds restricted to closed, connected, oriented, smooth $7$-manifolds $M$.
\end{enumerate}
In \textup{(ii)} and \textup{(iii)}, analytic torsion may be replaced equivalently by metrically normalized topological torsion ($\log T_{\topinv}(M_i)$ and $\rho^{(2)}_{\topinv}(\bar{M}; \calN(G))$).
Moreover, if $G$ is finitely presented, then \textup{(iii)} may be restricted further to closed, connected, oriented, smooth $7$-manifolds $M$ with $\pi_1(M) \cong G$ and their universal covers $\bar{M} = \widetilde{M}$.
\end{restatable}

In particular, the implication $\textup{(i)} \Rightarrow \textup{(ii)}$ (already established at the triangulation level in \Cref{cor:cellular-reduction}) unconditionally answers \cite[Remark~8.6]{Lueck16} in the affirmative by removing the $L^2$-acyclicity assumption from \cite[Theorem~8.5]{Lueck16}.
Conversely, $\textup{(iii)} \Rightarrow \textup{(i)}$ shows that dimension seven is already a universal geometric testbed for determinant approximation: every failure of rational determinant approximation for any finitely generated (or finitely presented) group is witnessed by analytic and topological torsion on closed oriented $7$-manifolds.

Finally, the algebraic engine underlying \Cref{thm:main} is of independent interest and applies equally to $\SL_k(\Z)$ for every $k \ge 3$.

\begin{restatable}[Dyadic Parity Oscillation in $H_3(\Z)$ and $\SL_k(\Z)$]{theorem}{thmheisenberg}\label{thm:heisenberg}
Let $G = H_3(\Z)$ or $G = \SL_k(\Z)$ ($k \ge 3$, with $H_3(\Z)$ embedded in the upper-left $3 \times 3$ block), and set
\[
  t := I + E_{12}, \qquad x := I + E_{23}, \qquad z := I - E_{13} \in G.
\]
For each integer $a \ge 1$, let $n := 2^a$ and let $U_n$ denote the image of $G$ under reduction modulo $n$.
Fix an integer $m \ge 2$ and define
\[
  A := (1 - x^3 z^{-1})(m - t)(1 - x) \in \Z G.
\]
Write $L_A$ for left multiplication by $A$ on $\C[U_n]$ (resp.\ $\Z[U_n]$), and set
\[
  \calL_n := \frac{\log\detp(L_A)}{\abs{U_n}},
  \qquad
  \calT_n := \frac{\log\abs{\Tor_{\Z} \coker(L_A : \Z[U_n] \to \Z[U_n])}}{\abs{U_n}}.
\]
Let $J_d \in \{1, \dots, d\}$ denote the unique solution to $3 J_d \equiv 1 \pmod{d}$ for $d \mid n$ (with $J_1 = 1$), and put $\Theta(n) := n^{-2} \sum_{d \mid n} d \varphi(d)$.
Then for every $a \ge 1$,
\begin{equation}\label{eq:heisenberg-exact}
  \calL_n = \frac{2\log n}{n}
    + \bigl(1 - \Theta(n)\bigr)\frac{\log(m^n - 1)}{n}
    + \frac{\log m}{n^2} \sum_{d \mid n} \varphi(d)(J_d - 1),
  \qquad
  \calT_n = \calL_n - \frac{\log n}{n}.
\end{equation}
Consequently, along the single fixed-prime normal residual chain $\ker(G \to U_{2^a})$, both sequences $(\calL_{2^a})_{a \ge 1}$ and $(\calT_{2^a})_{a \ge 1}$ oscillate between two distinct finite limits:
\[
  \lim_{k \to \infty} \calL_{2^{2k}} = \lim_{k \to \infty} \calT_{2^{2k}} = \frac{11}{15}\log m,
  \qquad
  \lim_{k \to \infty} \calL_{2^{2k+1}} = \lim_{k \to \infty} \calT_{2^{2k+1}} = \frac{3}{5}\log m.
\]
\end{restatable}

Note that \Cref{thm:heisenberg} concerns the cokernel of $L_A$ on the finite quotients $\Z[U_n]$, and makes no claim about the homology torsion growth of the congruence subgroups $\ker(\SL_k(\Z) \to \SL_k(\Z/2^a\Z))$ themselves.

\subsection{Technical Overview}\label{subsec:overview}

We now give a self-contained overview of the proof architecture, emphasizing the concrete obstructions that stop naive attempts and the four mechanisms we introduce to overcome them (summarized in \Cref{fig:architecture}).

\paragraph{Starting point and warm-up.}
Suppose we have an element $A \in \Z G$ whose reduced singular-value determinants $\calL_i(A)$ fail to converge along a residual chain $(G_i)$.
To promote $A$ from an algebraic matrix to a closed manifold, a natural warm-up starts with a finite connected base CW complex $K_0$ having an epimorphism $\pi_1(K_0) \twoheadrightarrow G$ (for \Cref{thm:main}, the closed Heisenberg $3$-nilmanifold $N = H_3(\Z)\backslash H_3(\R)$), wedges a $2$-sphere at the basepoint, and attaches a $3$-cell whose lifted boundary is $A$ times the new $2$-sphere.
This produces a finite $3$-dimensional CW complex $K$ with $\pi_1(K) \cong \pi_1(K_0)$ whose cellular chain complex splits as
\[
  C(\bar{K}) = C(\bar{K}_0) \oplus \bigl(0 \to \Z G \xrightarrow{\;A\;} \Z G \to 0\bigr)
\]
in degrees $3 \to 2$.
To replace the $3$-complex $K$ by a closed oriented smooth manifold $M$ without altering $\pi_1$, one thickens $K$ to a compact oriented smooth $k$-manifold $W$ with boundary $M = \partial W$ ($k \ge \max(6, 2\dim K + 2)$, hence $k = 8$ and $\dim M = 7$).
By Poincar\'e--Lefschetz duality and the degree gap $k - 3 = 5 > 3$, one expects $C(\bar{M}) \simeq C(\bar{K}) \oplus C(\bar{K})^{7-*}$.
Because $\dim M = 7$ is odd, the dual differential $A^*$ sits in degree $5 \to 4$, which carries the \emph{same} alternating sign $(-1)^{5+1} = (-1)^{3+1} = +1$ in torsion.
Thus the boundary manifold should \emph{double} the torsion anomaly of $K$ rather than cancel it.

\paragraph{Why naive approaches break down: three concrete barriers.}
Turning this geometric blueprint into rigorous proofs of \Cref{thm:main,thm:equiv} runs into three substantive obstacles:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Non-local de~Rham regulators without $L^2$-acyclicity (the Remark~8.6 barrier).}
  By the Burghelea--Friedlander--Kappeler--McDonald theorem~\cite{BFKM96}, analytic torsion $\log T_{\an}(M_i)$ equals combinatorial torsion $T(M_i)$ of a smooth triangulation plus a metric volume regulator
  \[
    \log T_{\met}(M_i) = \frac{1}{2}\sum_{j=0}^{d} (-1)^j \Tr_{\im Q_{j,V_i}} \log(\theta_{j,V_i}^* \theta_{j,V_i}),
  \]
  where $\theta_{j,V}$ is the inverse of the projected de~Rham integration isomorphism $I_{j,V} = Q_{j,V}\Int_j|_{\im P_{j,V}}$ from $L^2$-harmonic forms to combinatorial harmonic cochains.
  When $b_j^{(2)}(\bar{M}) = 0$, uniform norm bounds on $I_{j,V_i}$ and $\theta_{j,V_i}$ suffice because $\dim(\im Q_{j,V_i}) / \abs{X_i} \to 0$~\cite[Section~16]{Lueck16}.
  Without $L^2$-acyclicity, $\dim(\im Q_{j,V_i}) / \abs{X_i}$ stays bounded away from zero, and $P_{j,V}$ is a \emph{non-local} projection onto the kernel of the unbounded elliptic Hodge Laplacian $\Delta_j$, so its traces cannot be evaluated directly by group-ring moments.
  \item \emph{Chain-homotopy changes and triangulation links.}
  Comparing $C(\bar{M})$ (for a smooth triangulation of $M = \partial W$) with $C(\bar{K}) \oplus C(\bar{K})^{7-*}$ requires two distinct controls: first, an explicit $\Z G$-chain homotopy equivalence $C(\bar{W}, \bar{M}) \simeq C(\bar{W})^{k-*}$ that avoids assuming links of a smooth triangulation are homeomorphic to spheres; second, proving that changing a $\Z G$-chain-homotopy model neither destroys convergence of the determinant approximation error (for \Cref{thm:equiv}, where individual determinants need not converge) nor contaminates the finite-level torsion oscillation (for \Cref{thm:main}).
  \item \emph{Kernel-covolume cancellation and genuine oscillation.}
  For a singular matrix $L_A$ on $\Z[U_n]$, the integer cokernel torsion order $\abs{\Tor_{\Z}\coker(L_A)}$ equals $\detp(L_A)$ divided by $\covol(\ker_{\Z} L_A)\cdot\covol(\ker_{\Z} L_A^\top)$.
  If the integer kernels are complicated or grow comparably to $\detp(L_A)$, the integral torsion anomaly can differ unpredictably from the singular-value determinant.
  Moreover, Kammeyer's element $1 - 2a + 2b$ gives an upper bound $\limsup \le \sqrt[3]{5} < 2$ along $3^a$, whereas refuting convergence itself (without computing the background $L^2$-torsion) demands an element whose finite-quotient values genuinely \emph{oscillate} along a single fixed-prime tower while keeping its kernel dimension $o(\abs{U_n})$ so that $M$ remains $L^2$-acyclic.
\end{enumerate}

\paragraph{Key Mechanism 1: The Dyadic Parity Oscillator (\Cref{sec:heisenberg}).}
We introduce $A = (1 - x^3 z^{-1})(m - t)(1 - x) \in \Z[H_3(\Z)]$ along the $2$-adic congruence tower $U_n = H_3(\Z/2^a\Z)$.
Diagonalizing the abelian normal subgroup $B = \langle x, z \rangle \cong (\Z/n\Z)^2$ decomposes $\C[U_n]$ orthogonally into $n^2$ cyclic shift blocks of size $n$, parametrized by characters $(\eta, \omega) \in \mu_n^2$, on which $L_A$ takes the factored form $\diag(1 - \eta^3\omega^{3j-1})(mI - T)\diag(1 - \eta\omega^j)$.
Let $d = \ord(\omega) \mid 2^a$.
When $\eta \notin \mu_d$, both diagonal factors are invertible and the block contributes $m^n - 1$ times the diagonal product.
When $\eta \in \mu_d$, each period of length $d$ loses column $j \equiv 0 \pmod{d}$ and row $j \equiv J_d \pmod{d}$, where $3 J_d \equiv 1 \pmod{d}$.
Strikingly, the remaining $(n - n/d) \times (n - n/d)$ submatrix of $mI - T$ has a \emph{unique} nonzero permutation matching: rows $1, \dots, J_d - 1$ are forced onto the diagonal entry $m$, and columns $J_d, \dots, d - 1$ are forced onto the subdiagonal entry $-1$ (see \Cref{fig:matching}).
Because $J_{2^h} = (1 + c_h 2^h)/3$ alternates with $c_h = 2$ (even $h$) and $c_h = 1$ (odd $h$), summing over $d \mid 2^a$ creates a geometric series with parity-dependent leading term, driving $\calL_{2^a}$ to $\frac{11}{15}\log m$ (even $a$) and $\frac{3}{5}\log m$ (odd $a$).
Furthermore, invertibility of the reduced submatrix forces $\ker_{\Z}(L_A) = \ker_{\Z}(L_{1-x})$ and $\ker_{\Z}(L_A^\top) = \ker_{\Z}(L_{1 - x^3 z^{-1}}^\top)$ to be orthogonal coset-indicator lattices of rank $n^2$ and covolume $n^{n^2/2}$ each.
Hence $\calT_n = \calL_n - n^{-1}\log n$ exactly, and $\dim\ker(L_A) = n^2 = O(\abs{U_n}^{2/3})$ guarantees $L^2$-acyclicity.

\paragraph{Key Mechanism 2: Local-Homology Flag Splitting (\Cref{sec:thickening}).}
To split $C(\bar{M}) \simeq C(\bar{K}) \oplus C(\bar{K})^{k-1-*}$ for a smooth triangulation $(T, T_0)$ of a compact oriented smooth $k$-thickening $(W, M)$ without assuming links are spheres, we compute the reduced homology of every interior link $L$ (a homology $(k - j - 1)$-sphere) and boundary link pair $(L, L_0)$ ($\Z$-acyclic $L$, homology $(k - j - 2)$-sphere $L_0$) directly from Euclidean and half-space local homology.
We then define an explicit equivariant flag-chain map $D : C(\bar{W})^{k-*} \to C_*(\sd\bar{T}, \sd\bar{T}_0)$ weighted by products of incidence numbers.
Filtering by minimal-simplex codimension reduces the proof that $D$ is a quasi-isomorphism to checking that $D(\sigma)$ is a primitive top-degree cycle in $H_{k-j}(F_{k-j}/F_{k-j-1}; \Z) \cong \Z$, which holds immediately because every complete flag carries coefficient $\pm 1$.
Since $C(\bar{K})$ and $C(\bar{K})^{k-*}$ have disjoint degree supports when $k \ge 2r + 2$, the mapping cone of $C(\bar{W}) \to C(\bar{W}, \bar{M})$ splits directly into $C(\bar{K}) \oplus C(\bar{K})^{k-1-*}$.

\paragraph{Key Mechanism 3: The Two-Sided Operator-Logarithm Sandwich (\Cref{sec:regulator}).}
To prove convergence of $\log T_{\met}(M_i)/\abs{X_i}$ along any Farber sequence without $L^2$-acyclicity, we express both directions of the de~Rham isomorphism on $\calH_V \cong \calH \otimes V$ via fixed finite sums of tensor-product operators $T \otimes L_g$: a flow-averaged $L^2$-bounded integration map $A_V : \calH_V \to V^l$ satisfying $I_V = Q_V A_V|_{\im P_V}$, and a smooth partition-of-unity Whitney map $W_V : V^l \to \calH_V$ satisfying $\theta_V = I_V^{-1} = P_V W_V|_{\im Q_V}$.
On $V^l$, the positive invertible operators
\[
  B_V := (I - Q_V) + Q_V W_V^* P_V W_V Q_V,
  \qquad
  C_V := (I - Q_V) + Q_V A_V P_V A_V^* Q_V
\]
are exact inverses ($C_V = B_V^{-1}$, hence $\log C_V = -\log B_V$) with uniform spectral bounds $[c, C_0] \subset (0, \infty)$.
Next, from countable $H^1$-dense families of compactly supported scalar test forms on strongly geodesically convex balls, we build finite-sum positive contractions $D_{r,V} = (I - K_{r,V})^r$ satisfying $D_{r,V} \ge P_V$ and $D_{r,V} \to P_V$ strongly as $r \to \infty$.
Replacing $P_V$ by $D_{r,V}$ gives upper approximants $B_{r,V} \ge B_V$ and $C_{r,V} \ge C_V$ built purely from $Q_V$ and fixed $\C G$-matrices.
Because integer Laplacians have uniform spectral decay near zero, every trace moment involving $Q_V$ and $\C G$-matrices converges along $(X_i)$, so $\tau_{V_i}(\log B_{r,V_i}) \to \tau_{V_\infty}(\log B_{r,V_\infty})$.
By operator monotonicity of $\log$, this yields $\limsup_i \tau_{V_i}(\log B_{V_i}) \le \tau_{V_\infty}(\log B_{V_\infty})$, while the identical upper bound for $C_V = B_V^{-1}$ supplies the matching lower bound $\liminf_i \tau_{V_i}(\log B_{V_i}) \ge \tau_{V_\infty}(\log B_{V_\infty})$.

\paragraph{Key Mechanism 4: Doubling Transfer and Spectral Minimax Invariance (\Cref{sec:counterexample,sec:equivalence}).}
To control changes of chain-homotopy model $F : C \xrightarrow{\sim} D$, we prove two complementary invariance theorems:
\begin{itemize}
  \item At the finite level (\Cref{prop:chain-homotopy-finite}), a lattice-covolume identity $T(C_i) = \sum_j (-1)^j (a_j - h_j)$ shows that $T(C_i) - T(D_i)$ equals $\frac{1}{2}\sum_j (-1)^j \Tr\log B_{j,i}$ for uniformly positive-definite harmonic transfer operators $B_{j,i}$; hence $(T(C_i) - T(D_i))/\abs{X_i}$ converges to a sequence-independent constant (which vanishes whenever $b_j(C_i)/\abs{X_i} \to 0$).
  Combined with \Cref{thm:splitting} and \Cref{thm:metric-convergence}, this yields the odd-dimensional doubling transfer (\Cref{prop:doubling}).
  Estimating $T(N_a) = O(\log n)$ on the Heisenberg nilmanifold $N$ via dual harmonic lattices and Hadamard's bound then completes \Cref{thm:main}.
  \item At the error level (\Cref{prop:error-invariance}), for \Cref{thm:equiv} we must compare approximation errors $E_i(C)$ and $E_i(D)$ without assuming either sequence converges.
  A Courant--Fischer minimax comparison shows that the small singular-value counting functions satisfy $N_{C,i}(t) \le N_{D,i}(ct)$ and $N_{D,i}(t) \le N_{C,i}(ct)$ for $0 < t \le t_0$, which bounds the difference of logarithmic truncation tails uniformly by $(\log c)\max(N_{C,i}(c\eps), N_{D,i}(c\eps)) = O(1/\abs{\log(c\eps)})$, proving $(\calL_i(\partial_{C,j}) - \calL_G(\partial_{C,j})) - (\calL_i(\partial_{D,j}) - \calL_G(\partial_{D,j})) \to 0$.
  Realizing any rectangular matrix $A \in M_{p \times q}(\Z G)$ by attaching $p$ copies of $S^2$ and $q$ copies of $D^3$ to a base complex $K_0$, thickening to dimension $8$, and clearing denominators yields \Cref{thm:equiv}.
\end{itemize}

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[
    >=Latex,
    node distance=0.85cm and 0.95cm,
    box/.style={draw=DarkBlue!70!black, rounded corners=3pt, fill=boxbg, align=center, inner sep=5pt, font=\footnotesize, minimum height=1.15cm},
    core/.style={draw=DarkRed!75!black, rounded corners=3pt, fill=accentbg, align=center, inner sep=5.5pt, font=\footnotesize\bfseries, minimum height=1.15cm},
    greenbox/.style={draw=ForestGreen!75!black, rounded corners=3pt, fill=greenbg, align=center, inner sep=5pt, font=\footnotesize, minimum height=1.15cm},
    warmbox/.style={draw=orange!75!black, rounded corners=3pt, fill=warmbg, align=center, inner sep=5pt, font=\footnotesize, minimum height=1.15cm},
    arr/.style={->, thick, draw=black!70, rounded corners=4pt}
  ]
    \node[warmbox, text width=3.5cm] (osc) {Dyadic Parity Oscillator\\(\Cref{thm:heisenberg}, \Cref{sec:heisenberg})};
    \node[box, text width=3.7cm, right=of osc] (split) {Local-Homology Flag Splitting\\(\Cref{thm:splitting}, \Cref{sec:thickening})};
    \node[greenbox, text width=3.9cm, right=of split] (sand) {Two-Sided Operator-Log Sandwich\\(\Cref{thm:metric-convergence,cor:cellular-reduction}, \Cref{sec:regulator})};

    \node[warmbox, text width=3.5cm, below=0.95cm of osc] (nil) {Heisenberg Nilmanifold\\$T(N_a) = O(\log n)$\\(\Cref{lem:nilmanifold})};
    \node[box, text width=3.7cm, below=0.95cm of split] (double) {Chain-Homotopy Transfer\\\& Odd Doubling\\(\Cref{prop:chain-homotopy-finite,prop:doubling})};
    \node[greenbox, text width=3.9cm, below=0.95cm of sand] (minimax) {Degreewise Spectral Minimax\\Error Invariance\\(\Cref{prop:error-invariance}, \Cref{sec:equivalence})};

    \node[core, text width=5.6cm, below=1.25cm of $(nil.south)!0.42!(double.south)$] (main) {\Cref{thm:main}: Closed $7$-Manifold Counterexample\\Refuting L\"uck Conjectures~8.2, 8.3, and~8.9\\(\Cref{sec:counterexample})};
    \node[core, text width=5.6cm, anchor=west] at ([xshift=0.6cm]main.east) (equiv) {\Cref{thm:equiv}: Equivalence with Determinant\\Approximation Without $L^2$-Acyclicity\\(\Cref{sec:equivalence})};

    \draw[arr] (osc.west) -- ++(-0.55, 0) |- (main.west);
    \draw[arr] (nil.south) -- (main.north -| nil.south);
    \draw[arr] (split.south) -- (double.north);
    \draw[arr] ([xshift=-1.45cm]sand.south) -- ++(0, -0.32) -| ([xshift=0.8cm]double.north);
    \draw[arr] ([xshift=-0.5cm]double.south) -- ++(0, -0.55) -| ([xshift=1.4cm]main.north);

    \coordinate (midgap) at ($(double.east)!0.5!(minimax.west)$);
    \draw[arr] ([xshift=1.35cm]split.south) -- ++(0, -0.58) -| (midgap) -- (equiv.north -| midgap);
    \draw[arr] (minimax.south) -- (equiv.north -| minimax.south);
    \draw[arr] (sand.east) -- ++(0.55, 0) |- (equiv.east);
  \end{tikzpicture}
  \caption{Dependency architecture of the paper. Blue modules handle geometric and homological chain transfers (\Cref{sec:thickening,sec:counterexample}); green modules supply the $L^2$-acyclicity-free analytic regulator convergence (\Cref{sec:regulator}, resolving \cite[Remark~8.6]{Lueck16}) and spectral error invariance (\Cref{sec:equivalence}); amber modules construct the explicit dyadic Heisenberg counterexample and nilmanifold background (\Cref{sec:heisenberg,sec:counterexample}). Both flagship results (\Cref{thm:main,thm:equiv}, red) are completely unconditional.}
  \label{fig:architecture}
\end{figure}

\subsection{Related Work}\label{subsec:related}

\paragraph{Analytic torsion, $L^2$-torsion, and the Cheeger--M\"uller--BFKM bridge.}
Ray and Singer~\cite{RaySinger71} introduced analytic torsion and conjectured its equality with Reidemeister torsion~\cite{Milnor66}, which was proved independently by M\"uller~\cite{Mueller78} and Cheeger~\cite{Cheeger79}.
In the $L^2$-setting, analytic and combinatorial $L^2$-torsions were introduced by Lott~\cite{Lott92}, Mathai~\cite{Mathai92}, and Carey--Mathai~\cite{CareyMathai92} (building on the zero-spectrum analysis of Dodziuk~\cite{Dodziuk77} and Gromov--Shubin~\cite{GromovShubin91}), and proved equal for arbitrary finite-type Hilbert modules of determinant class by Burghelea, Friedlander, Kappeler, and McDonald~\cite{BFKM96}.
For hyperbolic manifolds of finite volume, L\"uck and Schick~\cite{LueckSchick99} identified $L^2$-torsion with a dimensional multiple of hyperbolic volume.

\paragraph{Torsion growth and positive approximation regimes.}
The study of exponential growth of integral homology torsion in towers of finite covers was catalyzed by Silver--Williams~\cite{SilverWilliams02} (for $\Z^d$-covers of knots and links via Mahler measure), Raimbault~\cite{Raimbault12}, Bergeron--Venkatesh~\cite{BergeronVenkatesh13} (for arithmetic hyperbolic $3$-manifolds and locally symmetric spaces), L\"uck~\cite{Lueck13,Lueck16}, Ab\'ert--Bergeron--Biringer--Gelander--Nikolov--Raimbault--Samet~\cite{ABBGNR17}, and L\^e~\cite{Le18} (proving general upper bounds in terms of hyperbolic volume); see also the comprehensive monograph~\cite{Lueck02}, the textbook~\cite{Kammeyer19}, and the recent problem survey~\cite{KirsteinKremerLueck25}.
For $G = \Z$, determinant and integral torsion approximation hold unconditionally~\cite[Theorem~8.11(3)]{Lueck16}.

\paragraph{Determinant approximation counterexamples and virtually polycyclic groups.}
Kammeyer~\cite{Kammeyer26} recently disproved L\"uck's algebraic Determinant Approximation Conjecture (\cite[Conjecture~7.1]{Lueck16}) using $1 - 2a + 2b \in \Z[H_3(\Z)]$ along the $3$-adic congruence tower.
In companion work~\cite{HeJian26VPoly}, we refined Kammeyer's bound $\sqrt[3]{5}$ to the exact limit $2^{1/4}$, constructed elementary hyperbolic polycyclic counterexamples, and established a complete dichotomy for virtually polycyclic groups (whose positive direction for virtually abelian groups relies on an external varying-field $abc$ input).
By contrast, the present paper is \emph{completely unconditional}, focuses strictly on the manifold torsion conjectures (\cite[Conjectures~8.2, 8.3, 8.9 and Remark~8.6]{Lueck16}), introduces the dyadic parity oscillator $A = (1 - x^3 z^{-1})(m - t)(1 - x)$ yielding non-convergence along a single prime tower, removes $L^2$-acyclicity from the analytic-to-combinatorial bridge, and constructs closed oriented $7$-manifold counterexamples together with the exact dimensional equivalence (\Cref{tab:comparison}).

\begin{table}[htbp]
  \centering
  \small
  \begin{tabular}{@{}
    >{\raggedright\arraybackslash}p{3.0cm}
    >{\raggedright\arraybackslash}p{2.9cm}
    >{\raggedright\arraybackslash}p{2.65cm}
    >{\raggedright\arraybackslash}p{2.45cm}
    >{\raggedright\arraybackslash}p{3.15cm}@{}}
    \toprule
    \textbf{Result / Problem} & \textbf{Objects \& Scope} & \textbf{$L^2$-Acyclicity?} & \textbf{Dependencies} & \textbf{Outcome} \\
    \midrule
    L\"uck~\cite[Thm.~8.5]{Lueck16} & Closed $M$, Conj.~7.1 $\Rightarrow$ 8.2, 8.3 & Required (Rem.~8.6 asks to drop) & Unconditional & Conditional implication \\
    \addlinespace[3pt]
    Kammeyer~\cite{Kammeyer26} & $1 - 2a + 2b \in \Z[H_3(\Z)]$, $3^a$ chain & Algebraic ($1 \times 1$ matrix) & Unconditional & $\limsup \le \sqrt[3]{5} < 2$; disproves Conj.~7.1 \\
    \addlinespace[3pt]
    L\"uck~\cite[Conj.~11.1(5)]{Lueck16} & Closed \emph{aspherical} manifolds & Expected in odd dim. & --- & \textbf{Still open} \\
    \addlinespace[3pt]
    \textbf{\Cref{thm:main} (this paper)} & Closed oriented smooth $7$-manifold $M$, $\pi_1 M = H_3(\Z)$, $2^a$ chain & $L^2$-acyclic (not aspherical) & Unconditional & Parity oscillation; disproves Conj.~8.2, 8.3, 8.9 \\
    \addlinespace[3pt]
    \textbf{\Cref{thm:equiv} (this paper)} & Any f.g.\ $G$, Farber $(X_i)$, all closed $M$ / $7$-manifolds & \textbf{Not required} (resolves Rem.~8.6) & Unconditional & Exact equivalence with rational Conj.~7.1 \\
    \bottomrule
  \end{tabular}
  \caption{Comparison of the main results of this paper with prior milestones and remaining open conjectures in L\"uck's torsion approximation program.}
  \label{tab:comparison}
\end{table}

\subsection{Organization}\label{subsec:org}

In \Cref{sec:prelim}, we fix notation, verify sign conventions against~\cite{BFKM96,Lueck16}, recall the three classical inputs used in our proofs, and establish a short spectral convergence lemma for integer group-ring matrices along Farber sequences.
In \Cref{sec:heisenberg}, we prove \Cref{thm:heisenberg}.
In \Cref{sec:thickening}, we prove the smooth thickening boundary splitting (\Cref{thm:splitting}) via local homology and flag chains.
In \Cref{sec:regulator}, we construct the local finite-sum de~Rham maps and harmonic upper approximants to prove convergence of the metric volume regulator without $L^2$-acyclicity (\Cref{thm:metric-convergence,cor:cellular-reduction}).
In \Cref{sec:counterexample}, we present the top-down proof of \Cref{thm:main}, followed by the finite-level chain-homotopy transfer, doubling transfer, and Heisenberg nilmanifold estimates.
In \Cref{sec:equivalence}, we present the top-down proof of \Cref{thm:equiv} together with degreewise spectral minimax invariance.
We conclude in \Cref{sec:concluding} with remarks on the asphericity barrier and open problems.

\section{Preliminaries and Classical Inputs}\label{sec:prelim}

Throughout this paper, $\log$ denotes the natural logarithm, and every Hilbert space is taken over $\C$ (with real Euclidean spaces viewed as the real part of their complexifications).
We collect here the cross-section conventions, the three classical theorems invoked in our proofs, and one elementary spectral lemma used repeatedly across \Cref{sec:regulator,sec:counterexample,sec:equivalence}.

\subsection{Farber Sequences, Group-Ring Actions, and Torsion Conventions}\label{subsec:conventions}

Let $G$ be a discrete group.
A sequence $(X_i)_{i \ge 1}$ of nonempty finite left $G$-sets is a \emph{Farber sequence} if for every $g \in G \setminus \{1\}$,
\[
  \lim_{i \to \infty} \frac{\abs{\Fix_{X_i}(g)}}{\abs{X_i}} = 0,
  \qquad
  \Fix_{X_i}(g) := \{x \in X_i : gx = x\}.
\]
In particular, if $(G_i)_{i \ge 0}$ is a normal residual chain of $G$ (a descending chain of finite-index normal subgroups of $G$ with $\bigcap_{i \ge 0} G_i = \{1\}$), then $X_i := G/G_i$ is a transitive Farber sequence since $\Fix_{G/G_i}(g) = \varnothing$ as soon as $g \notin G_i$.

We set $V_i := \ell^2(X_i)$ with the unitary left permutation representation $L_g \delta_x = \delta_{gx}$, and $V_\infty := \ell^2(G)$ with the unitary left regular representation $L_g \delta_h = \delta_{gh}$.
The group von Neumann algebra $\calN(G)$ is generated by right translations $R_k \delta_h = \delta_{hk^{-1}}$ on $\ell^2(G)$ (commuting with all left-multiplication operators $L_g$, which therefore lie in $\mathrm{End}_{\calN(G)}(V_\infty)$), with canonical Hilbert $\calN(G)$-module trace $\tr_{\calN(G)}(T) = \ip{T \delta_1}{\delta_1}$.
For any integer $l \ge 1$, we write $\tau_{V_i}(T) := \abs{X_i}^{-1} \Tr(T)$ for $T \in \mathcal{B}(V_i^l)$ and $\tau_{V_\infty}(T) := \sum_{r=1}^l \ip{T(e_r \otimes \delta_1)}{e_r \otimes \delta_1}$ for $T \in \mathrm{End}_{\calN(G)}(V_\infty^l)$ (equivalently, operators on $V_\infty^l$ commuting with the diagonal right $G$-action).
Note that $\tau_V$ is normalized by $\abs{X_i}^{-1}$ (resp.\ the group trace) and \emph{not} divided by $l$, so $\tau_V(I_{V^l}) = l$.
For every $g \in G$, $\tau_{V_i}(L_g) = \abs{\Fix_{X_i}(g)} / \abs{X_i} \to \delta_{g,1} = \tau_{V_\infty}(L_g)$.

\paragraph{Regular $G$-coverings and cellular chains.}
Let $X$ be a finite connected CW complex equipped with an epimorphism $\pi_1(X) \twoheadrightarrow G$ and associated regular $G$-covering $\bar{X} \to X$, where $G$ acts freely and cocompactly on $\bar{X}$ on the left by deck transformations ($G \backslash \bar{X} = X$).
For any nonempty finite left $G$-set $X_i$, the associated finite covering is the quotient
\[
  X[X_i] := G \backslash (X_i \times \bar{X}),
\]
where $G$ acts diagonally on the left by $g \cdot (x, \tilde{p}) = (gx, g\tilde{p})$; we write $X_i$ or $M_i$ (resp.\ $M_a$) when clear from context.
Notice that $X[X_i]$ has total covering degree $\abs{X_i}$ over $X$ and is allowed to be disconnected when $X_i$ is not transitive; when $X_i = G/H$, $X[G/H] \cong H \backslash \bar{X}$ via $(1H, \tilde{p}) \mapsto H\tilde{p}$.

The cellular chain complex $C_*(\bar{X})$ is converted into a finite-rank based free \emph{right} $\Z G$-chain complex via $\sigma \cdot g := g^{-1}\sigma$ (choosing one oriented lift $\tilde{\sigma}$ per cell of $X$).
For any finite left $G$-set $X_i$, tensoring with the left $\Z G$-module $\Z[X_i]$ gives the canonical isomorphism of based free $\Z$-chain complexes
\[
  C_*(\bar{X}) \otimes_{\Z G} \Z[X_i] \cong C_*(X[X_i]),
\]
with orthonormal $\Z$-basis $\{\tilde{\sigma} \otimes \delta_x\}$.
If $C$ is a based free right $\Z G$-chain complex, its dual right $\Z G$-module in degree $j$ is $C^j := \Hom_{\Z G}(C_j, \Z G)$, made into a right $\Z G$-module via the canonical involution $\overline{\sum a_g g} := \sum a_g g^{-1}$ by setting $(\varphi \cdot g)(c) := g^{-1}\varphi(c)$.
For an integer $m$, the reversed dual complex $C^{m-*}$ has degree-$j$ module $C^{m-j}$ and differential $\partial^{m-*}_j : C^{m-j} \to C^{m-j+1}$ induced by $\partial_{m-j+1}^*$; upon tensoring with $\Z[X_i]$ (where $L_{g^{-1}} = L_g^\top$), the matrix of $\partial^{m-*}_j \otimes \id_{\Z[X_i]}$ is the transpose (up to any fixed per-degree sign convention) of $\partial_{m-j+1} \otimes \id_{\Z[X_i]}$.

\paragraph{Singular-value determinants and torsion invariants.}
For any finite-dimensional linear map $B$, let $\detp(B)$ denote the product of all positive singular values of $B$ (with the empty product equal to $1$).
For a matrix $A \in M_{p \times q}(\Q G)$ acting on $V^q \to V^p$ via left multiplication on coordinates (so an entry $\sum c_g g \in \Q G$ acts as $\sum c_g L_g$), let $\mu_{|A_V|}$ denote the spectral measure of $|A_V| := (A_V^* A_V)^{1/2}$ on $[0, \infty)$ with respect to $\tau_V$ (so $\mu_{|A_V|}([0, \infty)) = q$).
We set
\begin{align*}
  \calL_i(A) &:= \frac{\log\detp(A_{V_i})}{\abs{X_i}} = \int_{(0,\infty)} \log t \, d\mu_{|A_{V_i}|}(t), \\
  \calL_G(A) &:= \log\detFK_{\calN(G)}(A_{V_\infty}) = \int_{(0,\infty)} \log t \, d\mu_{|A_{V_\infty}|}(t),
\end{align*}
whenever the latter integral is finite (which holds for every group $G$ admitting a Farber sequence and every $A \in M_{p \times q}(\Q G)$, by clearing a positive integer denominator $N$ so that $NA \in M_{p \times q}(\Z G)$ and applying \Cref{lem:spectral} below).
For a bounded finite-rank based free $\Z$-chain complex $C_* = (C_j, \partial_j)$, we define its \emph{combinatorial logarithmic torsion} and \emph{integral homology torsion}~\cite[(11) and Definition~8.7]{Lueck16} by
\begin{equation}\label{eq:torsion-defs}
  T(C_*) := \sum_{j \ge 1} (-1)^{j+1} \log\detp(\partial_j),
  \qquad
  \rho^{\Z}(C_*) := \sum_{j \ge 0} (-1)^j \log\abs{\Tor_{\Z} H_j(C_*)}.
\end{equation}
If $\Delta_j := \partial_j^* \partial_j + \partial_{j+1} \partial_{j+1}^*$ denotes the combinatorial Laplacian in degree $j$ (equivalently the cochain Laplacian $\delta^j{}^* \delta^j + \delta^{j-1}\delta^{j-1}{}^*$ for $\delta^{j-1} := \partial_j^*$), then $\partial_j^* \partial_j$ and $\partial_{j+1}\partial_{j+1}^*$ act on mutually orthogonal subspaces because $\partial_j \partial_{j+1} = 0$.
Writing $\logp(\Delta_j)$ for the functional calculus of the function equal to $\log t$ for $t > 0$ and $0$ at $t = 0$ (with the convention $\partial_0 := 0$), we obtain the standard identity
\begin{align}
  \frac{1}{2}\sum_{j \ge 0} (-1)^{j+1} j \, \Tr\logp(\Delta_j)
  &= \sum_{j \ge 0} (-1)^{j+1} j \bigl(\log\detp(\partial_j) + \log\detp(\partial_{j+1})\bigr) \nonumber \\
  &= \sum_{j \ge 1} \bigl((-1)^{j+1} j + (-1)^j (j - 1)\bigr) \log\detp(\partial_j) \nonumber \\
  &= \sum_{j \ge 1} (-1)^{j+1} \log\detp(\partial_j)
   = T(C_*). \label{eq:laplacian-to-diff}
\end{align}
The exact same calculation with $\tau_{V_\infty}$ holds for any finite-rank based free $\Z G$-chain complex of determinant class, matching both~\cite[(12)]{Lueck16} and~\cite[(1.28) and (4.2)]{BFKM96} with identical signs.

\subsection{Collected Classical Inputs}\label{subsec:classical}

We record the three external theorems from the literature that our proofs use as black boxes.

Let $(M, g)$ be a closed, connected, oriented Riemannian manifold of dimension $d$, equipped with a smooth triangulation $K$ and an epimorphism $\pi_1(M) \twoheadrightarrow G$.
For $V \in \{\ell^2(X_i), \ell^2(G)\}$, let $\calE_V := G \backslash (V \times \bar{M}) \to M$ be the flat orthogonal Hilbert bundle over $M$ (viewed as a finite-type Hilbert module bundle over $\mathcal{A} = \C$, complexifying the real orthogonal permutation representation, when $V = \ell^2(X_i)$, and over $\mathcal{A} = \calN(G)$ when $V = \ell^2(G)$).
Let $\calH_{j,V} := L^2(\Lambda^j(M; \calE_V))$ be the Hilbert space of $L^2$ $j$-forms with values in $\calE_V$, $P_{j,V}$ the orthogonal projection onto the space of harmonic $j$-forms $\ker(\overline{\Delta^{\an}_{j,V}})$, and $Q_{j,V}$ the orthogonal projection onto the combinatorial harmonic $j$-cochains $\ker(\Delta_{K,j}(V)) \subset C^j(K; \calE_V)$.
For $V = \ell^2(X_i)$, identifying $\calE_{V_i}$-valued forms (resp.\ cochains) fiberwise with scalar forms (resp.\ cochains) on $M_i = G \backslash (X_i \times \bar{M})$ gives $\log T_{\an}(M, g, V_i) = \log T_{\an}(M_i)$ and $\log T_{\Reinv}(M, K, g, V_i) = \log T_{\topinv}(M_i)$ (where $T_{\Reinv}$ denotes metrically normalized Reidemeister torsion in~\cite{BFKM96}, summing over connected components of $M_i$).
For $V = \ell^2(G)$, the corresponding invariants are $\rho^{(2)}_{\an}(\bar{M}; \calN(G))$ and $\rho^{(2)}_{\topinv}(\bar{M}; \calN(G))$.

\begin{theorem}[{\cite[Footnote~1, Theorem~2, (4.2)--(4.6), and Section~5, Proposition~2]{BFKM96}}; cf.\ {\cite[Section~16]{Lueck16}}]\label{thm:bfkm}
Let $(M, g)$ be a closed, connected, oriented Riemannian manifold with a smooth triangulation $K$ and coefficient module $V \in \{\ell^2(X_i), \ell^2(G)\}$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item For each degree $j$, the Hodge Laplacian on smooth $\calE_V$-valued $j$-forms is essentially self-adjoint, its kernel $\im P_{j,V}$ consists of smooth harmonic $j$-forms, and the projected de~Rham integration map
  \[
    I_{j,V} := Q_{j,V} \Int_j|_{\im P_{j,V}} : \im P_{j,V} \xrightarrow{\;\sim\;} \im Q_{j,V}
  \]
  is an isomorphism of finite-type Hilbert modules; denote its inverse by $\theta_{j,V} := I_{j,V}^{-1}$.
  \item The analytic and combinatorial determinant-class conditions are equivalent; that is, $(M, g, V)$ is of determinant class if and only if $\int_{(0,1)} (-\log t)\, d\mu_{\Delta_{K,j}(V)}(t) < \infty$ for every $0 \le j \le d$.
  \item Whenever $(M, g, V)$ is of determinant class, the analytic torsion and metrically normalized topological (Reidemeister) torsion are finite and equal, and their common normalized value is
  \begin{equation}\label{eq:bfkm-formula}
    \begin{aligned}
      \tau_V\text{-normalized }\log T_{\an}
      &= \tau_V\text{-normalized }\log T_{\topinv} \\
      &= \frac{1}{2}\sum_{j=0}^{d} (-1)^{j+1} j \, \tau_V\logp(\Delta_{K,j}(V))
        + \frac{1}{2}\sum_{j=0}^{d} (-1)^j \tau_{V, \im Q_{j,V}}\log(\theta_{j,V}^* \theta_{j,V}),
    \end{aligned}
  \end{equation}
  where the left-hand side denotes $\abs{X_i}^{-1}\log T_{\an}(M_i) = \abs{X_i}^{-1}\log T_{\topinv}(M_i)$ for $V = \ell^2(X_i)$ and $\rho^{(2)}_{\an}(\bar{M}; \calN(G)) = \rho^{(2)}_{\topinv}(\bar{M}; \calN(G))$ for $V = \ell^2(G)$.
\end{enumerate}
\end{theorem}

Note that in \cite[Theorem~2 and the remark immediately following it]{BFKM96}, the equality $\log T_{\an} = \log T_{\Reinv}$ is proved in odd dimensions and holds equally in even dimensions (where both sides vanish identically by oriented Poincar\'e duality).

\begin{theorem}[Smooth High-Dimensional Thickenings {\cite[Theorem~4.1(1)]{BokorEtAl21}}; {\cite{Wall66}}]\label{thm:thickening-external}
Let $K$ be a finite connected $r$-dimensional CW complex, and let $k \ge \max(6, 2r + 2)$ be an integer.
Then there exists a compact, oriented, smooth $k$-dimensional manifold $W$ with boundary $\partial W$ together with a simple homotopy equivalence $K \to W$ such that the inclusion $\partial W \hookrightarrow W$ induces an isomorphism $\pi_1(\partial W) \xrightarrow{\sim} \pi_1(W)$.
\end{theorem}

\begin{theorem}[Smooth Triangulations of Compact Manifolds with Boundary {\cite[Theorem~1.7.14]{Martelli16}}; {\cite{Whitehead40}}]\label{thm:triangulation}
Every compact smooth $k$-dimensional manifold $W$ with (possibly empty) boundary admits a finite smooth triangulation $T$: a pure $k$-dimensional finite abstract simplicial complex $T$ and a homeomorphism $\abs{T} \xrightarrow{\sim} W$ mapping each simplex of $T$ onto a smoothly embedded simplex in $W$.
Moreover, $\partial W$ corresponds to a pure $(k-1)$-dimensional subcomplex $T_0 \subset T$, giving a smooth triangulation of $\partial W$.
\end{theorem}

\begin{proof}[Verification of the boundary subcomplex property]
Let $\mathring{\sigma}$ be an open simplex of $T$.
Every point $x \in \mathring{\sigma}$ has a neighborhood in $\abs{T}$ homeomorphic to $\mathring{\sigma} \times \mathring{\cone}(\lk_T(\sigma))$, so the local homology group $H_k(\abs{T}, \abs{T} \setminus \{x\}; \Z)$ is independent of $x \in \mathring{\sigma}$.
Since $H_k(W, W \setminus \{x\}; \Z)$ equals $\Z$ for $x \in \operatorname{int}(W)$ (modeled on $\R^k$) and $0$ for $x \in \partial W$ (modeled on the half-space $\HH^k$), each open simplex lies either wholly in $\operatorname{int}(W)$ or wholly in $\partial W$.
Because $\partial W$ is closed in $W$, any face of a simplex in $\partial W$ also lies in $\partial W$, so $\partial W$ is a subcomplex $T_0 \subset T$.
Every maximal simplex $\tau$ of $T_0$ contains an open subset of $\partial W$, hence has dimension $k - 1$ by local homology of the $(k-1)$-manifold $\partial W$; thus $T_0$ is pure $(k-1)$-dimensional.
Finally, restricting a smooth chart of $W$ in which $\partial W$ is given by vanishing of the last coordinate shows that every smooth simplex of $T$ contained in $\partial W$ is a smooth simplex of $\partial W$.
\end{proof}

\subsection{Spectral Convergence and Determinant Class Along Farber Sequences}\label{subsec:spectral}

The following elementary lemma extracts the shared spectral properties of integer group-ring matrices along Farber sequences (cf.~\cite{Lueck94,Farber98,Schick01}) in the exact form needed throughout the paper.

\begin{lemma}[Spectral Convergence, Determinant Class, and Zero-Atom Continuity]\label{lem:spectral}
Let $G$ be a discrete group, $(X_i)_{i \ge 1}$ a Farber sequence of nonempty finite left $G$-sets, and $A \in M_{p \times q}(\Z G)$ a fixed integer group-ring matrix.
For $V \in \{V_i, V_\infty\}$, let $\mu_i := \mu_{|A_{V_i}|}$ and $\mu := \mu_{|A_{V_\infty}|}$ be the $\tau_V$-spectral measures of $|A_V| = (A_V^* A_V)^{1/2}$.
Then there exist constants $R > 1$ and $C_A := q \log R > 0$, depending only on $A$, such that:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $\supp(\mu_i), \supp(\mu) \subseteq [0, R]$ for all $i \ge 1$, and $\mu_i \to \mu$ weakly on $[0, R]$ as $i \to \infty$.
  \item For every $i \ge 1$ and every $0 < \eps < 1$,
  \begin{equation}\label{eq:log-int-bound}
    \int_{(0,1)} (-\log t)\, d\mu_i(t) \le C_A,
    \qquad
    \mu_i\bigl((0, \eps]\bigr) \le \frac{C_A}{\abs{\log \eps}},
  \end{equation}
  and the exact same two bounds hold for the limit measure $\mu$.
  In particular, $\calL_G(A)$ is finite.
  \item The zero atoms converge: $\lim_{i \to \infty} \mu_i(\{0\}) = \mu(\{0\})$.
  Consequently, for every fixed $\eps \in (0, 1)$, the $\eps$-truncated logarithmic determinants satisfy
  \begin{equation}\label{eq:truncated-conv}
    \lim_{i \to \infty} \int_{(0, R]} \log\max(t, \eps)\, d\mu_i(t)
    = \int_{(0, R]} \log\max(t, \eps)\, d\mu(t).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Let $R > 1$ exceed the sum of the $\ell^1(\Z G)$-norms of all entries of $A$.
Since every $L_g$ is unitary on $V$, we have $\norm{A_V} \le R$ for all $V \in \{V_i, V_\infty\}$, giving $\supp(\mu_i), \supp(\mu) \subseteq [0, R]$.
For every integer $k \ge 0$, $(A^* A)^k$ is a fixed matrix in $M_q(\Z G)$, so the Farber condition implies
\[
  \int_{[0, R]} t^{2k}\, d\mu_i(t) = \tau_{V_i}\bigl((A_{V_i}^* A_{V_i})^k\bigr)
  \xrightarrow{\;i \to \infty\;}
  \tau_{V_\infty}\bigl((A_{V_\infty}^* A_{V_\infty})^k\bigr) = \int_{[0, R]} t^{2k}\, d\mu(t).
\]
Since polynomials in $t^2$ are uniformly dense in $C([0, R])$ by the Stone--Weierstrass theorem, $\mu_i \to \mu$ weakly on $[0, R]$, proving \textup{(i)}.

For \textup{(ii)}, fix $i \ge 1$.
Because $A_{V_i}^* A_{V_i}$ is an integer symmetric positive semidefinite matrix of size $q\abs{X_i}$, the product of its positive eigenvalues equals the absolute value of the lowest nonzero coefficient of its monic integer characteristic polynomial, hence is a positive integer $\ge 1$.
Taking logarithms and dividing by $2\abs{X_i}$ yields $\int_{(0, R]} \log t\, d\mu_i(t) \ge 0$.
Splitting $(0, R] = (0, 1) \cup [1, R]$ and using $\mu_i([1, R]) \le q$ gives
\[
  \int_{(0,1)} (-\log t)\, d\mu_i(t) \le \int_{[1, R]} \log t\, d\mu_i(t) \le q \log R = C_A.
\]
Markov's inequality on $(0, \eps]$ then yields $\abs{\log \eps}\, \mu_i((0, \eps]) \le \int_{(0,\eps]} (-\log t)\, d\mu_i(t) \le C_A$, establishing \eqref{eq:log-int-bound} for $\mu_i$.
To pass to $\mu$, for each integer $s \ge 2$ let $g_s \in C([0, R])$ vanish on $[0, 1/(2s)]$, equal $(-\log t)_+$ on $[1/s, R]$, and interpolate linearly on $[1/(2s), 1/s]$.
Then $0 \le g_s(t) \uparrow (-\log t)_+ \one_{(0,\infty)}(t)$ pointwise on $[0, R]$ (including at $t = 0$).
By weak convergence, $\int_{[0,R]} g_s\, d\mu = \lim_i \int_{[0,R]} g_s\, d\mu_i \le C_A$ for every $s$, and the monotone convergence theorem gives $\int_{(0,1)} (-\log t)\, d\mu(t) \le C_A$, whence $\mu((0, \eps]) \le C_A / \abs{\log \eps}$ and $\calL_G(A) \in [-C_A, C_A]$.

For \textup{(iii)}, fix $\eps \in (0, 1)$ and pick a continuous cutoff $\phi_\eps \in C([0, R])$ with $\one_{\{0\}} \le \phi_\eps \le \one_{[0, \eps]}$.
Then
\[
  \mu_i(\{0\}) \le \int_{[0,R]} \phi_\eps\, d\mu_i \le \mu_i(\{0\}) + \mu_i\bigl((0, \eps]\bigr) \le \mu_i(\{0\}) + \frac{C_A}{\abs{\log \eps}},
\]
and the same inequalities hold for $\mu$.
By weak convergence $\int \phi_\eps\, d\mu_i \to \int \phi_\eps\, d\mu$, we obtain $\limsup_{i \to \infty} \abs{\mu_i(\{0\}) - \mu(\{0\})} \le C_A / \abs{\log \eps}$; letting $\eps \downarrow 0$ gives $\mu_i(\{0\}) \to \mu(\{0\})$.
Finally, since $h_\eps(t) := \log\max(t, \eps)$ is continuous on $[0, R]$,
\[
  \int_{(0, R]} \log\max(t, \eps)\, d\mu_i(t) = \int_{[0, R]} h_\eps(t)\, d\mu_i(t) - (\log \eps)\, \mu_i(\{0\}),
\]
so \eqref{eq:truncated-conv} follows immediately from weak convergence and zero-atom convergence.
\end{proof}

\section{Dyadic Parity Oscillation in the Discrete Heisenberg Group}\label{sec:heisenberg}

In this section we prove \Cref{thm:heisenberg}, establishing exact closed-form formulas for both the normalized logarithmic positive-singular-value determinant $\calL_n$ and the normalized integer-cokernel torsion $\calT_n$ of $A = (1 - x^3 z^{-1})(m - t)(1 - x)$ along the dyadic principal congruence tower of $H_3(\Z)$ and $\SL_k(\Z)$ ($k \ge 3$).
We also record the exact kernel dimension $\dim_{\C}\ker(L_A) = n^2$ on $\C[H_3(\Z/n\Z)]$, which guarantees $L^2$-acyclicity of the $7$-manifold constructed in \Cref{sec:counterexample}.

\thmheisenberg*

\begin{proof}[Proof of \Cref{thm:heisenberg}]
We divide the argument into five steps: reduction to $H_3(\Z)$, orthogonal Fourier block decomposition, exact evaluation of non-degenerate and degenerate blocks, calculation of the integer-kernel covolumes, and dyadic limit evaluation.

\paragraph{Step 1: Reduction to $G = H_3(\Z)$.}
In both $H_3(\Z)$ and $\SL_k(\Z)$ ($k \ge 3$), the subgroup generated by $t = I + E_{12}$, $x = I + E_{23}$, and $z = I - E_{13}$ is the upper-left copy of $H_3(\Z)$, and its reduction modulo $n = 2^a$ is the full finite Heisenberg group $H_3(\Z/n\Z)$ of order $n^3$.
Decomposing $U_n$ into right cosets $H_3(\Z/n\Z) \cdot u$ splits the regular lattice $\Z[U_n]$ (and $\C[U_n]$) into an orthogonal direct sum of $[U_n : H_3(\Z/n\Z)]$ isometric copies of $\Z[H_3(\Z/n\Z)]$, each invariant under left multiplication by $A$.
Both $\calL_n$ and $\calT_n$ are therefore identical for $H_3(\Z)$ and $\SL_k(\Z)$, so we assume henceforth that $G = H_3(\Z)$ and $U_n = H_3(\Z/n\Z)$ with $\abs{U_n} = n^3$.
The principal congruence kernels $G_a = \ker(H_3(\Z) \to H_3(\Z/2^a\Z))$ form a descending normal chain with trivial intersection.

\paragraph{Step 2: Orthogonal Fourier block decomposition.}
Direct matrix multiplication gives the commutator relation
\[
  t^{-1} x t = x z, \qquad \text{with } z \text{ central in } U_n,
\]
and hence $x t^j = t^j x z^j$ for every integer $j \ge 0$.
The normal abelian subgroup $B := \langle x, z \rangle \subset U_n$ is isomorphic to $(\Z/n\Z)^2$, and $U_n = \bigsqcup_{j=0}^{n-1} t^j B$ with $\ord(t) = n$.
Let $\mu_n \subset \C^\times$ denote the group of $n$-th roots of unity.
For each pair $(\eta, \omega) \in \mu_n^2$, let $v_{\eta,\omega} \in \C[B]$ be the unit joint eigenvector of left multiplication by $x$ and $z$ satisfying $L_x v_{\eta,\omega} = \eta v_{\eta,\omega}$ and $L_z v_{\eta,\omega} = \omega v_{\eta,\omega}$.
Because left multiplication by $t^j$ is unitary and maps $\C[B]$ onto $\C[t^j B]$, the vectors
\[
  e_j^{(\eta,\omega)} := t^j v_{\eta,\omega} \qquad (j \in \Z/n\Z,\; \eta, \omega \in \mu_n)
\]
form an orthonormal basis of $\C[U_n]$, decomposing $\C[U_n] = \bigoplus_{\eta,\omega \in \mu_n} V_{\eta,\omega}$ orthogonally into $n^2$ blocks of dimension $n$, where $V_{\eta,\omega} := \spn_{\C}\{e_j^{(\eta,\omega)} : j \in \Z/n\Z\}$.

On the block $V_{\eta,\omega}$, left multiplication acts on basis vectors by
\[
  L_t e_j^{(\eta,\omega)} = e_{j+1}^{(\eta,\omega)},
  \qquad
  L_x e_j^{(\eta,\omega)} = t^j x z^j v_{\eta,\omega} = \eta \omega^j e_j^{(\eta,\omega)},
  \qquad
  L_{x^3 z^{-1}} e_j^{(\eta,\omega)} = \eta^3 \omega^{3j - 1} e_j^{(\eta,\omega)}.
\]
Thus $L_A$ preserves each block $V_{\eta,\omega}$, where its matrix in the orthonormal basis $\{e_j^{(\eta,\omega)}\}_{j=0}^{n-1}$ is
\begin{equation}\label{eq:block-matrix}
  M_{\eta,\omega} = \diag(r_0, \dots, r_{n-1})\, (mI - T)\, \diag(p_0, \dots, p_{n-1}),
\end{equation}
with $T e_j = e_{j+1}$ the forward cyclic shift (having entry $1$ in position $(j+1 \bmod n, j)$), and
\[
  p_j := 1 - \eta \omega^j, \qquad r_j := 1 - \eta^3 \omega^{3j - 1}.
\]

\paragraph{Step 3: Exact singular-value product on each block.}
Fix $(\eta, \omega) \in \mu_n^2$ and set $d := \ord(\omega) \mid n = 2^a$.
Because $n$ is a power of $2$, $\gcd(3, n) = 1$, so the cubing map $\zeta \mapsto \zeta^3$ is an automorphism of $\mu_n$ that preserves the subgroup $\mu_d = \langle \omega \rangle$.
We distinguish two cases.

\emph{Case 1: $\eta \notin \mu_d$.}
Then $\eta \omega^j \neq 1$ and $\eta^3 \omega^{3j - 1} \neq 1$ for all $j \in \Z/n\Z$, so both diagonal matrices in \eqref{eq:block-matrix} are invertible.
Moreover, $\det(mI - T) = m^n - 1 > 0$.
Hence $M_{\eta,\omega}$ is invertible and contributes
\[
  \detp(M_{\eta,\omega}) = \abs{\det M_{\eta,\omega}} = (m^n - 1) \prod_{j=0}^{n-1} \abs{p_j}\abs{r_j}.
\]

\emph{Case 2: $\eta \in \mu_d$.}
Write $\eta = \omega^{j_0}$ for some integer $j_0$.
Cyclically reindexing the orthonormal basis by $j' = j + j_0 \pmod{n}$ conjugates $M_{\eta,\omega}$ by a permutation matrix while replacing $(p_j, r_j)$ with $(1 - \omega^{j'}, 1 - \omega^{3j' - 1})$.
Dropping primes, the zeros of the diagonal entries occur precisely at
\[
  p_j = 0 \iff j \equiv 0 \pmod{d},
  \qquad
  r_j = 0 \iff 3j \equiv 1 \pmod{d} \iff j \equiv J_d \pmod{d},
\]
where $J_d \in \{1, \dots, d\}$ is the unique solution to $3 J_d \equiv 1 \pmod{d}$ (with $J_1 = 1$).
Let $\widetilde{M}$ be the $(n - n/d) \times (n - n/d)$ submatrix of $mI - T$ obtained by deleting all columns $j \equiv 0 \pmod{d}$ and all rows $i \equiv J_d \pmod{d}$.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[scale=0.62, font=\footnotesize]
    \fill[gray!18] (0, 0) rectangle (1, 8);
    \fill[gray!18] (0, 5) rectangle (8, 6);
    \draw[gray!50, thin] (0,0) grid (8,8);
    \draw[thick] (0,0) rectangle (8,8);

    \foreach \c/\lbl in {0/0, 1/1, 2/2, 3/3, 4/4, 5/5, 6/6, 7/7} {
      \node[above=2pt] at (\c+0.5, 8) {\lbl};
    }
    \foreach \r/\lbl in {0/8, 1/7, 2/6, 3/5, 4/4, 5/3, 6/2, 7/1} {
      \node[left=3pt] at (0, \r+0.5) {\lbl};
    }
    \node[above=16pt, font=\footnotesize\bfseries] at (4, 8) {Columns $j$ (deleted: $j \equiv 0 \bmod d$)};
    \node[left=18pt, rotate=90, anchor=south, font=\footnotesize\bfseries] at (0, 4) {Rows $i$ (deleted: $i \equiv J_d \bmod d$)};

    \fill[DarkBlue!18] (1,7) rectangle (2,8);
    \node[gray] at (0.5, 7.5) {$-1$};
    \node[DarkBlue, font=\footnotesize\bfseries] at (1.5, 7.5) {$m$};

    \fill[DarkBlue!18] (2,6) rectangle (3,7);
    \node at (1.5, 6.5) {$-1$};
    \node[DarkBlue, font=\footnotesize\bfseries] at (2.5, 6.5) {$m$};

    \node[gray] at (2.5, 5.5) {$-1$};
    \node[gray] at (3.5, 5.5) {$m$};

    \fill[DarkRed!16] (3,4) rectangle (4,5);
    \node[DarkRed, font=\footnotesize\bfseries] at (3.5, 4.5) {$-1$};
    \node at (4.5, 4.5) {$m$};

    \fill[DarkRed!16] (4,3) rectangle (5,4);
    \node[DarkRed, font=\footnotesize\bfseries] at (4.5, 3.5) {$-1$};
    \node at (5.5, 3.5) {$m$};

    \fill[DarkRed!16] (5,2) rectangle (6,3);
    \node[DarkRed, font=\footnotesize\bfseries] at (5.5, 2.5) {$-1$};
    \node at (6.5, 2.5) {$m$};

    \fill[DarkRed!16] (6,1) rectangle (7,2);
    \node[DarkRed, font=\footnotesize\bfseries] at (6.5, 1.5) {$-1$};
    \node at (7.5, 1.5) {$m$};

    \fill[DarkRed!16] (7,0) rectangle (8,1);
    \node[gray] at (0.5, 0.5) {$m$};
    \node[DarkRed, font=\footnotesize\bfseries] at (7.5, 0.5) {$-1$};

    \begin{scope}[xshift=9.2cm, yshift=4.8cm]
      \fill[gray!18] (0, 1.6) rectangle (0.7, 2.2);
      \draw[gray!60] (0, 1.6) rectangle (0.7, 2.2);
      \node[right=4pt, align=left] at (0.7, 1.9) {Deleted column ($p_0 = 0$)\\and deleted row ($r_{J_d} = 0$)};

      \fill[DarkBlue!18] (0, 0.1) rectangle (0.7, 0.7);
      \draw[DarkBlue!60] (0, 0.1) rectangle (0.7, 0.7);
      \node[right=4pt, align=left] at (0.7, 0.4) {Forced diagonal $m$-matches:\\$J_d - 1 = 2$ entries};

      \fill[DarkRed!16] (0, -1.4) rectangle (0.7, -0.8);
      \draw[DarkRed!60] (0, -1.4) rectangle (0.7, -0.8);
      \node[right=4pt, align=left] at (0.7, -1.1) {Forced subdiagonal $(-1)$-matches:\\$d - J_d = 5$ entries};
    \end{scope}
  \end{tikzpicture}
  \caption{Forced unique matching in one period of length $d = 8$ ($J_8 = 3$) of the bidiagonal shift matrix $mI - T$ after deleting columns $j \equiv 0 \pmod{d}$ and rows $i \equiv J_d \pmod{d}$. Rows $1, \dots, J_d - 1$ must select the diagonal entry $m$ (blue), while columns $J_d, \dots, d - 1$ must select the subdiagonal entry $-1$ (red), yielding $\abs{\det \widetilde{M}} = m^{(n/d)(J_d - 1)}$ across all $n/d$ periods.}
  \label{fig:matching}
\end{figure}

We claim that $\widetilde{M}$ is invertible with
\begin{equation}\label{eq:forced-minor}
  \abs{\det \widetilde{M}} = m^{(n/d)(J_d - 1)}.
\end{equation}
If $d = 1$, all rows and columns are deleted, so $\widetilde{M}$ is the empty $0 \times 0$ matrix and $\det \widetilde{M} = 1 = m^{n(1 - 1)}$.
Suppose $d > 1$, so $1 \le J_d \le d - 1$.
Partition the indices modulo $n$ into $n/d$ periods $P_h := \{hd + 1, \dots, hd + d\}$ ($0 \le h < n/d$).
Within each period $P_h$, the retained columns are $hd + 1, \dots, hd + d - 1$ and the retained rows are $P_h \setminus \{hd + J_d\}$ (with row $n$ identified with row $0$).
In $mI - T$, row $i$ has nonzero entries only in columns $i$ (value $m$) and $i - 1$ (value $-1$).
When $J_d \ge 2$ (i.e., $d \ge 4$), row $hd + 1$ is retained and, because column $hd \equiv 0 \pmod{d}$ is deleted, has only one nonzero entry in $\widetilde{M}$, namely $(hd + 1, hd + 1) = m$; inductively, for each $s = 1, \dots, J_d - 1$, row $hd + s$ is forced in any nonzero permutation term of $\det \widetilde{M}$ to match column $hd + s$ (picking up a factor $m$).
When $d = 2$ (so $J_2 = 1$), this first range $1 \le s \le J_d - 1$ is empty (contributing $m^0 = 1$).
In all cases $d > 1$, column $hd + J_d$ is retained and has nonzero entries only in row $hd + J_d$ (which is deleted) and row $hd + J_d + 1$ (value $-1$); inductively, for each $s = J_d, \dots, d - 1$, column $hd + s$ is forced to match row $hd + s + 1$ (value $-1$), including the wrap-around column $n - 1$ matching row $0$ in the final period $h = n/d - 1$ (see \Cref{fig:matching}).
There is thus a unique nonzero permutation term in $\det \widetilde{M}$, proving \eqref{eq:forced-minor}.

Restoring the nonzero diagonal entries multiplies $\widetilde{M}$ on the left and right by invertible diagonal matrices and appends $n/d$ zero rows and $n/d$ zero columns.
Consequently, the positive singular values of $M_{\eta,\omega}$ coincide with those of the retained $(n - n/d) \times (n - n/d)$ invertible submatrix, so
\[
  \detp(M_{\eta,\omega}) = m^{(n/d)(J_d - 1)} \prod_{p_j \neq 0} \abs{p_j} \prod_{r_j \neq 0} \abs{r_j},
  \qquad
  \dim_{\C}\ker(M_{\eta,\omega}) = \frac{n}{d}.
\]

\paragraph{Step 4: Summing over characters and computing integer-kernel covolumes.}
Let us sum $\log\detp(M_{\eta,\omega})$ over all $(\eta, \omega) \in \mu_n^2$.
For each fixed $(\omega, j)$, as $\eta$ ranges over $\mu_n$, both $\eta\omega^j$ and $\eta^3\omega^{3j-1}$ range bijectively over $\mu_n$ (since $\gcd(3, n) = 1$).
Using the cyclotomic identity $\prod_{\xi \in \mu_n \setminus \{1\}} \abs{1 - \xi} = \lim_{u \to 1} \frac{u^n - 1}{u - 1} = n$, the combined diagonal contribution across all $n^2$ blocks and all $n$ indices $j$ is
\[
  \sum_{\eta, \omega \in \mu_n} \left(\sum_{p_j \neq 0} \log\abs{p_j} + \sum_{r_j \neq 0} \log\abs{r_j}\right)
  = n \cdot n \cdot 2\log n = 2 n^2 \log n.
\]
For each divisor $d \mid n$, there are $\varphi(d)$ elements $\omega \in \mu_n$ of exact order $d$, and for each such $\omega$ there are $d$ choices of $\eta \in \mu_d$.
Hence the number of Case~2 blocks is $\sum_{d \mid n} d\varphi(d) = n^2 \Theta(n)$, and the number of Case~1 blocks is $n^2(1 - \Theta(n))$.
Summing over both cases and dividing by $\abs{U_n} = n^3$ yields
\[
  \calL_n = \frac{2\log n}{n}
    + \bigl(1 - \Theta(n)\bigr)\frac{\log(m^n - 1)}{n}
    + \frac{\log m}{n^2} \sum_{d \mid n} \varphi(d)(J_d - 1),
\]
establishing the first identity in \eqref{eq:heisenberg-exact}.
Furthermore, summing $\dim_{\C}\ker(M_{\eta,\omega}) = n/d$ over all Case~2 blocks gives the exact kernel dimension
\begin{equation}\label{eq:ker-dim}
  \dim_{\C}\ker(L_A) = \sum_{d \mid n} \varphi(d) \cdot d \cdot \frac{n}{d} = n \sum_{d \mid n} \varphi(d) = n^2.
\end{equation}

We now determine $\calT_n$.
Recall the general lattice identity for any integer square matrix $D \in M_N(\Z)$: setting $K_R := \ker_{\Z}(D) = \Z^N \cap \ker(D)$ and $K_L := \ker_{\Z}(D^\top) = \Z^N \cap (\im_{\R} D)^\perp$, we have
\begin{equation}\label{eq:matrix-torsion-covol}
  \abs{\Tor_{\Z} \coker(D)} = \frac{\detp(D)}{\covol(K_R)\cdot\covol(K_L)}.
\end{equation}
Indeed, because $K_R$ is a primitive sublattice of the unimodular lattice $\Z^N$, the orthogonal projection $\pi_{K_R^\perp}(\Z^N)$ is a lattice in $K_R^\perp$ of covolume $\covol(K_R)^{-1}$, and $D$ maps it bijectively onto $D(\Z^N) \subset \im_{\R} D$ with Jacobian $\detp(D)$, so $\covol(D(\Z^N)) = \detp(D)/\covol(K_R)$.
Meanwhile, the saturation $S := \Z^N \cap \im_{\R} D = \Z^N \cap K_L^\perp$ of $D(\Z^N)$ in $\Z^N$ is the dual lattice of $\pi_{K_L^\perp}(\Z^N)$ inside $K_L^\perp$ (a vector $u \in K_L^\perp$ has integer inner product with every $s \in \Z^N \cap K_L^\perp$ if and only if $u \in \pi_{K_L^\perp}(\Z^N)$), hence $\covol(S) = \covol(\pi_{K_L^\perp}(\Z^N))^{-1} = \covol(K_L)$.
Taking the lattice index $\abs{\Tor_{\Z}\coker(D)} = [S : D(\Z^N)] = \covol(D(\Z^N))/\covol(S)$ gives \eqref{eq:matrix-torsion-covol}.

Because every reduced submatrix $\widetilde{M}$ in Step~3 is invertible, the complex right kernel of $L_A$ equals $\ker(L_{1-x})$, and the complex left kernel equals $\ker(L_{1 - x^3 z^{-1}}^\top)$.
A vector $v = \sum_{u \in U_n} c_u u \in \Z[U_n]$ satisfies $L_{1-x} v = 0$ if and only if $c_{x^{-1} u} = c_u$ for all $u \in U_n$, i.e., $v$ is constant on each right coset $\langle x \rangle u$.
Since $\ord(x) = n$ in $U_n$, there are $n^2$ disjoint right cosets of size $n$, whose indicator vectors form an orthogonal $\Z$-basis of $\ker_{\Z}(L_A)$ of Euclidean length $\sqrt{n}$ each; hence $\covol(\ker_{\Z} L_A) = n^{n^2/2}$.
Similarly, since $L_g^\top = L_{g^{-1}}$ and $x^3 z^{-1}$ has exact order $n$ in $B \cong (\Z/n\Z)^2$, the lattice $\ker_{\Z}(L_A^\top) = \ker_{\Z}(L_{1 - (x^3 z^{-1})^{-1}})$ is spanned by the $n^2$ orthogonal indicator vectors of the right cosets of $\langle x^3 z^{-1} \rangle$, giving $\covol(\ker_{\Z} L_A^\top) = n^{n^2/2}$.
Substituting into \eqref{eq:matrix-torsion-covol}, taking logarithms, and dividing by $n^3$ gives $\calT_n = \calL_n - n^{-1}\log n$, completing \eqref{eq:heisenberg-exact}.

\paragraph{Step 5: Dyadic parity limits.}
For $n = 2^a$ ($a \ge 1$), we have $\varphi(1) = 1$ and $\varphi(2^h) = 2^{h-1}$ for $h \ge 1$, so
\[
  \Theta(2^a) = 4^{-a}\left(1 + \frac{1}{2}\sum_{h=1}^{a} 4^h\right)
  = 4^{-a}\left(1 + \frac{4^{a+1} - 4}{6}\right)
  = \frac{2 + 2^{-2a}}{3},
\]
whence $1 - \Theta(2^a) = (1 - 2^{-2a})/3 \to 1/3$ and $\frac{\log(m^n - 1)}{n} \to \log m$.
For each $h \ge 1$, let $c_h := 2$ if $h$ is even and $c_h := 1$ if $h$ is odd; since $2^h \equiv (-1)^h \pmod{3}$, one checks immediately that $1 + c_h 2^h$ is divisible by $3$ and lies in $[3, 3\cdot 2^h]$, so
\[
  J_{2^h} = \frac{1 + c_h 2^h}{3} \qquad (h \ge 1).
\]
Consequently, $J_1 - 1 = 0$ and for $h \ge 1$, $\varphi(2^h)(J_{2^h} - 1) = \frac{c_h}{6} 4^h - \frac{1}{3} 2^h$.
Writing $j = a - h$, we obtain
\[
  \frac{1}{n^2}\sum_{d \mid n} \varphi(d)(J_d - 1)
  = \frac{1}{6}\sum_{j=0}^{a-1} 4^{-j} c_{a-j} - \frac{2^{a+1} - 2}{3\cdot 4^a}
  = \frac{1}{6}\sum_{j=0}^{a-1} 4^{-j} c_{a-j} + O(n^{-1}).
\]
As $a \to \infty$ along even integers, $c_{a-j}$ alternates $(2, 1, 2, 1, \dots)$, so the sum converges to
\[
  \frac{1}{6}\cdot\frac{2 + 1/4}{1 - 1/16} = \frac{1}{6}\cdot\frac{9/4}{15/16} = \frac{2}{5}.
\]
Along odd integers, $c_{a-j}$ alternates $(1, 2, 1, 2, \dots)$, so the sum converges to
\[
  \frac{1}{6}\cdot\frac{1 + 2/4}{1 - 1/16} = \frac{1}{6}\cdot\frac{3/2}{15/16} = \frac{4}{15}.
\]
Adding the limiting Case~1 term $\frac{1}{3}\log m$ and noting that $n^{-1}\log n \to 0$ gives $\frac{1}{3} + \frac{2}{5} = \frac{11}{15}$ along even $a$ and $\frac{1}{3} + \frac{4}{15} = \frac{3}{5}$ along odd $a$ for both $\calL_{2^a}$ and $\calT_{2^a}$.
\end{proof}

\section{Smooth Thickening Boundary Splitting via Local Homology and Flag Chains}\label{sec:thickening}

This section supplies the topological bridge converting a finite $r$-dimensional CW complex $K$ into a closed, connected, oriented, smooth $(k-1)$-manifold $M$ whose regular $G$-cover splits as $C(\bar{M}) \simeq C(\bar{K}) \oplus C(\bar{K})^{k-1-*}$ in the homotopy category of based free right $\Z G$-chain complexes.
We state the main splitting theorem (\Cref{thm:splitting}) first, deduce it immediately from relative flag-chain Poincar\'e duality (\Cref{prop:flag-duality}) and a short mapping-cone lemma (\Cref{lem:cone}), and then prove \Cref{prop:flag-duality} using only local homology of links (avoiding any assumption that links of a smooth triangulation are spheres) and explicit barycentric flag chains.

\begin{theorem}[Smooth Thickening Boundary Splitting]\label{thm:splitting}
Let $K$ be a finite connected $r$-dimensional CW complex, let $\pi_1(K) \twoheadrightarrow G$ be an epimorphism onto a discrete group $G$, and let $k \ge \max(6, 2r + 2)$ be an integer.
Then there exists a closed, connected, oriented, smooth $(k-1)$-manifold $M$ with $\pi_1(M) \cong \pi_1(K)$ and a smooth triangulation of $M$ such that, for the regular $G$-coverings $\bar{M} \to M$ and $\bar{K} \to K$ induced by this identification, there is a $\Z G$-chain homotopy equivalence of finite-rank based free right $\Z G$-chain complexes
\begin{equation}\label{eq:boundary-split}
  C(\bar{M}) \simeq C(\bar{K}) \oplus C(\bar{K})^{(k-1)-*}.
\end{equation}
\end{theorem}

The key ingredient is an equivariant relative Poincar\'e duality equivalence valid for every smoothly triangulated compact oriented smooth manifold (with possibly empty boundary), which we also apply to the closed $3$-manifold $N$ in \Cref{sec:counterexample}.

\begin{proposition}[Equivariant Relative Flag-Chain Poincar\'e Duality]\label{prop:flag-duality}
Let $W$ be a compact, connected, oriented, smooth $k$-manifold with (possibly empty) boundary $M = \partial W$, equipped with a smooth triangulation $(T, T_0)$ as in \Cref{thm:triangulation} and a regular $G$-covering $(\bar{W}, \bar{M}) \to (W, M)$.
Then there is a $\Z G$-chain homotopy equivalence of finite-rank based free right $\Z G$-chain complexes
\[
  C(\bar{W}, \bar{M}) \simeq C(\bar{W})^{k-*}.
\]
\end{proposition}

We also recall two elementary facts about bounded free $\Z G$-chain complexes and mapping cones; for a $\Z G$-chain map $f : P_* \to Q_*$, its mapping cone $\Cone(f)_*$ has $\Cone(f)_n := P_{n-1} \oplus Q_n$ with differential $D_n(p, q) := (-\partial_P p,\, f(p) + \partial_Q q)$, and its desuspension $\Sigma^{-1}\Cone(f)_*$ has degree-$n$ module $P_n \oplus Q_{n+1}$ with the standard negated desuspension differential $\partial^{\Sigma^{-1} X}_n := -\partial^X_{n+1}$, i.e., $\tilde{D}_n(p, q) := (\partial_P p,\, -f(p) - \partial_Q q)$.

\begin{lemma}[Mapping Cones and Quasi-Isomorphisms of Bounded Free Complexes]\label{lem:cone}
Let $R = \Z G$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item Every quasi-isomorphism $f : P_* \to Q_*$ between bounded chain complexes of free right $R$-modules is an $R$-chain homotopy equivalence.
  \item If $f_1, f_2 : P_* \to Q_*$ are chain-homotopic $R$-chain maps, then $\Cone(f_1) \cong \Cone(f_2)$.
  If $\alpha : P'_* \to P_*$ and $\beta : Q_* \to Q'_*$ are $R$-chain homotopy equivalences between bounded free $R$-complexes, then $\Cone(f\alpha) \simeq \Cone(f) \simeq \Cone(\beta f)$.
  \item If $0 \to A_* \xrightarrow{\iota} P_* \xrightarrow{\pi} Q_* \to 0$ is a short exact sequence of bounded free $R$-chain complexes, then $A_* \simeq \Sigma^{-1}\Cone(\pi)$.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of \Cref{thm:splitting} assuming \Cref{prop:flag-duality} and \Cref{lem:cone}]
By \Cref{thm:thickening-external}, there exists a compact, oriented, smooth $k$-manifold $W$ with boundary $M := \partial W$, a simple homotopy equivalence $\varphi : K \to W$, and an isomorphism $\pi_1(M) \xrightarrow{\sim} \pi_1(W) \cong \pi_1(K)$ induced by inclusion.
Choose a smooth triangulation $(T, T_0)$ of $(W, M)$ via \Cref{thm:triangulation}; then $M$ is a closed oriented smooth $(k-1)$-manifold equipped with the smooth triangulation $T_0$.

Applying \Cref{prop:flag-duality} with trivial group $G = \{1\}$ gives $H_j(W, M; \Z) \cong H^{k-j}(W; \Z) \cong H^{k-j}(K; \Z)$.
Since $\dim K = r$ and $k \ge 2r + 2$, we have $k - 1 > r$, so $H_0(W, M; \Z) = H_1(W, M; \Z) = 0$.
From the unreduced long exact sequence
\[
  0 = H_1(W, M; \Z) \to H_0(M; \Z) \to H_0(W; \Z) \to H_0(W, M; \Z) = 0
\]
and the fact that $W \simeq K$ is nonempty and connected, we obtain $H_0(M; \Z) \cong H_0(W; \Z) \cong \Z$, so $M$ is nonempty and connected.

Now pass to the regular $G$-coverings induced by $\pi_1(M) \xrightarrow{\sim} \pi_1(W) \cong \pi_1(K) \twoheadrightarrow G$.
Approximating the homotopy equivalence $\varphi : K \to W$ cellularly and lifting it to a $G$-equivariant cellular map $\tilde{\varphi} : \bar{K} \to \bar{W}$ yields a homotopy equivalence between the regular $G$-covers (hence a quasi-isomorphism $C(\bar{K}) \to C(\bar{W})$), which is a $\Z G$-chain homotopy equivalence by \Cref{lem:cone}\textup{(i)}.
By \Cref{prop:flag-duality}, we also have $C(\bar{W}, \bar{M}) \simeq C(\bar{W})^{k-*} \simeq C(\bar{K})^{k-*}$.

Consider the short exact sequence $0 \to C(\bar{M}) \xrightarrow{\iota} C(\bar{W}) \xrightarrow{\pi} C(\bar{W}, \bar{M}) \to 0$ of bounded free right $\Z G$-chain complexes.
Replacing the domain and codomain of $\pi$ via the chain homotopy equivalences $C(\bar{K}) \simeq C(\bar{W})$ and $C(\bar{W}, \bar{M}) \simeq C(\bar{K})^{k-*}$ produces a $\Z G$-chain map $\psi : C(\bar{K}) \to C(\bar{K})^{k-*}$.
However, $C(\bar{K})$ is supported in degrees $[0, r]$, whereas $C(\bar{K})^{k-*}$ is supported in degrees $[k - r, k]$.
Because $k \ge 2r + 2$, we have $k - r \ge r + 2 > r$, so these degree ranges are disjoint and $\psi = 0$ identically.
Applying \Cref{lem:cone}\textup{(iii)} and \textup{(ii)} therefore yields
\begin{align*}
  C(\bar{M}) &\simeq \Sigma^{-1}\Cone(\pi)
  \simeq \Sigma^{-1}\Cone\bigl(0 : C(\bar{K}) \to C(\bar{K})^{k-*}\bigr) \\
  &= C(\bar{K}) \oplus \Sigma^{-1}\bigl(C(\bar{K})^{k-*}\bigr)
  \cong C(\bar{K}) \oplus C(\bar{K})^{(k-1)-*},
\end{align*}
since $\bigl(\Sigma^{-1}(C(\bar{K})^{k-*})\bigr)_j = (C(\bar{K})^{k-*})_{j+1} = C^{k - (j+1)}(\bar{K}) = (C(\bar{K})^{(k-1)-*})_j$ with negated differential $-\partial^{k-*}_{j+1}$ (converted back to $+\partial^{k-*}_{j+1}$ by multiplying degree $j$ by $(-1)^j$).
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{prop:flag-duality}}{Proposition 4.2}}\label{subsec:flag-duality}

\begin{proof}[Proof of \Cref{prop:flag-duality}]
Let $(\bar{T}, \bar{T}_0)$ be the $G$-equivariant lifted smooth triangulation of $(\bar{W}, \bar{M})$.
We proceed in four steps: local homology of links, definition and boundary calculation of the flag-chain map $D$, filtration quasi-isomorphism, and comparison with the unsubdivided complex.

\paragraph{Step 1: Local homology of links.}
Throughout this step we use reduced integral homology with the convention $\widetilde{H}_{-1}(\varnothing; \Z) = \Z$ and $\widetilde{H}_q(\varnothing; \Z) = 0$ for $q \neq -1$.
Let $\sigma$ be any $j$-simplex of $T$, put $n := k - j \ge 0$, and let $L := \lk_T(\sigma)$ (which has dimension $\le n - 1$, with $L = \varnothing$ when $n = 0$).
Around a point $x$ in the open simplex $\mathring{\sigma}$, a closed star neighborhood in $\abs{T} \cong W$ is homeomorphic to $\overline{B}^j \times \cone(L) \cong \cone(S^{j-1} * L) = \cone(\Sigma^j L)$ (where $S^{-1} = \varnothing$ and $\Sigma^0 L = L$).
By excision and the suspension isomorphism,
\[
  H_i(W, W \setminus \{x\}; \Z) \cong H_i\bigl(\cone(\Sigma^j L), \Sigma^j L; \Z\bigr)
  \cong \widetilde{H}_{i-1}(\Sigma^j L; \Z) \cong \widetilde{H}_{i - j - 1}(L; \Z).
\]
We consider the two types of simplices:
\begin{itemize}
  \item \emph{Interior simplex ($\sigma \not\subset T_0$):} Here $x \in \operatorname{int}(W)$ has a neighborhood modeled on $\R^k$, so $H_i(W, W \setminus \{x\}; \Z)$ equals $\Z$ for $i = k$ and $0$ otherwise.
  Hence $\widetilde{H}_q(L; \Z) \cong \Z$ if $q = n - 1$, and $0$ otherwise.
  In particular, when $n = 1$ ($j = k - 1$), $L$ is a $0$-dimensional simplicial complex with $\widetilde{H}_0(L; \Z) \cong \Z$, so $L$ consists of exactly two vertices; thus every interior $(k-1)$-simplex is a face of exactly two $k$-simplices.
  \item \emph{Boundary simplex ($\sigma \subset T_0$, so $n \ge 1$):} Here $x \in \partial W$ has a neighborhood modeled on the half-space $\HH^k$, so $H_i(W, W \setminus \{x\}; \Z) = 0$ for all $i$, giving $\widetilde{H}_q(L; \Z) = 0$ for all $q \in \Z$ (in particular $L$ is nonempty and connected).
  Setting $L_0 := \lk_{T_0}(\sigma) \subset L$, the same local homology calculation inside the closed $(k-1)$-manifold $M = \partial W$ yields $\widetilde{H}_q(L_0; \Z) \cong \Z$ if $q = n - 2$, and $0$ otherwise (with $L_0 = \varnothing$ when $n = 1$).
  For $n \ge 2$, the reduced long exact sequence of $(L, L_0)$ gives $H_q(L, L_0; \Z) \cong \widetilde{H}_{q-1}(L_0; \Z)$, which is $\Z$ for $q = n - 1$ and $0$ for $q \neq n - 1$.
  For $n = 1$, $L_0 = \varnothing$ and $L$ is a $0$-dimensional complex with $\widetilde{H}_0(L; \Z) = 0$ and $L \neq \varnothing$, so $L$ is a single point, giving $H_q(L, L_0; \Z) = H_q(\{\mathrm{pt}\}; \Z)$, which is again $\Z$ for $q = 0 = n - 1$ and $0$ otherwise.
\end{itemize}

\paragraph{Step 2: Equivariant flag chains and boundary calculation.}
Fix a $G$-equivariant orientation on every simplex of $\bar{T}$ such that the orientation of every $k$-simplex agrees with the global orientation of $\bar{W}$.
Let $[\tau : \sigma] \in \{\pm 1\}$ denote the incidence number of a codimension-$1$ face $\sigma < \tau$ in the simplicial boundary $\partial \tau = \sum_{\sigma < \tau} [\tau : \sigma] \sigma$, and let $b_\sigma$ be the barycenter of $\sigma$.
For every $j$-simplex $\sigma$ of $\bar{T}$, define the $(k-j)$-chain in the relative barycentric subdivision complex $C_{k-j}(\sd\bar{T}, \sd\bar{T}_0)$ by
\begin{equation}\label{eq:flag-chain}
  D(\sigma) := \sum_{\sigma = \sigma_j < \sigma_{j+1} < \cdots < \sigma_k}
  \left(\prod_{a=j}^{k-1} [\sigma_{a+1} : \sigma_a]\right)
  [b_{\sigma_j}, b_{\sigma_{j+1}}, \dots, b_{\sigma_k}],
\end{equation}
where the subscript of each $\sigma_a$ denotes its dimension (for $j = k$, the empty product is $1$ and $D(\sigma) = [b_\sigma]$).

We compute $\partial D(\sigma)$ in $C_*(\sd\bar{T}, \sd\bar{T}_0)$ by examining the three types of faces of $[b_{\sigma_j}, \dots, b_{\sigma_k}]$:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Deleting an intermediate vertex $b_{\sigma_r}$ ($j < r < k$):} Holding all other simplices fixed, $\sigma_r$ ranges over the exactly two $r$-simplices lying strictly between $\sigma_{r-1}$ and $\sigma_{r+1}$, and $\partial^2 \sigma_{r+1} = 0$ implies $\sum_{\sigma_r} [\sigma_{r+1} : \sigma_r][\sigma_r : \sigma_{r-1}] = 0$.
  All intermediate-deletion terms therefore cancel pairwise.
  \item \emph{Deleting the final vertex $b_{\sigma_k}$ (when $j < k$):} Holding $\sigma_j < \cdots < \sigma_{k-1}$ fixed, if $\sigma_{k-1}$ is an interior $(k-1)$-simplex, then by Step~1 it belongs to exactly two $k$-simplices $\tau_1, \tau_2$; because $\tau_1$ and $\tau_2$ both agree with the global orientation of $\bar{W}$ (so $\sum_{\dim\tau = k} \tau$ is a relative fundamental cycle modulo $\bar{T}_0$), we have $[\tau_1 : \sigma_{k-1}] + [\tau_2 : \sigma_{k-1}] = 0$, canceling this term.
  If instead $\sigma_{k-1} \subset \bar{T}_0$, then every $\sigma_a \le \sigma_{k-1}$ lies in $\bar{T}_0$, so the simplex $[b_{\sigma_j}, \dots, b_{\sigma_{k-1}}]$ lies in $\sd\bar{T}_0$ and vanishes in $C_*(\sd\bar{T}, \sd\bar{T}_0)$.
  \item \emph{Deleting the initial vertex $b_{\sigma_j}$:} Grouping by $\tau = \sigma_{j+1} > \sigma$ yields
  \[
    \partial D(\sigma) = \sum_{\tau > \sigma,\; \dim\tau = j+1} [\tau : \sigma]\, D(\tau)
    \qquad \text{in } C_*(\sd\bar{T}, \sd\bar{T}_0),
  \]
  which also holds for $j = k$ since $\partial[b_\sigma] = 0$.
\end{enumerate}

Let us verify right $\Z G$-linearity.
Choose one lift $\tilde{\sigma}$ in $\bar{T}$ for each simplex of $T$, giving the $\Z G$-basis $\{\tilde{\sigma}\}$ of $C_*(\bar{W})$ (with $\tilde{\sigma} \cdot g = g^{-1}\tilde{\sigma}$) and dual basis $\{\tilde{\sigma}^*\}$ of $C(\bar{W})^{k-*}$ (with $(\tilde{\sigma}^* \cdot g)(c) = g^{-1}\tilde{\sigma}^*(c)$).
Write $\partial \tilde{\tau} = \sum_{\tilde{\sigma}} \tilde{\sigma} \cdot a_{\tilde{\sigma},\tilde{\tau}}$, where $a_{\tilde{\sigma},\tilde{\tau}} = \sum_{g \in G} [\tilde{\tau} : g^{-1}\tilde{\sigma}] g$.
Then in $C(\bar{W})^{k-*}$, the coboundary satisfies
\[
  \delta(\tilde{\sigma}^*) = \sum_{\tilde{\tau}} \tilde{\tau}^* \cdot \overline{a_{\tilde{\sigma},\tilde{\tau}}}
  = \sum_{\tilde{\tau}} \sum_{g \in G} [\tilde{\tau} : g^{-1}\tilde{\sigma}]\, (\tilde{\tau}^* \cdot g^{-1}).
\]
On the other hand, by $G$-equivariance of orientations and barycenters, $[g\tilde{\tau} : \tilde{\sigma}] = [\tilde{\tau} : g^{-1}\tilde{\sigma}]$ and $D(g\tilde{\tau}) = g D(\tilde{\tau}) = D(\tilde{\tau}) \cdot g^{-1}$, so
\[
  \partial D(\tilde{\sigma}) = \sum_{\tilde{\tau}} \sum_{g \in G} [g\tilde{\tau} : \tilde{\sigma}]\, D(g\tilde{\tau})
  = \sum_{\tilde{\tau}} \sum_{g \in G} [\tilde{\tau} : g^{-1}\tilde{\sigma}]\, \bigl(D(\tilde{\tau}) \cdot g^{-1}\bigr).
\]
Thus sending $\tilde{\sigma}^* \mapsto D(\tilde{\sigma})$ defines a $\Z G$-chain map $D : C(\bar{W})^{k-*} \to C_*(\sd\bar{T}, \sd\bar{T}_0)$.

\paragraph{Step 3: Codimension filtration and quasi-isomorphism.}
Filter $C(\bar{W})^{k-*}$ by $E_n := \bigoplus_{q \le n} C^{k-q}(\bar{W})$ (cochains supported on simplices of codimension at most $n$), and filter $C_*(\sd\bar{T}, \sd\bar{T}_0)$ by letting $F_n$ be the subcomplex spanned by all flags $[b_{\tau_0}, \dots, b_{\tau_p}]$ whose minimal simplex $\tau_0$ has codimension $k - \dim \tau_0 \le n$.
Because deleting vertices of a flag can only raise or preserve the dimension of its minimal simplex, $F_n$ is a subcomplex and $D(E_n) \subseteq F_n$.

For each $n \in \{0, \dots, k\}$, the graded quotient $E_n / E_{n-1}$ is concentrated in degree $n$, freely generated over $\Z$ by $\{\sigma^* : \dim \sigma = k - n\}$.
Likewise, $F_n / F_{n-1}$ decomposes as a direct sum $\bigoplus_{\dim \sigma = k - n} Q_\sigma$, where $Q_\sigma$ is spanned by the flags in $\sd\bar{T} \setminus \sd\bar{T}_0$ whose minimal simplex is $\sigma$, with boundary induced by deleting vertices strictly above $b_\sigma$ (deleting $b_\sigma$ lands in $F_{n-1}$):
\begin{itemize}
  \item If $\sigma$ is an interior $(k-n)$-simplex, then $Q_\sigma \cong C_*(\cone(\sd L), \sd L)$ (with $Q_\sigma = \Z[b_\sigma]$ in degree $0$ when $n = 0$).
  By Step~1, $H_q(Q_\sigma; \Z) \cong \widetilde{H}_{q-1}(L; \Z)$ equals $\Z$ for $q = n$ and $0$ for $q \neq n$.
  \item If $\sigma \subset \bar{T}_0$ is a boundary $(k-n)$-simplex ($n \ge 1$), every flag lying entirely in $\bar{T}_0$ (including $[b_\sigma]$ itself) is zero in $C_*(\sd\bar{T}, \sd\bar{T}_0)$, so prepending $b_\sigma$ identifies $Q_\sigma$ with the shifted complex $C_{*-1}(\sd L, \sd L_0)$ (with negated boundary, which does not change homology).
  By Step~1, $H_q(Q_\sigma; \Z) \cong H_{q-1}(L, L_0; \Z)$ again equals $\Z$ for $q = n$ and $0$ for $q \neq n$.
\end{itemize}
Now observe that every flag in $Q_\sigma$ has length at most $n = k - \dim\sigma$, so $(Q_\sigma)_{n+1} = 0$ and $H_n(Q_\sigma; \Z) = \ker(\partial_n : (Q_\sigma)_n \to (Q_\sigma)_{n-1})$ is a subgroup of the free abelian group $(Q_\sigma)_n$.
The element $D(\sigma) \in (Q_\sigma)_n$ is a cycle in $Q_\sigma$ (as $\partial D(\sigma) \in F_{n-1}$).
Because $T$ is pure $k$-dimensional, $\sigma$ is a face of at least one $k$-simplex $\sigma_k$, so there exists at least one complete flag $\sigma = \sigma_{k-n} < \cdots < \sigma_k$; since $\sigma_k \not\subset \bar{T}_0$, this complete flag is a basis element of $(Q_\sigma)_n$ occurring in $D(\sigma)$ with coefficient $\pm 1$.
Hence $D(\sigma)$ is primitive in $(Q_\sigma)_n$ and therefore generates $H_n(Q_\sigma; \Z) \cong \Z$.
Thus $D$ induces an isomorphism on $H_*(E_n/E_{n-1}) \xrightarrow{\sim} H_*(F_n/F_{n-1})$ for every $n \ge 0$.
By induction on $n$ and the five lemma applied to the filtration long exact sequences, $D : C(\bar{W})^{k-*} \to C_*(\sd\bar{T}, \sd\bar{T}_0)$ is a quasi-isomorphism.

\paragraph{Step 4: Comparison with the unsubdivided complex.}
The standard $G$-equivariant barycentric subdivision chain map $\sd : C(\bar{W}, \bar{M}) \to C_*(\sd\bar{T}, \sd\bar{T}_0)$ (defined inductively by $\sd(v) = [b_v]$ for vertices and $\sd(\sigma) = [b_\sigma, \sd(\partial \sigma)]$ for $\dim \sigma \ge 1$) respects the skeletal filtration on the source (simplices of dimension $\le p$) and the maximal-simplex filtration on the target (flags $[b_{\tau_0}, \dots, b_{\tau_q}]$ whose maximal simplex $\tau_q$ has dimension $\le p$).
On each $p$-th graded quotient, it decomposes over $p$-simplices $\sigma \notin \bar{T}_0$ as the quasi-isomorphism $C_*(\Delta^p, \partial \Delta^p) \to C_*(\sd \Delta^p, \sd \partial \Delta^p)$ inducing the fundamental-class isomorphism on homology, so by induction and the five lemma $\sd$ is also a quasi-isomorphism.
Since $C(\bar{W})^{k-*}$, $C(\bar{W}, \bar{M})$, and $C_*(\sd\bar{T}, \sd\bar{T}_0)$ are all bounded chain complexes of free right $\Z G$-modules, \Cref{lem:cone}\textup{(i)} implies that both $D$ and $\sd$ are $\Z G$-chain homotopy equivalences, yielding $C(\bar{W}, \bar{M}) \simeq C(\bar{W})^{k-*}$.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{lem:cone}}{Lemma 4.3}}\label{subsec:cone-proof}

\begin{proof}[Proof of \Cref{lem:cone}]
\textup{(i)} Because $f : P_* \to Q_*$ is a quasi-isomorphism, the long exact sequence of the mapping cone shows that $M_* := \Cone(f)_*$ is a bounded exact chain complex of free right $R$-modules, which after an index shift takes the form $0 \to M_N \xrightarrow{D_N} \cdots \xrightarrow{D_1} M_0 \to 0$.
Setting $Z_j := \ker D_j = \im D_{j+1}$ ($Z_{-1} = 0$, $Z_0 = M_0$), induction from $j = 0$ upward shows that every $Z_j$ is projective and every short exact sequence $0 \to Z_j \to M_j \xrightarrow{D_j} Z_{j-1} \to 0$ splits via a section $s_{j-1} : Z_{j-1} \to M_j$.
Defining $S_j : M_j = Z_j \oplus s_{j-1}(Z_{j-1}) \to M_{j+1}$ to equal $s_j$ on $Z_j$ and $0$ on $s_{j-1}(Z_{j-1})$ produces a contracting homotopy $D_{j+1} S_j + S_{j-1} D_j = \id_{M_j}$.
Writing $S_n = \begin{pmatrix} -h_P & g \\ u & h_Q \end{pmatrix} : P_{n-1} \oplus Q_n \to P_n \oplus Q_{n+1}$ in block form and expanding $D S + S D = I$ gives:
\begin{itemize}
  \item top-right block: $-\partial_P g + g \partial_Q = 0$, so $g : Q_* \to P_*$ is an $R$-chain map;
  \item top-left block: $\partial_P h_P + h_P \partial_P + g f = \id_P$, so $g f \simeq \id_P$;
  \item bottom-right block: $f g + \partial_Q h_Q + h_Q \partial_Q = \id_Q$, so $f g \simeq \id_Q$.
\end{itemize}
Thus $f$ is an $R$-chain homotopy equivalence.

\textup{(ii)} If $f_2 - f_1 = \partial_Q H + H \partial_P$, then the triangular map $\Phi(p, q) := (p, q - H(p))$ is an isomorphism $\Cone(f_1) \xrightarrow{\sim} \Cone(f_2)$, since
\[
  D_{f_2}\bigl(\Phi(p, q)\bigr) = \bigl(-\partial_P p,\, f_2(p) + \partial_Q q - \partial_Q H(p)\bigr)
  = \bigl(-\partial_P p,\, f_1(p) + H(\partial_P p) + \partial_Q q\bigr) = \Phi\bigl(D_{f_1}(p, q)\bigr).
\]
If $\alpha : P'_* \to P_*$ and $\beta : Q_* \to Q'_*$ are $R$-chain homotopy equivalences, then the induced chain maps $\Cone(f\alpha) \to \Cone(f)$ and $\Cone(f) \to \Cone(\beta f)$ induce homology isomorphisms by the five lemma on the cone long exact sequences, hence are $R$-chain homotopy equivalences by \textup{(i)}.

\textup{(iii)} Embed $A_* \hookrightarrow \Sigma^{-1}\Cone(\pi)$ by $a \mapsto (\iota(a), 0)$; under the desuspension differential $\tilde{D}_n(p, q) = (\partial_P p,\, -\pi(p) - \partial_Q q)$ and $\pi \circ \iota = 0$, this satisfies $\tilde{D}_n(\iota(a), 0) = (\iota(\partial_A a), 0)$ and is therefore an $R$-chain map.
Its cokernel is $\Sigma^{-1}\Cone(\id_{Q_*})$ (since $\pi : P_* \twoheadrightarrow Q_*$ has kernel $\iota(A_*)$), which is exact, so $A_* \to \Sigma^{-1}\Cone(\pi)$ is a quasi-isomorphism of bounded free $R$-complexes and hence an $R$-chain homotopy equivalence by \textup{(i)}.
\end{proof}

\section{Convergence of the de Rham Metric Regulator Without \texorpdfstring{$L^2$}{L2}-Acyclicity}\label{sec:regulator}

In this section we overcome the main analytic obstacle highlighted in \cite[Remark~8.6]{Lueck16}: proving that along any Farber sequence $(X_i)_{i \ge 1}$, the metric volume correction term in the Burghelea--Friedlander--Kappeler--McDonald formula \eqref{eq:bfkm-formula} converges to its $L^2$-counterpart without assuming $L^2$-acyclicity or determinant approximation.
We state the regulator convergence theorem (\Cref{thm:metric-convergence}) and its immediate reduction corollary (\Cref{cor:cellular-reduction}), introduce the local bidirectional de~Rham and harmonic approximation operators (\Cref{prop:local-derham}), prove \Cref{thm:metric-convergence} and \Cref{cor:cellular-reduction} immediately from \Cref{prop:local-derham} via a two-sided operator-logarithm sandwich, and finally prove \Cref{prop:local-derham}.

\begin{theorem}[Convergence of the de~Rham Metric Regulator Without $L^2$-Acyclicity]\label{thm:metric-convergence}
Let $(M, g)$ be a closed, connected, oriented Riemannian manifold of dimension $d$ with a fixed smooth triangulation $K$, an epimorphism $\pi_1(M) \twoheadrightarrow G$ defining a regular $G$-covering $\bar{M} \to M$, and a Farber sequence $(X_i)_{i \ge 1}$ of nonempty finite left $G$-sets.
Write $V_i := \ell^2(X_i)$ and $V_\infty := \ell^2(G)$.
For every degree $j \in \{0, \dots, d\}$, let $I_{j,V} : \im P_{j,V} \xrightarrow{\sim} \im Q_{j,V}$ be the projected de~Rham integration isomorphism of \Cref{thm:bfkm}\textup{(i)}, and set $\theta_{j,V} := I_{j,V}^{-1}$.
Then there exist constants $0 < c \le 1 \le C_0$, depending only on $(M, g, K, j)$ and independent of $i$, such that
\begin{equation}\label{eq:theta-uniform-bounds}
  c I \le \theta_{j,V}^* \theta_{j,V} \le C_0 I \qquad \text{on } \im Q_{j,V} \quad \text{for all } V \in \{V_1, V_2, \dots, V_\infty\},
\end{equation}
and
\begin{equation}\label{eq:theta-trace-conv}
  \lim_{i \to \infty} \frac{1}{\abs{X_i}} \Tr_{\im Q_{j,V_i}} \log(\theta_{j,V_i}^* \theta_{j,V_i})
  = \tr_{\calN(G),\, \im Q_{j,V_\infty}} \log(\theta_{j,V_\infty}^* \theta_{j,V_\infty}).
\end{equation}
No $L^2$-acyclicity or determinant approximation hypothesis is required.
\end{theorem}

\begin{corollary}[Reduction to Cellular Torsion Approximation and Resolution of L\"uck's Remark~8.6]\label{cor:cellular-reduction}
Under the hypotheses of \Cref{thm:metric-convergence}, the regular $G$-cover $(\bar{M}, g, \ell^2(G))$ is of determinant class.
Defining the combinatorial torsion expression
\[
  T_K(V) := \frac{1}{2}\sum_{j=0}^{d} (-1)^{j+1} j \, \tau_V \logp\bigl(\Delta_{K,j}(V)\bigr)
  \qquad \bigl(V \in \{V_i, V_\infty\}\bigr),
\]
we have
\begin{equation}\label{eq:an-to-comb}
  \frac{\log T_{\an}(M_i)}{\abs{X_i}} - \rho^{(2)}_{\an}(\bar{M}; \calN(G))
  = T_K(V_i) - T_K(V_\infty) + o(1)
  \qquad \text{as } i \to \infty,
\end{equation}
and the identical relation holds for metrically normalized topological torsion ($\log T_{\topinv}(M_i)$ and $\rho^{(2)}_{\topinv}(\bar{M}; \calN(G))$).
In particular, if every square matrix over $\Z G$ satisfies determinant approximation along $(X_i)$, then analytic and metric topological torsion approximation hold for $(M, g)$ without assuming $L^2$-acyclicity.
\end{corollary}

The engine behind \Cref{thm:metric-convergence} expresses both directions of the de~Rham isomorphism and a strongly convergent monotone upper approximation of the non-local harmonic projection $P_{j,V}$ purely as finite sums of tensor products $T \otimes L_g$.

\begin{proposition}[Local Bidirectional de~Rham Operators and Harmonic Upper Approximants]\label{prop:local-derham}
In the setting of \Cref{thm:metric-convergence}, fix a degree $j \in \{0, \dots, d\}$ and let $l$ be the number of $j$-simplices of $K$.
There exist a fixed separable Hilbert space $\calH$ (independent of $V$) with unitary identifications $\calH_{j,V} \cong \calH \otimes V$ and $C^j(K; \calE_V) \cong V^l$ (for all $V \in \{V_i, V_\infty\}$), fixed finite-sum tensor-product operators
\[
  A_V : \calH \otimes V \to V^l,
  \qquad
  W_V : V^l \to \calH \otimes V,
\]
and a sequence of self-adjoint operators $D_{r,V} : \calH \otimes V \to \calH \otimes V$ ($r \ge 1$) such that:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item Each of $A_V$, $W_V$, and $D_{r,V}$ is a finite sum $\sum_{g \in F} T_g \otimes L_g$, where the finite subset $F \subset G$ and bounded operators $T_g$ (between $\calH$, $\C^l$, or $\calH$ and itself, possibly including $I_{\calH}$) are independent of $V$; in particular, for $V = V_\infty$, all of these operators commute with the right $G$-action.
  \item $I_{j,V} = Q_{j,V} A_V|_{\im P_{j,V}}$ and $\theta_{j,V} = I_{j,V}^{-1} = P_{j,V} W_V|_{\im Q_{j,V}}$.
  \item For every $r \ge 1$, $P_{j,V} \le D_{r,V} \le I$ on $\calH \otimes V$, and for each fixed $V \in \{V_i, V_\infty\}$ we have $D_{r,V} \to P_{j,V}$ in the strong operator topology as $r \to \infty$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of \Cref{thm:metric-convergence} assuming \Cref{prop:local-derham}]
Fix a degree $j$ and suppress it from the notation, writing $P, Q, A, W, D_r$ for the operators of \Cref{prop:local-derham} on $\calH \otimes V$ and $V^l$ ($V \in \{V_1, V_2, \dots, V_\infty\}$).
Define two positive self-adjoint operators on $V^l$ by
\[
  B_V := (I - Q) + Q W^* P W Q,
  \qquad
  C_V := (I - Q) + Q A P A^* Q.
\]
On $(\im Q)^\perp$, both $B_V$ and $C_V$ act as the identity.
On $\im Q$, \Cref{prop:local-derham}\textup{(ii)} gives $P W|_{\im Q} = \theta_V$ and $Q A|_{\im P} = I_V$ (so $P A^* Q|_{\im Q} = I_V^*$), hence
\[
  B_V|_{\im Q} = \theta_V^* \theta_V = (I_V^{-1})^* I_V^{-1} = (I_V I_V^*)^{-1},
  \qquad
  C_V|_{\im Q} = I_V I_V^*.
\]
Therefore $B_V$ and $C_V$ are mutual inverses on $V^l$: $C_V = B_V^{-1}$, and hence $\log C_V = -\log B_V$.

Because $W$ and $A$ are fixed finite sums $\sum_{g} T_g \otimes L_g$ and every $L_g$ is unitary, there exist constants $M_W, M_A \ge 1$ independent of $V$ such that $\norm{W_V} \le M_W$ and $\norm{A_V} \le M_A$.
Setting $C_0 := \max(M_W^2, M_A^2) \ge 1$ and $c := C_0^{-1} \in (0, 1]$, we have $B_V \le C_0 I$ and $C_V \le C_0 I$; since $B_V = C_V^{-1}$, it follows that $c I \le B_V, C_V \le C_0 I$ on $V^l$, establishing \eqref{eq:theta-uniform-bounds}.
For each $r \ge 1$, define the upper approximants
\[
  B_{r,V} := (I - Q) + Q W^* D_r W Q,
  \qquad
  C_{r,V} := (I - Q) + Q A D_r A^* Q.
\]
By \Cref{prop:local-derham}\textup{(iii)}, $P \le D_r \le I$, so conjugating by $Q W^*$ and $Q A$ preserves operator order and gives
\begin{equation}\label{eq:sandwich-order}
  c I \le B_V \le B_{r,V} \le C_0 I,
  \qquad
  c I \le C_V \le C_{r,V} \le C_0 I,
\end{equation}
and for each fixed $V$, $B_{r,V} \to B_V$ and $C_{r,V} \to C_V$ strongly as $r \to \infty$.

\paragraph{Step 1: Trace convergence of words in $Q$ and $\C G$-matrices.}
We claim that for any fixed finite sequence of operators $Y_1, \dots, Y_s$ on $V^l$, where each $Y_k$ is either $Q_V$ or a fixed matrix in $M_l(\C G)$ (acting via $L_g$),
\begin{equation}\label{eq:word-trace-conv}
  \lim_{i \to \infty} \tau_{V_i}(Y_1 \cdots Y_s) = \tau_{V_\infty}(Y_1 \cdots Y_s).
\end{equation}
Indeed, the combinatorial Laplacian $\Delta_V := \delta_V^* \delta_V + \delta_{j-1,V} \delta_{j-1,V}^*$ is a fixed positive semidefinite matrix in $M_l(\Z G)$ with $0 \le \Delta_V \le M_0 I$ for a fixed constant $M_0 > 1$.
Applying \Cref{lem:spectral}\textup{(ii)} to $\Delta$ (whose positive singular values equal its positive eigenvalues), we have $\tau_{V}(\one_{(0, \eps]}(\Delta_V)) \le C_\Delta / \abs{\log \eps}$ for every $0 < \eps < 1$ and every $V \in \{V_i, V_\infty\}$.
Put $Q_{p,V} := (I - \Delta_V / M_0)^p$ ($p \ge 1$).
Because $0 \le \Delta_V / M_0 \le I$ and $Q_V = \one_{\{0\}}(\Delta_V)$, functional calculus gives $0 \le Q_{p,V} - Q_V \le \one_{(0,\eps]}(\Delta_V) + (1 - \eps/M_0)^p I$, and hence
\[
  0 \le \tau_V(Q_{p,V} - Q_V) \le \frac{C_\Delta}{\abs{\log \eps}} + l (1 - \eps / M_0)^p
\]
uniformly across all $V \in \{V_1, V_2, \dots, V_\infty\}$.
Choosing $\eps$ small and then $p$ large shows that $\sup_{V} \tau_V(Q_{p,V} - Q_V) \to 0$ as $p \to \infty$.

Now let $R \ge 1$ bound the operator norms of all $Y_k$ uniformly in $V$.
For any bounded operator $Z$ and any positive operator $E \ge 0$ on $V^l$ (commuting with right $G$-action when $V = V_\infty$), cyclicity and positivity of $\tau_V$ together with $Z^* Z \le \norm{Z}^2 I$ yield
\[
  \abs{\tau_V(Z E)} = \abs{\tau_V(E^{1/2} Z E^{1/2})}
  \le \tau_V(E^{1/2} Z^* Z E^{1/2})^{1/2} \tau_V(E)^{1/2}
  \le \norm{Z}\, \tau_V(E).
\]
Replacing each occurrence of $Q_V$ in $Y_1 \cdots Y_s$ by $Q_{p,V}$ one factor at a time changes $\tau_V(Y_1 \cdots Y_s)$ by at most $s R^{s-1} \tau_V(Q_{p,V} - Q_V)$, which converges to $0$ as $p \to \infty$ uniformly in $V$.
For each fixed $p$, the replaced product is a fixed matrix in $M_l(\C G)$, so its $\tau_{V_i}$-trace converges to its $\tau_{V_\infty}$-trace by the Farber condition.
A standard $\eps/3$ argument yields \eqref{eq:word-trace-conv}.

\paragraph{Step 2: Two-sided operator-logarithm sandwich.}
Fix $r \ge 1$.
By \Cref{prop:local-derham}\textup{(i)}, $W_V^* D_{r,V} W_V$ and $A_V D_{r,V} A_V^*$ are finite linear combinations of operators of the form $(T'_1 T_2 T''_3) \otimes L_{g_1 g_2 g_3}$, where $T'_1 T_2 T''_3 : \C^l \to \C^l$ is a fixed $l \times l$ scalar matrix; hence both $W_V^* D_{r,V} W_V$ and $A_V D_{r,V} A_V^*$ are fixed matrices in $M_l(\C G)$.
By \eqref{eq:word-trace-conv}, for every polynomial $p(t)$ we have $\tau_{V_i}(p(B_{r,V_i})) \to \tau_{V_\infty}(p(B_{r,V_\infty}))$ and $\tau_{V_i}(p(C_{r,V_i})) \to \tau_{V_\infty}(p(C_{r,V_\infty}))$.
Approximating $\log t$ uniformly by polynomials on $[c, C_0]$ (using \eqref{eq:sandwich-order} and $\tau_V(I) = l$) yields
\[
  \lim_{i \to \infty} \tau_{V_i}(\log B_{r,V_i}) = \tau_{V_\infty}(\log B_{r,V_\infty}),
  \qquad
  \lim_{i \to \infty} \tau_{V_i}(\log C_{r,V_i}) = \tau_{V_\infty}(\log C_{r,V_\infty}).
\]

Recall that the logarithm is operator monotone on positive invertible operators: by the integral representation $\log X = \int_0^\infty \bigl((1 + t)^{-1} I - (X + tI)^{-1}\bigr)\, dt$, $0 < X \le Y$ implies $(X + tI)^{-1} \ge (Y + tI)^{-1}$ for all $t \ge 0$ and hence $\log X \le \log Y$.
Applying this to \eqref{eq:sandwich-order} and taking the positive trace $\tau_{V_i}$ gives, for every fixed $r \ge 1$,
\[
  \limsup_{i \to \infty} \tau_{V_i}(\log B_{V_i}) \le \lim_{i \to \infty} \tau_{V_i}(\log B_{r,V_i}) = \tau_{V_\infty}(\log B_{r,V_\infty}).
\]
On $V_\infty^l$, the uniformly bounded operators $B_{r,V_\infty}$ converge strongly to $B_{V_\infty}$ as $r \to \infty$, so for every polynomial $p(t)$ we have $p(B_{r,V_\infty}) \to p(B_{V_\infty})$ strongly, and thus $\tau_{V_\infty}(p(B_{r,V_\infty})) \to \tau_{V_\infty}(p(B_{V_\infty}))$ (as $\tau_{V_\infty}$ is a finite sum of diagonal matrix entries).
By uniform polynomial approximation of $\log$ on $[c, C_0]$, $\tau_{V_\infty}(\log B_{r,V_\infty}) \to \tau_{V_\infty}(\log B_{V_\infty})$ as $r \to \infty$, yielding the upper bound
\[
  \limsup_{i \to \infty} \tau_{V_i}(\log B_{V_i}) \le \tau_{V_\infty}(\log B_{V_\infty}).
\]
The identical argument applied to $C_V$ yields $\limsup_{i \to \infty} \tau_{V_i}(\log C_{V_i}) \le \tau_{V_\infty}(\log C_{V_\infty})$.
Because $\log C_V = -\log B_V$, this says
\[
  \liminf_{i \to \infty} \tau_{V_i}(\log B_{V_i}) \ge \tau_{V_\infty}(\log B_{V_\infty}).
\]
Hence $\lim_{i \to \infty} \tau_{V_i}(\log B_{V_i}) = \tau_{V_\infty}(\log B_{V_\infty})$.
Since $\log B_V$ vanishes on $(\im Q_V)^\perp$ and equals $\log(\theta_V^* \theta_V)$ on $\im Q_V$, this proves \eqref{eq:theta-trace-conv}.
\end{proof}

\begin{proof}[Proof of \Cref{cor:cellular-reduction}]
For every $0 \le j \le d$, the combinatorial Laplacian $\Delta_{K,j}$ is a fixed positive semidefinite matrix in $M_{l_j}(\Z G)$.
By \Cref{lem:spectral}\textup{(ii)}, $\int_{(0,1)} (-\log t)\, d\mu_{\Delta_{K,j}(V_\infty)}(t) < \infty$, so $(M, K, V_\infty)$ is of combinatorial determinant class, and therefore of analytic determinant class by \Cref{thm:bfkm}\textup{(ii)}.
Applying \Cref{thm:bfkm}\textup{(iii)} to $V_i$ and $V_\infty$ and subtracting \eqref{eq:bfkm-formula} for $V_\infty$ from that for $V_i$, the metric volume terms cancel in the limit $i \to \infty$ by \Cref{thm:metric-convergence}, yielding \eqref{eq:an-to-comb} for both analytic and metric topological torsion.
If every square matrix over $\Z G$ satisfies determinant approximation along $(X_i)$, applying this hypothesis to each positive semidefinite integer matrix $\Delta_{K,j}$ (whose positive singular values coincide with its positive eigenvalues) gives $T_K(V_i) \to T_K(V_\infty)$ and hence $\abs{X_i}^{-1}\log T_{\an}(M_i) \to \rho^{(2)}_{\an}(\bar{M}; \calN(G))$.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{prop:local-derham}}{Proposition 5.3}}\label{subsec:local-derham}

\begin{proof}[Proof of \Cref{prop:local-derham}]
If $d = 0$, $M$ is a single point, $j = 0$, $P_V = Q_V = I_V$, and $A_V = W_V = D_{r,V} = I_V$ satisfy all conclusions trivially.
Assume henceforth that $d = \dim M \ge 1$.

\paragraph{Step 1: Measurable partition and flat trivializations.}
Cover $M$ by finitely many strongly geodesically convex open balls $U_1, \dots, U_N$ small enough that each $\overline{U_a}$ lies in a contractible evenly covered open set for $\bar{M} \to M$.
Because every nonempty intersection $U_a \cap U_b$ is geodesically convex and hence connected, fixing one compactly contained smooth lift $\widetilde{U}_a \subset \bar{M}$ of each $U_a$ ensures that on each nonempty overlap $U_a \cap U_b$ the transition between the trivializations on $\widetilde{U}_a$ and $\widetilde{U}_b$ is a single constant group element $g_{a,b} \in G$.
Define the disjoint measurable partition $E_1 := U_1$ and $E_a := U_a \setminus \bigcup_{b < a} U_b$ ($2 \le a \le N$), with lifts $\widetilde{E}_a \subset \widetilde{U}_a$.
Pulling back $\calE_V$-valued $L^2$ $j$-forms to $\bigsqcup_{a=1}^N \widetilde{E}_a$ gives a canonical unitary identification
\[
  \calH_{j,V} = L^2\bigl(\Lambda^j(M; \calE_V)\bigr) \cong \calH \otimes V,
  \qquad
  \calH := \bigoplus_{a=1}^{N} L^2\bigl(\Lambda^j(E_a)\bigr),
\]
compatible with right $G$-translations when $V = V_\infty$.
Likewise, fixing one lifted simplex $\tilde{\sigma} \subset \bar{M}$ for each of the $l$ oriented $j$-simplices $\sigma$ of $K$ identifies $C^j(K; \calE_V) \cong V^l$ unitarily.

\paragraph{Step 2: Locally bounded flow-averaged integration $A_V$.}
Choose finitely many smooth vector fields $Y_1, \dots, Y_q$ on $M$ that span $T_p M$ at every $p \in M$ (for instance, local coordinate frames on the balls $U_a$ multiplied by smooth bump functions).
For $s = (s_1, \dots, s_q) \in \R^q$, let $\Phi_s := \phi_{s_1}^{Y_1} \circ \cdots \circ \phi_{s_q}^{Y_q} : M \to M$ be the composition of their flows.
Since $D_s|_{s=0}(\Phi_s(p)) : \R^q \to T_p M$ sends the $k$-th basis vector to $Y_k(p)$, it is surjective at every $p \in M$.
By compactness of $M$, there exists $\delta > 0$ such that $s \mapsto \Phi_s(p)$ is a submersion at every $(p, s) \in M \times \overline{B_\delta(0)}$.
Pick a nonnegative smooth probability density $\kappa \in C_c^\infty(B_\delta(0))$ with $\int_{\R^q} \kappa(s)\, ds = 1$.
Lift the homotopy $(t, s, p) \mapsto \Phi_{ts}(p)$ ($t \in [0, 1]$) uniquely to a smooth $G$-equivariant homotopy $\widetilde{\Phi}_{ts} : \bar{M} \to \bar{M}$ with $\widetilde{\Phi}_0 = \id_{\bar{M}}$.

For each smooth $\calE_V$-valued $j$-form $\omega$ (viewed as a $G$-equivariant $V$-valued form on $\bar{M}$, satisfying $g^* \omega = L_g \omega$) and each chosen lifted $j$-simplex $\tilde{\sigma}$, define
\[
  (A_V \omega)(\tilde{\sigma}) := \int_{\R^q} \kappa(s) \left(\int_{\tilde{\sigma}} \widetilde{\Phi}_s^* \omega\right) ds \in V.
\]
We check that $A_V$ extends to a bounded finite-sum tensor operator $\calH \otimes V \to V^l$.
Because $\bigcup_{s \in \supp\kappa} \widetilde{\Phi}_s(\tilde{\sigma})$ is compact in $\bar{M}$, it meets only finitely many translates $g \widetilde{E}_a$ ($a \in \{1, \dots, N\}$, $g \in F_\sigma$ finite).
On $\widetilde{E}_a$, equivariance gives $(g^* \omega)|_{\widetilde{E}_a} = L_g(\omega|_{\widetilde{E}_a})$.
Thus for smooth $\omega$, $(A_V \omega)(\tilde{\sigma}) = \sum_{a=1}^N \sum_{g \in F_\sigma} (\lambda_{\sigma, a, g} \otimes L_g)(\omega_a)$, where $\omega_a := \omega|_{\widetilde{E}_a}$ and for any smooth (or bounded Borel) scalar form $\alpha$ on $E_a$,
\[
  \lambda_{\sigma, a, g}(\alpha) := \int_{\R^q} \kappa(s) \int_{\tilde{\sigma}} \one_{\{\widetilde{\Phi}_s(\tilde{y}) \in g\widetilde{E}_a\}} (\Phi_s^* \alpha)(y)\, ds
\]
(for $j = 0$, $\int_{\tilde{\sigma}}$ is evaluation at the vertex $\tilde{y}_0 = \tilde{\sigma}$).
To see that $\lambda_{\sigma, a, g}$ extends continuously to $L^2(\Lambda^j(E_a))$, note that by the submersion theorem and compactness of $M \times \supp\kappa$, we can cover $M \times \supp\kappa$ by finitely many open charts on each of which, after permuting coordinates $s = (s', s'') \in \R^d \times \R^{q-d}$, the map $(y, s', s'') \mapsto (y, \Phi_{(s', s'')}(y), s'')$ is a diffeomorphism onto its image with Jacobian determinant bounded away from $0$.
Using a partition of unity subordinate to this finite cover and integrating out $s''$ over a bounded set shows that for every $y \in M$, the pushforward of $\kappa(s)\, ds$ under $s \mapsto \Phi_s(y)$ has a density $\rho_y(x) \le C_1$ with respect to $\dvol_M(x)$, with $C_1$ uniform in $y$.
Since $\norm{D_y \Phi_s} \le C_2$ uniformly on $M \times \supp\kappa$, Tonelli's theorem and Cauchy--Schwarz yield, for every smooth scalar form $\alpha$ on $E_a$,
\[
  \abs{\lambda_{\sigma, a, g}(\alpha)}
  \le C_2^j \int_{\sigma} \int_{M} \rho_y(x) \abs{\alpha(x)}\, \dvol_M(x)\, \dvol_\sigma(y)
  \le C_2^j C_1 \vol(\sigma)\, \vol(M)^{1/2} \norm{\alpha}_{L^2(E_a)},
\]
with $\vol(\sigma) := 1$ when $j = 0$.
Hence each $\lambda_{\sigma, a, g}$ extends by continuity to a bounded linear functional on $L^2(\Lambda^j(E_a))$, so $A_V$ extends to a bounded operator of the required finite-sum tensor form.

Now let $\omega$ be any smooth closed $\calE_V$-valued $j$-form on $M$.
If $j = 0$, then $\omega$ is locally constant, so $\widetilde{\Phi}_s^* \omega = \omega$ for all $s$ and $A_V \omega = \Int_0 \omega$.
If $j \ge 1$, then for each fixed $s \in B_\delta(0)$, the smooth homotopy $H_s(t, \tilde{p}) := \widetilde{\Phi}_{ts}(\tilde{p})$ satisfies $\widetilde{\Phi}_s^* \omega - \omega = d \eta_s$, where $\eta_s := \int_0^1 \iota_{\partial_t}(H_s^* \omega)\, dt$ is a smooth $G$-equivariant $V$-valued $(j-1)$-form.
By Stokes' theorem on $\tilde{\sigma}$, $\int_{\tilde{\sigma}} (\widetilde{\Phi}_s^* \omega - \omega) = \int_{\partial \tilde{\sigma}} \eta_s = (\delta_V \Int_{j-1}\eta_s)(\tilde{\sigma})$.
Integrating against $\kappa(s)\, ds$ gives $A_V \omega - \Int_j \omega = \delta_V \bigl(\int_{\R^q} \kappa(s) \Int_{j-1}(\eta_s)\, ds\bigr) \in \im \delta_V$ (the Bochner integral in $V^{l_{j-1}}$ converges because $\eta_s$ is continuous on compact simplices with values in $V$).
Since $Q_{j,V} \delta_V = 0$, we obtain $Q_{j,V} A_V \omega = Q_{j,V} \Int_j \omega$ for every smooth closed $j$-form $\omega$; in particular, $Q_{j,V} A_V|_{\im P_{j,V}} = I_{j,V}$ by \Cref{thm:bfkm}\textup{(i)}.

\paragraph{Step 3: Smooth partition-of-unity Whitney map $W_V$.}
Let $\bar{K}$ be the lifted smooth triangulation of $\bar{M}$.
Because $K$ is a simplicial complex, the open star $\St_K(v)$ of each vertex $v \in K^{(0)}$ is contractible and therefore lifts disjointly to $\bigsqcup_{g \in G} \St_{\bar{K}}(g\tilde{v})$; moreover, $\bar{K}$ is itself a simplicial complex (two lifted simplices with the same vertex set project to the same simplex of $K$ and share a vertex, hence coincide), and a finite intersection $\bigcap_{r=0}^j \St_{\bar{K}}(\tilde{v}_r)$ is nonempty if and only if $\{\tilde{v}_0, \dots, \tilde{v}_j\}$ spans a simplex $\tilde{\sigma}$ of $\bar{K}$, in which case it equals the contractible open star $\St_{\bar{K}}(\tilde{\sigma})$.

Choose a smooth partition of unity $\{\rho_v\}_{v \in K^{(0)}}$ on $M$ subordinate to $\{\St_K(v)\}_{v \in K^{(0)}}$, and lift it $G$-equivariantly to $\{\tilde{\rho}_{\tilde{v}}\}_{\tilde{v} \in \bar{K}^{(0)}}$ with $\supp(\tilde{\rho}_{\tilde{v}}) \subset \St_{\bar{K}}(\tilde{v})$.
Given a cellular $j$-cochain $c \in C^j(K; \calE_V)$ (viewed as a $G$-equivariant map assigning a vector $c_{\tilde{v}_0 \cdots \tilde{v}_j} \in V$ to every ordered $(j+1)$-tuple of vertices spanning a $j$-simplex of $\bar{K}$, alternating in the vertices, and $0$ otherwise), define the smooth $G$-equivariant $V$-valued $j$-form on $\bar{M}$ by
\[
  W_V c := \sum_{\tilde{v}_0, \dots, \tilde{v}_j \in \bar{K}^{(0)}} c_{\tilde{v}_0 \cdots \tilde{v}_j}\,
  \tilde{\rho}_{\tilde{v}_0}\, d\tilde{\rho}_{\tilde{v}_1} \wedge \cdots \wedge d\tilde{\rho}_{\tilde{v}_j}.
\]
Because the sum is locally finite and $G$-equivariant, and only finitely many translates of each compactly supported form $\tilde{\rho}_{\tilde{v}_0} d\tilde{\rho}_{\tilde{v}_1} \wedge \cdots \wedge d\tilde{\rho}_{\tilde{v}_j}$ intersect the compact set $\bigcup_{a=1}^N \overline{\widetilde{E}_a}$, the map $W_V : V^l \to \calH \otimes V$ is a bounded finite-sum tensor operator of the form required in \textup{(i)}.

We verify two identities: $d(W_V c) = W_V(\delta_V c)$ and $\Int_j(W_V c) = c$.
First, since $\sum_{\tilde{v}} \tilde{\rho}_{\tilde{v}} \equiv 1$ and $\sum_{\tilde{v}} d\tilde{\rho}_{\tilde{v}} \equiv 0$, we compute
\begin{align*}
  W_V(\delta_V c)
  &= \sum_{\tilde{v}_0, \dots, \tilde{v}_{j+1}}
     \left(\sum_{r=0}^{j+1} (-1)^r c_{\tilde{v}_0 \cdots \widehat{\tilde{v}_r} \cdots \tilde{v}_{j+1}}\right)
     \tilde{\rho}_{\tilde{v}_0}\, d\tilde{\rho}_{\tilde{v}_1} \wedge \cdots \wedge d\tilde{\rho}_{\tilde{v}_{j+1}} \\
  &= \sum_{\tilde{v}_0, \dots, \tilde{v}_{j+1}} c_{\tilde{v}_1 \cdots \tilde{v}_{j+1}}\,
     \tilde{\rho}_{\tilde{v}_0}\, d\tilde{\rho}_{\tilde{v}_1} \wedge \cdots \wedge d\tilde{\rho}_{\tilde{v}_{j+1}} \\
  &= \sum_{\tilde{v}_1, \dots, \tilde{v}_{j+1}} c_{\tilde{v}_1 \cdots \tilde{v}_{j+1}}\,
     d\tilde{\rho}_{\tilde{v}_1} \wedge \cdots \wedge d\tilde{\rho}_{\tilde{v}_{j+1}}
   = d(W_V c),
\end{align*}
where the first equality extends the sum to all $(j+2)$-tuples $(\tilde{v}_0, \dots, \tilde{v}_{j+1})$ because non-simplex tuples have $\bigcap_{s=0}^{j+1} \St_{\bar{K}}(\tilde{v}_s) = \varnothing$ (so the form vanishes), repeated vertices among $\tilde{v}_1, \dots, \tilde{v}_{j+1}$ kill the wedge product, and when $\tilde{v}_1, \dots, \tilde{v}_{j+1}$ are distinct with $\tilde{v}_0 = \tilde{v}_m$ ($m \ge 1$) the $r = 0$ and $r = m$ terms cancel identically by alternation of $c$ while all other $r$ vanish; in the second equality, every $r \ge 1$ term vanishes upon summing over $\tilde{v}_r$ because $\sum_{\tilde{v}_r} d\tilde{\rho}_{\tilde{v}_r} = 0$.
Second, restrict $W_V c$ to an oriented $j$-simplex $\tilde{\sigma} = [\tilde{v}_0, \dots, \tilde{v}_j]$.
For $j = 0$, $\tilde{\rho}_{\tilde{v}}(\tilde{v}_0) = \delta_{\tilde{v}, \tilde{v}_0}$, so $(W_V c)(\tilde{v}_0) = c_{\tilde{v}_0}$.
For $j \ge 1$, every vertex $\tilde{w} \notin \{\tilde{v}_0, \dots, \tilde{v}_j\}$ satisfies $\tilde{\sigma} \cap \St_{\bar{K}}(\tilde{w}) = \varnothing$, so $\tilde{\rho}_{\tilde{w}}|_{\tilde{\sigma}} \equiv 0$.
Thus on $\tilde{\sigma}$, $\sum_{r=0}^j \tilde{\rho}_{\tilde{v}_r} \equiv 1$ and $d\tilde{\rho}_{\tilde{v}_0} = -\sum_{r=1}^j d\tilde{\rho}_{\tilde{v}_r}$, and summing over all $(j+1)!$ permutations $\pi \in S_{j+1}$ gives
\[
  (W_V c)|_{\tilde{\sigma}}
  = c_{\tilde{v}_0 \cdots \tilde{v}_j} \sum_{\pi \in S_{j+1}} \sgn(\pi)\, \tilde{\rho}_{\tilde{v}_{\pi(0)}}\, d\tilde{\rho}_{\tilde{v}_{\pi(1)}} \wedge \cdots \wedge d\tilde{\rho}_{\tilde{v}_{\pi(j)}}
  = c_{\tilde{v}_0 \cdots \tilde{v}_j} \, F_{\tilde{\sigma}}^*\bigl(j!\, du_1 \wedge \cdots \wedge du_j\bigr),
\]
where $F_{\tilde{\sigma}} : \tilde{\sigma} \to \Delta^j$ is the smooth map $p \mapsto (\tilde{\rho}_{\tilde{v}_0}(p), \dots, \tilde{\rho}_{\tilde{v}_j}(p))$ into the standard simplex $\Delta^j = \{(u_0, \dots, u_j) \in \R_{\ge 0}^{j+1} : \sum u_r = 1\}$.
Because $\tilde{\rho}_{\tilde{v}_r}$ vanishes on the face of $\tilde{\sigma}$ opposite $\tilde{v}_r$, $F_{\tilde{\sigma}}$ maps each proper face of $\tilde{\sigma}$ into the corresponding face of $\Delta^j$; hence the straight-line homotopy $H_t(p) := (1 - t)u(p) + t F_{\tilde{\sigma}}(p)$ from the barycentric chart $u : \tilde{\sigma} \xrightarrow{\sim} \Delta^j$ to $F_{\tilde{\sigma}}$ also maps every proper face of $\tilde{\sigma}$ into a $(j-1)$-dimensional face of $\Delta^j$, where the pullback of the closed $j$-form $\omega_0 := j!\, du_1 \wedge \cdots \wedge du_j$ vanishes identically.
By Stokes' theorem on $[0, 1] \times \tilde{\sigma}$,
\[
  \int_{\tilde{\sigma}} W_V c
  = c_{\tilde{v}_0 \cdots \tilde{v}_j} \int_{\tilde{\sigma}} F_{\tilde{\sigma}}^* \omega_0
  = c_{\tilde{v}_0 \cdots \tilde{v}_j} \int_{\Delta^j} j!\, du_1 \wedge \cdots \wedge du_j
  = c_{\tilde{v}_0 \cdots \tilde{v}_j}.
\]
Hence $\Int_j(W_V c) = c$.

\paragraph{Step 4: Hodge decomposition and verification of $\theta_{j,V} = P_{j,V} W_V|_{\im Q_{j,V}}$.}
In $\calH_{j,V}$, let $\calE^{\mathrm{ex}}_V := \overline{d(C^\infty(\Lambda^{j-1}(M; \calE_V)))}^{L^2}$ and $\calE^{\mathrm{coex}}_V := \overline{d^*(C^\infty(\Lambda^{j+1}(M; \calE_V)))}^{L^2}$ (with zero for out-of-range degrees).
Integration by parts gives $\calE^{\mathrm{ex}}_V \perp \calE^{\mathrm{coex}}_V$.
Every harmonic form $\omega \in \im P_{j,V}$ is smooth and satisfies $\norm{d\omega}^2 + \norm{d^*\omega}^2 = \ip{\Delta^{\an}_j \omega}{\omega} = 0$, so $d\omega = d^*\omega = 0$ and $\omega \perp (\calE^{\mathrm{ex}}_V \oplus \calE^{\mathrm{coex}}_V)$.
Conversely, if $\omega \perp (\calE^{\mathrm{ex}}_V \oplus \calE^{\mathrm{coex}}_V)$, then $\ip{\omega}{\Delta^{\an}_j \phi} = 0$ for every smooth $\phi \in C^\infty(\Lambda^j(M; \calE_V))$; by essential self-adjointness of $\Delta^{\an}_j$ (\Cref{thm:bfkm}\textup{(i)}), $\omega \in \ker(\overline{\Delta^{\an}_j}) = \im P_{j,V}$.
Thus $\calH_{j,V} = \im P_{j,V} \oplus \calE^{\mathrm{ex}}_V \oplus \calE^{\mathrm{coex}}_V$ orthogonally.

Now let $c \in \im Q_{j,V} = \ker(\Delta_{K,j}(V)) \subset \ker(\delta_V)$.
By Step~3, $W_V c$ is a smooth closed $j$-form ($d W_V c = W_V \delta_V c = 0$), hence orthogonal to $\calE^{\mathrm{coex}}_V$, so $W_V c - P_{j,V} W_V c \in \calE^{\mathrm{ex}}_V$.
For every smooth $(j-1)$-form $\alpha$, $d\alpha$ is smooth and closed, so Step~2 and Stokes' theorem give $Q_{j,V} A_V(d\alpha) = Q_{j,V} \Int_j(d\alpha) = Q_{j,V} \delta_V(\Int_{j-1}\alpha) = 0$.
Since $Q_{j,V} A_V$ is bounded, it vanishes on $\calE^{\mathrm{ex}}_V$, yielding
\[
  I_{j,V}(P_{j,V} W_V c) = Q_{j,V} A_V(P_{j,V} W_V c) = Q_{j,V} A_V(W_V c) = Q_{j,V} \Int_j(W_V c) = Q_{j,V} c = c.
\]
Since $I_{j,V}$ is an isomorphism (\Cref{thm:bfkm}\textup{(i)}), it follows that $P_{j,V} W_V|_{\im Q_{j,V}} = I_{j,V}^{-1} = \theta_{j,V}$, proving \textup{(ii)}.

\paragraph{Step 5: Local monotone harmonic upper approximants $D_{r,V}$.}
On each strongly geodesically convex ball $U_a$ ($1 \le a \le N$), choose a countable family of compactly supported smooth scalar $(j-1)$-forms and $(j+1)$-forms whose finite linear combinations are dense in $C_c^\infty(\Lambda^{j\pm 1}(U_a))$ with respect to the $H^1(U_a)$-norm (omitting out-of-range degrees).
Enumerate the union over $a = 1, \dots, N$ and both degrees as $(\varphi_k)_{k \ge 1}$, with $\supp(\varphi_k) \subset U_{a_k}$.
For each $k \ge 1$, define $S_{k,V} : V \to \calH_{j,V}$ by applying $d$ (if $\varphi_k$ has degree $j - 1$) or $d^*$ (if $\varphi_k$ has degree $j + 1$) to $\varphi_k \otimes v$ in the flat trivialization over $\widetilde{U}_{a_k}$ and extending by zero outside $U_{a_k}$.
Because each intersection $U_{a_k} \cap E_b$ is contained in the connected overlap $U_{a_k} \cap U_b$ where the trivialization transition is a single constant group element $g_{b, a_k} \in G$, each $S_{k,V}$ has the finite-sum tensor form $\sum_{b : U_{a_k} \cap E_b \neq \varnothing} \xi_{k,b} \otimes L_{g_{b, a_k}}$ (with $\xi_{k,b} \in L^2(\Lambda^j(E_b))$ independent of $V$), and satisfies $\norm{S_{k,V}} = b_k$ where $b_k := \norm{d\varphi_k}_{L^2}$ (or $\norm{d^*\varphi_k}_{L^2}$) is independent of $V$.

We check that $\overline{\spn}_{k \ge 1} \im(S_{k,V}) = \calE^{\mathrm{ex}}_V \oplus \calE^{\mathrm{coex}}_V = (\im P_{j,V})^\perp$.
Every $\im(S_{k,V})$ clearly lies in $\calE^{\mathrm{ex}}_V \oplus \calE^{\mathrm{coex}}_V$.
Conversely, given any smooth form $\alpha \in C^\infty(\Lambda^{j-1}(M; \calE_V))$, pick a smooth partition of unity $\{\chi_a\}_{a=1}^N$ subordinate to $\{U_a\}$ so $\alpha = \sum_a \chi_a \alpha$.
In the flat trivialization on $U_a$, expand $\chi_a \alpha$ along an orthonormal basis of $V$; by dominated convergence on the compact set $\supp(\chi_a)$, its finite-rank projections converge to $\chi_a \alpha$ in $H^1(U_a; \Lambda^{j-1} \otimes V)$.
Each finite-rank projection is a finite sum of scalar forms in $C_c^\infty(\Lambda^{j-1}(U_a))$ tensored with vectors in $V$, which can be approximated arbitrarily closely in $H^1(U_a)$ by finite linear combinations of the test forms $\varphi_k$.
Because $d$ (and identically $d^*$ on $(j+1)$-forms) is bounded from $H^1(U_a)$ to $L^2(U_a)$, $\overline{\spn}_{k \ge 1} \im(S_{k,V}) = (\im P_{j,V})^\perp$.

Finally, for every integer $r \ge 1$ set
\[
  K_{r,V} := \sum_{k=1}^{r} 2^{-k}(1 + b_k^2)^{-1} S_{k,V} S_{k,V}^*,
  \qquad
  K_V := \sum_{k=1}^{\infty} 2^{-k}(1 + b_k^2)^{-1} S_{k,V} S_{k,V}^*,
  \qquad
  D_{r,V} := (I - K_{r,V})^r.
\]
Each $S_{k,V} S_{k,V}^*$ is a finite sum of rank-$1$ operators on $\calH$ tensored with $L_g$, so $K_{r,V}$ and $D_{r,V}$ have the finite-sum tensor form required in \textup{(i)}.
Since $0 \le (1 + b_k^2)^{-1} S_{k,V} S_{k,V}^* \le I$, we have $0 \le K_{r,V} \le K_V \le I$ and $\norm{K_V - K_{r,V}} \le \sum_{k > r} 2^{-k} = 2^{-r}$.
Moreover, $K_V \omega = 0$ if and only if $S_{k,V}^* \omega = 0$ for all $k \ge 1$, i.e., $\omega \perp \overline{\spn}_k \im(S_{k,V}) = (\im P_{j,V})^\perp$, so $\ker(K_V) = \im P_{j,V}$.
Because every $S_{k,V}$ has range orthogonal to $\im P_{j,V}$, we have $K_{r,V} P_{j,V} = 0$, so $P_{j,V}$ commutes with $I - K_{r,V}$ and $P_{j,V} \le I - K_{r,V} \le I$; taking $r$-th powers yields $P_{j,V} \le D_{r,V} \le I$.
By the telescoping identity for contractions,
\[
  \norm{D_{r,V} - (I - K_V)^r} \le r \norm{K_V - K_{r,V}} \le r 2^{-r} \xrightarrow{\;r \to \infty\;} 0,
\]
and by the spectral theorem for the positive contraction $I - K_V$ with $1$-eigenspace $\ker(K_V) = \im P_{j,V}$, $(I - K_V)^r \to P_{j,V}$ strongly as $r \to \infty$.
Therefore $D_{r,V} \to P_{j,V}$ strongly, completing the proof of \Cref{prop:local-derham}.
\end{proof}

\section{Chain-Homotopy Transfer and Proof of \texorpdfstring{\Cref{thm:main}}{Theorem 1.3}}\label{sec:counterexample}

In this section we prove \Cref{thm:main}.
Following our top-down organization, we first state the three remaining modular ingredients: finite-level chain-homotopy torsion transfer (\Cref{prop:chain-homotopy-finite}), odd-dimensional thickening doubling transfer (\Cref{prop:doubling}), and the Heisenberg $3$-nilmanifold base estimate (\Cref{lem:nilmanifold}).
We immediately deduce \Cref{thm:main} from these ingredients together with \Cref{thm:heisenberg}, and then prove \Cref{prop:chain-homotopy-finite,prop:doubling} and \Cref{lem:nilmanifold} in \Cref{subsec:ch-finite,subsec:doubling,subsec:nilmanifold}.

\thmmain*

\begin{proposition}[Finite-Level Chain-Homotopy Torsion Difference]\label{prop:chain-homotopy-finite}
Let $G$ be a discrete group, let $F : C \to D$ be a $\Z G$-chain homotopy equivalence between nonnegatively graded bounded finite-rank based free right $\Z G$-chain complexes, and let $(X_i)_{i \ge 1}$ be any Farber sequence of nonempty finite left $G$-sets.
Write $C_i := C \otimes_{\Z G} \Z[X_i]$ and $D_i := D \otimes_{\Z G} \Z[X_i]$ with their induced orthonormal $\Z$-bases.
Then:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item The sequence $\abs{X_i}^{-1}\bigl(T(C_i) - T(D_i)\bigr)$ converges as $i \to \infty$ to a finite limit depending only on $(C, D, F)$ and independent of the Farber sequence $(X_i)$.
  \item There exists a constant $L > 0$, depending only on $(C, D, F)$, such that for every $i \ge 1$,
  \[
    \abs{T(C_i) - T(D_i)} \le L \sum_{j} b_j(C_i),
  \]
  where $b_j(C_i) := \dim_{\R} H_j(C_i; \R)$.
  In particular, if $b_j(C_i)/\abs{X_i} \to 0$ for every $j$, then $\abs{X_i}^{-1}(T(C_i) - T(D_i)) \to 0$ as $i \to \infty$.
\end{enumerate}
\end{proposition}

\begin{proposition}[Odd-Dimensional Thickening Doubling Transfer]\label{prop:doubling}
Let $K$ be a finite connected $r$-dimensional CW complex equipped with an epimorphism $\pi_1(K) \twoheadrightarrow G$, and let $d$ be an odd integer satisfying $d + 1 \ge \max(6, 2r + 2)$.
Then there exists a closed, connected, oriented, smooth $d$-manifold $M$ with $\pi_1(M) \cong \pi_1(K)$ such that, for any fixed Riemannian metric on $M$ and any Farber sequence $(X_i)_{i \ge 1}$ of nonempty finite left $G$-sets (with finite covers $K_i, M_i$ lifted via the induced epimorphism $\pi_1(M) \cong \pi_1(K) \twoheadrightarrow G$):
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $H_j(M_i; \Z) \cong H_j(K_i; \Z)$ for all $j \le r$ and all $i \ge 1$;
  \item $\rho^{\Z}(M_i) = 2\rho^{\Z}(K_i)$ for all $i \ge 1$;
  \item there exists a constant $c \in \R$ independent of $(X_i)$ such that
  \[
    \frac{\log T_{\an}(M_i)}{\abs{X_i}} = \frac{\log T_{\topinv}(M_i)}{\abs{X_i}} = \frac{2 T(K_i)}{\abs{X_i}} + c + o(1)
    \qquad \text{as } i \to \infty;
  \]
  moreover, if $b_j(M_i)/\abs{X_i} \to 0$ for every $0 \le j \le d$, then $c = 0$ and the $o(1)$ error is $O\bigl(\abs{X_i}^{-1}\sum_{j=0}^d b_j(M_i)\bigr)$.
\end{enumerate}
\end{proposition}

\begin{lemma}[Heisenberg $3$-Nilmanifold Base Complex]\label{lem:nilmanifold}
Let $G = H_3(\Z)$ and let $N := G \backslash H_3(\R)$ be the closed, connected, oriented, smooth $3$-dimensional Heisenberg nilmanifold, equipped with a fixed finite smooth triangulation and base vertex $v_0$.
For each $a \ge 1$, set $n := 2^a$, $G_a := \ker(G \to H_3(\Z/n\Z))$, and $N_a := G_a \backslash H_3(\R)$.
Then the universal cover $\widetilde{N} = H_3(\R)$ is contractible, and for every $a \ge 1$:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $H_0(N_a; \Z) \cong H_3(N_a; \Z) \cong \Z$, $H_1(N_a; \Z) \cong \Z^2 \oplus (\Z/n\Z)$, and $H_2(N_a; \Z) \cong \Z^2$, so $\rho^{\Z}(N_a) = -\log n$;
  \item $T(N_a) = O(\log n)$ as $a \to \infty$.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of \Cref{thm:main} assuming \Cref{prop:doubling}, \Cref{lem:nilmanifold}, and \Cref{thm:heisenberg}]
Let $G = H_3(\Z)$, let $m \ge 2$ be a fixed integer, and let $A = (1 - x^3 z^{-1})(m - t)(1 - x) \in \Z G$ be the group-ring element of \Cref{thm:heisenberg}.
Starting from the smoothly triangulated Heisenberg $3$-nilmanifold $N$ of \Cref{lem:nilmanifold} with base vertex $v_0$, construct a finite connected $3$-dimensional CW complex $K$ as follows.
First wedge a $2$-sphere $S^2$ to $N$ at $v_0$, forming $K' := N \vee S^2$ (so $\pi_1(K') \cong \pi_1(N) = G$ and the universal cover $\widetilde{K}'$ attaches a copy $g \cdot \widetilde{S}^2$ at each lift $g\tilde{v}_0$ of $v_0$).
Write $A = \sum_{g \in F} c_g g$ ($c_g \in \Z$, $F \subset G$ finite).
For each $g \in F$, pick a cellular path in the $1$-skeleton $\widetilde{N}^{(1)}$ from $\tilde{v}_0$ to $g^{-1}\tilde{v}_0$, and form the based map $(S^2, *) \to (\widetilde{N}^{(1)} \cup g^{-1}\widetilde{S}^2, \tilde{v}_0)$ running along this path and wrapping around $g^{-1}\widetilde{S}^2$ with degree $c_g$.
Take the based pinch-sum of these finitely many maps to obtain $\tilde{f} : (S^2, *) \to (\widetilde{N}^{(1)} \cup \bigcup_{g \in F} g^{-1}\widetilde{S}^2, \tilde{v}_0) \subset \widetilde{K}'$, project to $f : S^2 \to K'$, and attach a single $3$-cell $e^3$ along $f$ to obtain $K := K' \cup_f e^3$.

Attaching a $2$-sphere at a $0$-cell and then a $3$-cell leaves $\pi_1$ unchanged, so $\pi_1(K) \cong G$.
Because the image of $\tilde{f}$ avoids the interiors of all $2$-simplices of $\widetilde{N}$, the lifted cellular boundary of $\tilde{e}^3$ has zero component on $C_2(\widetilde{N})$ and equals $\sum_{g \in F} c_g (g^{-1} \cdot [\widetilde{S}^2]) = [\widetilde{S}^2] \cdot A$ in right $\Z G$-module notation, while $\partial_2([\widetilde{S}^2]) = 0$.
Thus the based free right $\Z G$-cellular chain complex of $\widetilde{K}$ splits orthogonally as
\[
  C(\widetilde{K}) = C(\widetilde{N}) \oplus \bigl(0 \to \Z G \xrightarrow{\;A\;} \Z G \to 0\bigr),
\]
with the added summand in degrees $3 \to 2$.
Tensoring with $\Z[U_n]$ ($U_n = G/G_a$, $n = 2^a$, $\abs{U_n} = n^3$) yields
\[
  C(K_a) = C(N_a) \oplus \bigl(0 \to \Z[U_n] \xrightarrow{\;L_A\;} \Z[U_n] \to 0\bigr).
\]
By \Cref{lem:nilmanifold}\textup{(i)}, $H_2(N_a; \Z) \cong \Z^2$ is torsion-free, so $H_2(K_a; \Z) \cong \Z^2 \oplus \coker(L_A)$ and $H_3(K_a; \Z) \cong \Z \oplus \ker_{\Z}(L_A)$ (torsion-free), while $H_0(K_a; \Z) \cong \Z$ and $H_1(K_a; \Z) \cong \Z^2 \oplus (\Z/n\Z)$.
Using \eqref{eq:torsion-defs}, \Cref{lem:nilmanifold}\textup{(ii)}, and the sign $(-1)^{3+1} = +1$ for the degree $3 \to 2$ differential $L_A$, we obtain
\begin{align}
  n^{-3}\log\abs{\Tor_{\Z} H_2(K_a; \Z)} &= \calT_n, \label{eq:Ka-H2} \\
  n^{-3}\rho^{\Z}(K_a) &= \calT_n - n^{-3}\log n, \label{eq:Ka-rho} \\
  n^{-3} T(K_a) &= \calL_n + O(n^{-3}\log n). \label{eq:Ka-T}
\end{align}
Furthermore, by \eqref{eq:ker-dim} in the proof of \Cref{thm:heisenberg}, $\dim_{\C}\ker(L_A) = \dim_{\C}\coker(L_A \otimes \C) = n^2$, so $b_0(K_a) = 1$, $b_1(K_a) = 2$, $b_2(K_a) = 2 + n^2$, and $b_3(K_a) = 1 + n^2$; in particular, $b_j(K_a) = O(n^2)$ for all $j \in \{0, 1, 2, 3\}$.

Now apply \Cref{prop:doubling} to the $3$-dimensional CW complex $K$ with $r = 3$, odd dimension $d = 7$ (note $d + 1 = 8 = \max(6, 2\cdot 3 + 2)$), and the identity epimorphism $\pi_1(K) = G \to G$.
This produces a closed, connected, oriented, smooth $7$-manifold $M$ with $\pi_1(M) \cong G$.
The normal residual chain $(G_a)_{a \ge 1}$ gives the Farber sequence $X_a := U_n = G/G_a$ of size $n^3$, with finite regular covers $M_a = G_a \backslash \widetilde{M}$.
By \Cref{prop:doubling}\textup{(i)}, $H_j(M_a; \Z) \cong H_j(K_a; \Z)$ for $0 \le j \le 3$.
Hence $b_j(M_a) = b_j(K_a) = O(n^2)$ for $0 \le j \le 3$, and by ordinary Poincar\'e duality on the closed oriented $7$-manifold $M_a$, $b_j(M_a) = b_{7-j}(M_a) = O(n^2)$ for $4 \le j \le 7$ as well.

We verify $L^2$-acyclicity, determinant class, and non-asphericity of $M$:
\begin{itemize}
  \item \emph{$L^2$-acyclicity and determinant class:} Fix a smooth triangulation $T_M$ of $M$ (\Cref{thm:triangulation}).
  For each $0 \le j \le 7$, the combinatorial Laplacian $\Delta_{T_M, j}$ is a positive semidefinite integer $\Z G$-matrix.
  By \Cref{lem:spectral}\textup{(ii)}--\textup{(iii)}, $(\widetilde{M}, \calN(G))$ is of determinant class (via \Cref{thm:bfkm}\textup{(ii)}), and
  \[
    b_j^{(2)}(\widetilde{M}; \calN(G)) = \mu_{\Delta_{T_M, j}(V_\infty)}(\{0\})
    = \lim_{a \to \infty} \mu_{\Delta_{T_M, j}(V_a)}(\{0\})
    = \lim_{a \to \infty} \frac{b_j(M_a)}{n^3} = \lim_{a \to \infty} O(n^{-1}) = 0.
  \]
  \item \emph{Non-asphericity:} Suppose for the sake of contradiction that $M$ is aspherical.
  Then both $M$ and $N$ are connected CW complexes with contractible universal covers and isomorphic fundamental groups $\pi_1(M) \cong G \cong \pi_1(N)$.
  Realizing the group isomorphism and its inverse on $1$-skeleta, extending over $2$-cells by the group relations, and extending over all higher cells using $\pi_j(N) = \pi_j(M) = 0$ ($j \ge 2$) produces cellular maps $M \to N$ and $N \to M$ whose composites are homotopic to the identities by the same cell-by-cell obstruction argument.
  Thus $M \simeq N$, contradicting $H_7(M; \Z) \cong \Z \neq 0 = H_7(N; \Z)$.
\end{itemize}

Finally, combining \eqref{eq:Ka-H2}--\eqref{eq:Ka-T} with \Cref{prop:doubling}\textup{(i)}--\textup{(iii)} (using $b_j(M_a)/n^3 = O(n^{-1}) \to 0$, so $c = 0$) gives
\begin{align*}
  n^{-3}\log\abs{\Tor_{\Z} H_2(M_a; \Z)} &= \calT_n, \\
  n^{-3}\rho^{\Z}(M_a) &= 2\calT_n - 2 n^{-3}\log n, \\
  n^{-3}\log T_{\an}(M_a) = n^{-3}\log T_{\topinv}(M_a) &= 2\calL_n + O(n^{-1}).
\end{align*}
Substituting the even and odd subsequence limits of $\calL_{2^a}$ and $\calT_{2^a}$ from \Cref{thm:heisenberg} proves claims \textup{(i)}, \textup{(ii)}, and \textup{(iii)} of \Cref{thm:main}.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{prop:chain-homotopy-finite}}{Proposition 6.1}}\label{subsec:ch-finite}

\begin{proof}[Proof of \Cref{prop:chain-homotopy-finite}]
We first derive an exact lattice-covolume formula for any bounded finite-rank based free $\Z$-chain complex $E_* = (E_j, \partial_j)$ with orthonormal $\Z$-bases (supported in degrees $0 \le j \le N$).
For each degree $j$, let $Z_j := \ker(\partial_j : E_j \to E_{j-1})$ and $B_j := \im(\partial_{j+1} : E_{j+1} \to E_j)$ be the integer cycle and boundary lattices, with logarithmic covolumes $z_j := \log\covol(Z_j)$ and $b_j := \log\covol(B_j)$ inside their real spans (zero for trivial lattices), and set $a_j := \log\abs{\Tor_{\Z} H_j(E_*)}$.
Let $\calH_j := (Z_j \otimes \R) \cap (B_j \otimes \R)^\perp$ be the real harmonic subspace, and let $\Lambda_j := \pi_{\calH_j}(Z_j) \subset \calH_j$ be the orthogonal projection of $Z_j$ onto $\calH_j$, with logarithmic covolume $h_j := \log\covol(\Lambda_j)$.

The saturation $\overline{B}_j := Z_j \cap (B_j \otimes \R)$ is a primitive sublattice of $Z_j$ of index $[\overline{B}_j : B_j] = \abs{\Tor_{\Z} H_j(E_*)} = e^{a_j}$, so $\log\covol(\overline{B}_j) = b_j - a_j$.
Because $\ker(\pi_{\calH_j}|_{Z_j}) = \overline{B}_j$, decomposing a $\Z$-basis of $Z_j$ into a basis of $\overline{B}_j$ and lifts of a basis of $\Lambda_j$ gives
\[
  z_j = b_j - a_j + h_j \qquad (0 \le j \le N).
\]
In particular, since $Z_0 = E_0$ is unimodular ($z_0 = 0$), we have $b_0 = a_0 - h_0$, while $B_N = 0$ gives $b_N = 0$.
Furthermore, for every $j \ge 1$, $Z_j$ is primitive in the unimodular lattice $E_j$, so $\pi_{Z_j^\perp}(E_j)$ has covolume $e^{-z_j}$ and is mapped bijectively by $\partial_j$ onto $B_{j-1}$ with Jacobian $\detp(\partial_j)$; hence $\log\detp(\partial_j) = b_{j-1} + z_j = b_{j-1} + b_j - a_j + h_j$.
Taking the alternating sum over $j = 1, \dots, N$, all terms $b_1, \dots, b_{N-1}$ cancel telescopically and $b_N = 0$, leaving $+b_0 = a_0 - h_0$ plus $\sum_{j=1}^N (-1)^{j+1}(-a_j + h_j)$, i.e.,
\begin{equation}\label{eq:exact-lattice-torsion}
  T(E_*) = \sum_{j=0}^{N} (-1)^j (a_j - h_j).
\end{equation}

Now apply \eqref{eq:exact-lattice-torsion} to $C_i$ and $D_i$.
Because $F_i := F \otimes_{\Z G} \id_{\Z[X_i]} : C_i \to D_i$ is a $\Z$-chain homotopy equivalence, it induces isomorphisms $H_j(C_i; \Z) \xrightarrow{\sim} H_j(D_i; \Z)$ for every $j$, so $a_j(C_i) = a_j(D_i)$.
Moreover, $\pi_{\calH_j}$ identifies $H_j(C_i; \Z)/\Tor \xrightarrow{\sim} \Lambda_j(C_i)$ and $H_j(D_i; \Z)/\Tor \xrightarrow{\sim} \Lambda_j(D_i)$ canonically.
For any $z \in Z_j(C_i)$, writing $z = \Pi_{C,j,i} z + u$ with $u \in B_j(C_i) \otimes \R$, we have $F_{j,i} u \in B_j(D_i) \otimes \R \perp \calH_j(D_i)$, so $\Pi_{D,j,i} F_{j,i}(\Pi_{C,j,i} z) = \Pi_{D,j,i} F_{j,i} z$.
Therefore the harmonic map $\Phi_{j,i} := \Pi_{D,j,i} F_{j,i}|_{\calH_j(C_i)} : \calH_j(C_i) \xrightarrow{\sim} \calH_j(D_i)$ maps the lattice $\Lambda_j(C_i)$ bijectively onto $\Lambda_j(D_i)$, whence
\[
  h_j(D_i) - h_j(C_i) = \log\abs{\det \Phi_{j,i}} = \frac{1}{2}\Tr_{\calH_j(C_i)}\log(\Phi_{j,i}^* \Phi_{j,i}).
\]
Define the positive self-adjoint operator on $C_{i,j} \otimes \C$ by
\[
  B_{j,i} := (I - \Pi_{C,j,i}) + \Pi_{C,j,i} F_{j,i}^* \Pi_{D,j,i} F_{j,i} \Pi_{C,j,i}.
\]
Because $F$ has a fixed $\Z G$-chain homotopy inverse $H : D \to C$, the harmonic inverse $\Phi_{j,i}^{-1} = \Pi_{C,j,i} H_{j,i}|_{\calH_j(D_i)}$ and $\Phi_{j,i}$ both have operator norms bounded uniformly in $i$ by a constant $M_1 > 1$ depending only on $(F, H)$.
The exact same argument on $L^2$-harmonic chains (since $F_{j,\infty}$ and $H_{j,\infty}$ preserve closures of boundaries, which are orthogonal to $L^2$-harmonic spaces) shows that $\Phi_{j,\infty} := \Pi_{D,j,\infty} F_{j,\infty}|_{\calH_j(C_\infty)}$ is invertible with inverse $\Pi_{C,j,\infty} H_{j,\infty}|_{\calH_j(D_\infty)}$ and norms at most $M_1$.
Hence $\spec(B_{j,i}) \subseteq [M_1^{-2}, M_1^2]$ for all $i \ge 1$ as well as $\spec(B_{j,\infty}) \subseteq [M_1^{-2}, M_1^2]$, and \eqref{eq:exact-lattice-torsion} yields
\begin{equation}\label{eq:T-diff-exact}
  T(C_i) - T(D_i) = \sum_{j=0}^{N} (-1)^j \bigl(h_j(D_i) - h_j(C_i)\bigr)
  = \frac{1}{2}\sum_{j=0}^{N} (-1)^j \Tr\log B_{j,i}.
\end{equation}

Claim~\textup{(ii)} follows immediately from \eqref{eq:T-diff-exact}: because $\log B_{j,i}$ vanishes on $(\im \Pi_{C,j,i})^\perp$ and satisfies $\norm{\log B_{j,i}} \le 2\log M_1$, we have $\abs{\Tr\log B_{j,i}} \le (2\log M_1) \dim(\im \Pi_{C,j,i}) = (2\log M_1) b_j(C_i)$, so \textup{(ii)} holds with $L := \log M_1$.

For claim~\textup{(i)}, note that $\Pi_{C,j,i} = \one_{\{0\}}(\Delta_{C,j,i})$ and $\Pi_{D,j,i} = \one_{\{0\}}(\Delta_{D,j,i})$, where $\Delta_{C,j}$ and $\Delta_{D,j}$ are fixed positive semidefinite integer group-ring matrices with spectrum in $[0, M_0]$ ($M_0 > 1$).
By the exact same uniform trace-norm approximation $(I - \Delta / M_0)^p \to \one_{\{0\}}(\Delta)$ proved in Step~1 of \Cref{thm:metric-convergence} (using \Cref{lem:spectral}\textup{(ii)} and noting that $\tau_V(XY) = \tau_V(YX)$ holds equally for rectangular matrices whose products are square because $\tau_V$ is not divided by rank), every fixed power $\abs{X_i}^{-1}\Tr(B_{j,i}^k)$ converges as $i \to \infty$ to the sequence-independent $\calN(G)$-trace $\tau_{V_\infty}(B_{j,\infty}^k)$.
Uniform polynomial approximation of $\log t$ on $[M_1^{-2}, M_1^2]$ (which contains both $\spec(B_{j,i})$ and $\spec(B_{j,\infty})$) then gives $\abs{X_i}^{-1}\Tr\log B_{j,i} \to \tau_{V_\infty}(\log B_{j,\infty})$ for each $j$, and substituting into \eqref{eq:T-diff-exact} proves \textup{(i)}.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{prop:doubling}}{Proposition 6.2}}\label{subsec:doubling}

\begin{proof}[Proof of \Cref{prop:doubling}]
Apply \Cref{thm:splitting} with $k := d + 1 \ge \max(6, 2r + 2)$ to obtain a closed, connected, oriented, smooth $d$-manifold $M$ with $\pi_1(M) \cong \pi_1(K)$, a smooth triangulation $T_M$ of $M$, and a $\Z G$-chain homotopy equivalence
\[
  C(\bar{M}) \simeq C(\bar{K}) \oplus C(\bar{K})^{d-*}.
\]
Tensoring with $\Z[X_i]$ preserves chain homotopy equivalence.
Because $L_{g^{-1}} = L_g^\top$ on $\Z[X_i]$, the tensored dual complex $C(\bar{K})^{d-*} \otimes_{\Z G} \Z[X_i]$ is the reversed dual integer chain complex $C(K_i)^{d-*}$, whose degree-$j$ module is $C_{d-j}(K_i)^*$ and whose degree-$j$ differential is (up to sign) the transpose $\partial_{K_i,\, d + 1 - j}^\top$.

Since $C(K_i)$ is supported in degrees $[0, r]$, the dual summand $C(K_i)^{d-*}$ is supported in degrees $[d - r, d]$.
As $d \ge 2r + 1$, we have $d - r \ge r + 1 > r$, so $H_j(C(K_i)^{d-*}; \Z) = 0$ for all $j \le r$, proving \textup{(i)}.

For \textup{(ii)}, the Universal Coefficient Theorem (or the Smith normal form of the transposed differentials) gives $\Tor_{\Z} H_j(C(K_i)^{d-*}; \Z) \cong \Tor_{\Z} H_{d - j - 1}(K_i; \Z)$ for every $0 \le j \le d$.
Because $d$ is odd, $(-1)^j = (-1)^{d - j - 1}$, so $\rho^{\Z}(C(K_i)^{d-*}) = \rho^{\Z}(K_i)$, and hence $\rho^{\Z}(M_i) = \rho^{\Z}(K_i) + \rho^{\Z}(C(K_i)^{d-*}) = 2\rho^{\Z}(K_i)$.

For \textup{(iii)}, each differential $\partial_{K_i, d+1-j}^\top$ has the same positive singular values as $\partial_{K_i, d+1-j}$, and since $d$ is odd, $(-1)^{j+1} = (-1)^{(d+1-j)+1}$.
Therefore
\[
  T\bigl(C(K_i) \oplus C(K_i)^{d-*}\bigr) = T(K_i) + T(C(K_i)^{d-*}) = 2 T(K_i).
\]
By \Cref{prop:chain-homotopy-finite}\textup{(i)}, $\abs{X_i}^{-1}(T(M_i) - 2T(K_i))$ converges to a sequence-independent constant $c_1 \in \R$.
By \eqref{eq:laplacian-to-diff} and \Cref{thm:bfkm}\textup{(iii)} applied to the smooth triangulation $T_M$ and any fixed Riemannian metric on $M$,
\[
  \frac{\log T_{\an}(M_i)}{\abs{X_i}} = \frac{\log T_{\topinv}(M_i)}{\abs{X_i}}
  = \frac{T(M_i)}{\abs{X_i}} + \frac{1}{2}\sum_{j=0}^{d} (-1)^j \frac{1}{\abs{X_i}} \Tr_{\im Q_{j,V_i}} \log(\theta_{j,V_i}^* \theta_{j,V_i}).
\]
By \Cref{thm:metric-convergence}, the second sum converges to the sequence-independent limit
\[
  c_2 := \frac{1}{2}\sum_{j=0}^{d} (-1)^j \tr_{\calN(G),\, \im Q_{j,V_\infty}}\log(\theta_{j,V_\infty}^* \theta_{j,V_\infty}),
\]
proving the first statement of \textup{(iii)} with $c := c_1 + c_2$.

Finally, suppose $b_j(M_i)/\abs{X_i} \to 0$ for all $0 \le j \le d$.
By \Cref{prop:chain-homotopy-finite}\textup{(ii)}, $\abs{T(M_i) - 2T(K_i)} \le L \sum_{j=0}^d b_j(M_i)$, so $c_1 = 0$ and the difference is $O(\abs{X_i}^{-1}\sum_j b_j(M_i))$.
Likewise, for each $0 \le j \le d$, let $0 < c_{\met,j} \le 1 \le C_{\met,j}$ be the uniform spectral bounds in \eqref{eq:theta-uniform-bounds} of \Cref{thm:metric-convergence}, and set $L' := \max_{0 \le j \le d}\max(\abs{\log c_{\met,j}}, \abs{\log C_{\met,j}})$.
Then $\norm{\log(\theta_{j,V_i}^* \theta_{j,V_i})} \le L'$ on $\im Q_{j,V_i}$ uniformly in $i$ and $j$, so
\[
  \abs{\Tr_{\im Q_{j,V_i}} \log(\theta_{j,V_i}^* \theta_{j,V_i})} \le L' \dim(\im Q_{j,V_i}) = L' b_j(M_i).
\]
Hence $c_2 = 0$ and the metric term is also $O(\abs{X_i}^{-1}\sum_j b_j(M_i))$, completing the proof.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{lem:nilmanifold}}{Lemma 6.3}}\label{subsec:nilmanifold}

\begin{proof}[Proof of \Cref{lem:nilmanifold}]
Identify the real upper unitriangular Heisenberg group $H_3(\R)$ with $\R^3$ via coordinates $(u, v, w) \leftrightarrow \bigl(\begin{smallmatrix} 1 & u & w \\ 0 & 1 & v \\ 0 & 0 & 1 \end{smallmatrix}\bigr)$, which is contractible.
Left multiplication by $(a, b, c) \in G = H_3(\Z)$ sends $(u, v, w) \mapsto (u + a, v + b, w + c + av)$, which is smooth, free, properly discontinuous, orientation-preserving (Jacobian determinant $1$), and cocompact (reducing $u$, then $v$, then $w$ modulo $1$ gives the compact fundamental domain $[0, 1]^3$).
Hence $N = G \backslash H_3(\R)$ is a closed, connected, oriented, smooth $3$-manifold with $\widetilde{N} = H_3(\R)$ and $\pi_1(N) = G$.

\paragraph{Part \textup{(i)}: Integral homology of $N_a$.}
The normal subgroup $G_a = \ker(G \to H_3(\Z/n\Z))$ consists of all integer matrices $(na, nb, nc)$ ($a, b, c \in \Z$).
In terms of the generators $t = (1,0,0)$, $x = (0,1,0)$, $z = (0,0,-1)$, we have $(t^n)^a (x^n)^b (z^n)^{-(c - nab)} = (na, nb, nc)$, so $G_a = \langle t^n, x^n, z^n \rangle$.
Because $t^{-1} x t = xz$ and $z$ is central, we have $x^{-n} t^{-n} x^n t^n = z^{n^2} = (z^n)^n$ (equivalently $[t^n, x^n] = z^{-n^2}$), so $[G_a, G_a] = \langle z^{n^2} \rangle$ and hence
\[
  H_1(N_a; \Z) \cong G_a / [G_a, G_a] \cong \Z^2 \oplus (\Z/n\Z).
\]
Since $N_a$ is a closed connected oriented $3$-manifold, $H_0(N_a; \Z) \cong H_3(N_a; \Z) \cong \Z$, and Poincar\'e duality together with the Universal Coefficient Theorem yields $H_2(N_a; \Z) \cong H^1(N_a; \Z) \cong \Hom(H_1(N_a; \Z), \Z) \cong \Z^2$ (torsion-free).
Thus $\rho^{\Z}(N_a) = (-1)^1 \log n = -\log n$.

\paragraph{Part \textup{(ii)}: Combinatorial torsion bound $T(N_a) = O(\log n)$.}
By the exact lattice-covolume identity \eqref{eq:exact-lattice-torsion},
\[
  T(N_a) = \rho^{\Z}(N_a) - \sum_{j=0}^{3} (-1)^j h_j(N_a) = -\log n - \sum_{j=0}^{3} (-1)^j h_j(N_a),
\]
where $h_j(N_a) = \log\covol(\Lambda_j(N_a))$ and $\Lambda_j(N_a) = \pi_{\calH_j}(Z_j(N_a)) \subset \calH_j(N_a)$.
It therefore suffices to show that $\abs{h_j(N_a)} = O(\log n)$ for each $j \in \{0, 1, 2, 3\}$.

Identifying $C^j(N_a; \R) = C_j(N_a; \R)$ via the orthonormal simplex basis, let $\Lambda^j(N_a) := \pi_{\calH_j}(Z^j(N_a)) \subset \calH_j(N_a)$ be the orthogonal projection of integer $j$-cocycles.
Because $\calH_j$, $\im\partial_{j+1}$, and $\im\delta^{j-1}$ are mutually orthogonal, $\ip{\pi_{\calH_j} c}{\pi_{\calH_j} z} = \ip{c}{z} \in \Z$ for all $c \in Z^j(N_a)$ and $z \in Z_j(N_a)$, so $\Lambda^j(N_a) \subseteq \Lambda_j(N_a)^\vee$.
Conversely, any $u \in \Lambda_j(N_a)^\vee \subset \calH_j(N_a)$ induces a homomorphism $H_j(N_a; \Z) \to \Z$, which by surjectivity of $H^j(N_a; \Z) \twoheadrightarrow \Hom(H_j(N_a; \Z), \Z)$ is realized by an integer cocycle $c \in Z^j(N_a)$, forcing $u = \pi_{\calH_j} c \in \Lambda^j(N_a)$.
Hence $\Lambda^j(N_a) = \Lambda_j(N_a)^\vee$ and $\covol(\Lambda_j(N_a))\cdot\covol(\Lambda^j(N_a)) = 1$.
Since $\dim \calH_j(N_a) = b_j(N_a) \le 2$ is bounded independently of $a$, Hadamard's inequality and the contraction property $\norm{\pi_{\calH_j} w}_2 \le \norm{w}_2$ imply that $\abs{h_j(N_a)} = O(\log n)$ as soon as we exhibit $b_j(N_a)$ integer $j$-cycles and $b_j(N_a)$ integer $j$-cocycles spanning $\calH_j(N_a)$ whose $\ell^2$-norms are bounded by a fixed polynomial in $n$:
\begin{itemize}
  \item \emph{Degrees $j = 0$ and $j = 3$ ($b_0 = b_3 = 1$):} For $j = 0$, take a single vertex ($0$-cycle, norm $1$) and the constant $1$ $0$-cocycle (norm $O(n^{3/2})$).
  For $j = 3$, take the fundamental $3$-cycle summing all positively oriented $3$-simplices (norm $O(n^{3/2})$) and the indicator $3$-cocycle of a single $3$-simplex (norm $1$).
  \item \emph{Degree $j = 1$ ($b_1 = 2$):} Choose two simplicial loops at $v_0$ in $N$ representing $t, x \in \pi_1(N, v_0) = G$.
  Repeating each loop $n$ times and lifting to $N_a$ yields two integer $1$-cycles $\gamma_1, \gamma_2 \in Z_1(N_a)$ representing $t^n, x^n$ with $\norm{\gamma_1}_2, \norm{\gamma_2}_2 = O(n)$.
  For $1$-cocycles, the left-invariant closed $1$-forms $du$ and $dv$ on $H_3(\R)$ descend to $N$; on $N_a$, the rescaled closed $1$-forms $\omega_1 := n^{-1} du$ and $\omega_2 := n^{-1} dv$ have integral periods on every loop of $N_a$ (evaluating to the identity matrix on $\gamma_1, \gamma_2$).
  Integrating $\omega_r$ ($r \in \{1, 2\}$) over oriented edges gives real $1$-cocycles $\alpha_r$ with $\abs{\alpha_r(e)} = O(1/n)$ uniformly across all edges $e$ of $N_a$.
  Fixing a base vertex $\tilde{v}_0$ of $N_a$, define for every vertex $v$ the fractional part $f_r(v) := \bigl\{\int_{p_v} \omega_r\bigr\} \in [0, 1)$ along any edge path $p_v$ from $\tilde{v}_0$ to $v$ (well-defined because all periods of $\omega_r$ are integers).
  Then $\beta_r := \alpha_r - \delta f_r$ is an \emph{integer} $1$-cocycle cohomologous to $\alpha_r$ over $\R$ (hence pairing to the identity matrix with $\gamma_1, \gamma_2$), and every edge entry satisfies $\abs{\beta_r(e)} \le 1 + O(1/n) = O(1)$, so $\norm{\beta_r}_2 = O(n^{3/2})$.
  \item \emph{Degree $j = 2$ ($b_2 = 2$):} Apply \Cref{prop:flag-duality} to the closed oriented $3$-manifold $N$ (with $\partial N = \varnothing$) to obtain fixed $\Z G$-chain homotopy equivalences $\Phi : C(\widetilde{N})^{3-*} \to C(\widetilde{N})$ and inverse $\Psi : C(\widetilde{N}) \to C(\widetilde{N})^{3-*}$.
  Because $\Phi$ and $\Psi$ are fixed finite matrices over $\Z G$, their reductions $\Phi_a : C^{3-*}(N_a; \Z) \to C_*(N_a; \Z)$ and $\Psi_a : C_*(N_a; \Z) \to C^{3-*}(N_a; \Z)$ have $\ell^2$-operator norms bounded uniformly in $a$ by a constant $M_N$.
  Therefore $\Phi_a(\beta_1), \Phi_a(\beta_2) \in Z_2(N_a)$ span $H_2(N_a; \R)$ with norms $O(n^{3/2})$, and $\Psi_a(\gamma_1), \Psi_a(\gamma_2) \in Z^2(N_a)$ span $H^2(N_a; \R)$ with norms $O(n)$.
\end{itemize}
This yields $\abs{h_j(N_a)} = O(\log n)$ for $0 \le j \le 3$, and hence $T(N_a) = O(\log n)$.
\end{proof}

\section{Exact Equivalence with Determinant Approximation in Dimension Seven}\label{sec:equivalence}

In this section we prove \Cref{thm:equiv}, showing that along any fixed Farber sequence $(X_i)_{i \ge 1}$ of a finitely generated group $G$, rational matrix determinant approximation is unconditionally equivalent to analytic or metric topological torsion approximation for all closed oriented manifolds, and in fact already for closed oriented smooth $7$-manifolds.
Following our top-down layout, we restate \Cref{thm:equiv}, introduce the degreewise spectral error invariance proposition (\Cref{prop:error-invariance}), immediately prove \Cref{thm:equiv} from \Cref{prop:error-invariance}, \Cref{cor:cellular-reduction}, and \Cref{thm:splitting}, and then prove \Cref{prop:error-invariance} via a Courant--Fischer minimax comparison.

\thmequiv*

\begin{proposition}[Degreewise Chain-Homotopy Invariance of Determinant Approximation Errors]\label{prop:error-invariance}
Let $G$ be a discrete group, let $C$ and $D$ be bounded finite-rank based free right $\Z G$-chain complexes that are $\Z G$-chain homotopy equivalent, and let $(X_i)_{i \ge 1}$ be any Farber sequence of nonempty finite left $G$-sets.
Then for every degree $j \in \Z$ (with the convention $\calL_i(0) = \calL_G(0) = 0$ whenever $C_j = 0$ or $C_{j-1} = 0$), both $\calL_G(\partial_{C,j})$ and $\calL_G(\partial_{D,j})$ are finite, and
\[
  \lim_{i \to \infty} \Bigl(\bigl(\calL_i(\partial_{C,j}) - \calL_G(\partial_{C,j})\bigr)
  - \bigl(\calL_i(\partial_{D,j}) - \calL_G(\partial_{D,j})\bigr)\Bigr) = 0.
\]
No assumption that either individual sequence converges is required.
\end{proposition}

\begin{proof}[Proof of \Cref{thm:equiv} assuming \Cref{prop:error-invariance}]
The equivalence between analytic torsion and metric topological torsion in \textup{(ii)} and \textup{(iii)} is immediate from \Cref{thm:bfkm}\textup{(iii)} and \Cref{cor:cellular-reduction}, so it suffices to prove the equivalence for analytic torsion.

\paragraph{Implications $\textup{(i)} \Rightarrow \textup{(ii)} \Rightarrow \textup{(iii)}$.}
Assume \textup{(i)}.
For any closed, connected, oriented Riemannian manifold $M$ with epimorphism $\pi_1(M) \twoheadrightarrow G$, choose a smooth triangulation $K$ via \Cref{thm:triangulation}.
By \Cref{cor:cellular-reduction}, $\bar{M}$ is of determinant class and $\abs{X_i}^{-1}\log T_{\an}(M_i) - \rho^{(2)}_{\an}(\bar{M}; \calN(G)) = T_K(V_i) - T_K(V_\infty) + o(1)$.
Because each combinatorial Laplacian $\Delta_{K,j}$ is a positive semidefinite square matrix over $\Z G \subset \Q G$ (so its positive singular values coincide with its positive eigenvalues), \textup{(i)} implies $T_K(V_i) \to T_K(V_\infty)$, proving \textup{(ii)}.
The implication $\textup{(ii)} \Rightarrow \textup{(iii)}$ is immediate.

\paragraph{Implication $\textup{(iii)} \Rightarrow \textup{(i)}$.}
Assume \textup{(iii)} (or, when $G$ is finitely presented, its restriction to closed connected oriented smooth $7$-manifolds $M$ with $\pi_1(M) \cong G$ and universal cover $\bar{M} = \widetilde{M}$).
For any bounded finite-rank based free right $\Z G$-chain complex $C$, define its \emph{combinatorial torsion approximation error} along $(X_i)$ by the finite sum
\[
  E_i(C) := \sum_{j \in \Z} (-1)^{j+1} \bigl(\calL_i(\partial_{C,j}) - \calL_G(\partial_{C,j})\bigr),
\]
which is finite by \Cref{lem:spectral}\textup{(ii)} (for complexes supported in nonnegative degrees, only $j \ge 1$ is nonzero).
We record four properties of $E_i$:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Chain-homotopy invariance:} If $C \simeq D$ over $\Z G$, then $E_i(C) - E_i(D) \to 0$ as $i \to \infty$, by \Cref{prop:error-invariance} summed over the finitely many degrees $j$.
  \item \emph{Additivity:} $E_i(C \oplus D) = E_i(C) + E_i(D)$.
  \item \emph{Odd-dimensional duality invariance:} For any odd integer $d$, $E_i(C^{d-*}) = E_i(C)$.
  Indeed, the degree-$j$ differential of $C^{d-*}$ is the $\Z G$-adjoint $\partial_{C,\, d+1-j}^*$ (up to sign), and $(-1)^{j+1} = (-1)^{(d+1-j)+1}$ because $d$ is odd.
  For any matrix $B \in M_{p \times q}(\Z G)$, we have $\calL_i(B^*) = \calL_i(B)$ (as $B_{V_i}^*$ and $B_{V_i}$ share the same positive singular values), and $\calL_G(B^*) = \calL_G(B)$: by cyclicity of $\tau_{V_\infty}$, $\tau_{V_\infty}((B_{V_\infty}^* B_{V_\infty})^k) = \tau_{V_\infty}((B_{V_\infty} B_{V_\infty}^*)^k)$ for all $k \ge 1$, so by uniform approximation on $[0, R]$ of any $f \in C([0, R])$ with $f(0) = 0$ by polynomials in $t^2$ without constant term, the restrictions of $\mu_{|B_{V_\infty}|}$ and $\mu_{|B_{V_\infty}^*|}$ to $(0, R]$ are identical Borel measures.
  \item \emph{Agreement with the triangulation error:} For a closed oriented smoothly triangulated manifold $(M, K)$ with regular $G$-cover $\bar{M}$, the orthogonal Laplacian decomposition \eqref{eq:laplacian-to-diff} (on both $V_i$ and $V_\infty$) gives $E_i(C(\bar{M})) = T_K(V_i) - T_K(V_\infty)$.
\end{enumerate}

Now let $K$ be any finite connected CW complex of dimension at most $3$ equipped with an epimorphism $\pi_1(K) \twoheadrightarrow G$ (assuming $\pi_1(K) \cong G$ in the finitely presented case).
Apply \Cref{thm:splitting} with $k = 8 \ge \max(6, 2\cdot 3 + 2)$ to obtain a closed, connected, oriented, smooth $7$-manifold $M$ with $\pi_1(M) \cong \pi_1(K)$, a smooth triangulation $T_M$, and $C(\bar{M}) \simeq C(\bar{K}) \oplus C(\bar{K})^{7-*}$.
Equipping $M$ with any fixed Riemannian metric, hypothesis \textup{(iii)}, \Cref{cor:cellular-reduction}, and properties \textup{(a)}--\textup{(d)} yield
\[
  0 \xleftarrow{\;i \to \infty\;} \frac{\log T_{\an}(M_i)}{\abs{X_i}} - \rho^{(2)}_{\an}(\bar{M}; \calN(G))
  = E_i\bigl(C(\bar{M})\bigr) + o(1)
  = 2 E_i\bigl(C(\bar{K})\bigr) + o(1),
\]
and therefore $\lim_{i \to \infty} E_i(C(\bar{K})) = 0$.

Next, let $A \in M_{p \times q}(\Z G)$ be any rectangular integer group-ring matrix.
Choose a finite generating set of $G$ of size $s$, and let $K_0$ be a wedge of $s$ circles with the natural epimorphism $\pi_1(K_0) \twoheadrightarrow G$; in the finitely presented case, instead take $K_0$ to be the finite presentation $2$-complex of $G$, so $\pi_1(K_0) \cong G$.
In either case, $K_0$ is a finite connected CW complex of dimension at most $2$.
Form $K' := K_0 \vee \bigvee_{r=1}^{p} S^2_r$ by wedging $p$ copies of $S^2$ at the basepoint $x_0$, and attach $q$ copies of $3$-cells $e^3_1, \dots, e^3_q$ whose attaching maps realize the $q$ columns of $A$: for each column $c \in \{1, \dots, q\}$, connect the basepoint lift $\tilde{x}_0 \in \bar{K}_0$ to $g^{-1}\tilde{x}_0$ along cellular paths in the $1$-skeleton $\bar{K}_0^{(1)}$, wrap around each lifted sphere $g^{-1}\widetilde{S}^2_r$ with degree equal to the $(r, c)$-entry coefficient of $g$ in $A$, form the based pinch-sum in $\bar{K}'$, and project to $K'$.
As in \Cref{sec:counterexample}, this produces a finite connected $3$-dimensional CW complex $K$ with $\pi_1(K) \cong \pi_1(K_0)$ whose attaching maps miss the interiors of all $2$-cells of $\bar{K}_0$, so
\[
  C(\bar{K}) = C(\bar{K}_0) \oplus \bigl(0 \to (\Z G)^q \xrightarrow{\;A\;} (\Z G)^p \to 0\bigr)
\]
with the added summand in degrees $3 \to 2$.
Since $(-1)^{3+1} = +1$ and both $K$ and $K_0$ have dimension at most $3$, the preceding paragraph gives
\[
  \calL_i(A) - \calL_G(A) = E_i\bigl(C(\bar{K})\bigr) - E_i\bigl(C(\bar{K}_0)\bigr) \xrightarrow{\;i \to \infty\;} 0.
\]

Finally, let $A \in M_{p \times q}(\Q G)$ be an arbitrary rational matrix, and pick a positive integer $N \ge 1$ such that $B := N A \in M_{p \times q}(\Z G)$.
Writing $\calL_{V_i} := \calL_i$ and $\calL_{V_\infty} := \calL_G$, rescaling $B_V$ by $N^{-1}$ shifts every positive singular value logarithm by $-\log N$ without changing the spectral mass on $(0, \infty)$, so for every $V \in \{V_i, V_\infty\}$,
\[
  \calL_V(A) = \calL_V(B) - (\log N)\,\mu_{|B_V|}\bigl((0, \infty)\bigr)
  = \calL_V(B) - (\log N)\bigl(q - \mu_{|B_V|}(\{0\})\bigr).
\]
We just proved $\calL_i(B) \to \calL_G(B)$, and \Cref{lem:spectral}\textup{(iii)} gives $\mu_{|B_{V_i}|}(\{0\}) \to \mu_{|B_{V_\infty}|}(\{0\})$.
Hence $\calL_i(A) \to \calL_G(A)$, establishing \textup{(i)}.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{prop:error-invariance}}{Proposition 7.1}}\label{subsec:error-invariance}

\begin{proof}[Proof of \Cref{prop:error-invariance}]
Fix $j \in \Z$.
(If $C_j = 0$ or $C_{j-1} = 0$, we take $\mu_{C,i}$ and $\mu_C$ to have zero mass on $(0, \infty)$, for which \Cref{lem:spectral} holds trivially, and similarly for $D$.)
Write $\mu_{C,i} := \mu_{|\partial_{C,j,i}|}$, $\mu_C := \mu_{|\partial_{C,j,\infty}|}$, and similarly $\mu_{D,i}, \mu_D$.
By \Cref{lem:spectral}, there exist constants $R > 1$ and $C_0 > 0$ depending only on $(C, D, j)$ such that all four families of measures are supported in $[0, R]$, $\calL_G(\partial_{C,j})$ and $\calL_G(\partial_{D,j})$ are finite, the uniform tail bounds
\begin{equation}\label{eq:unif-small-sv}
  N_{C,i}(t) := \mu_{C,i}\bigl((0, t]\bigr) \le \frac{C_0}{\abs{\log t}},
  \qquad
  N_{D,i}(t) := \mu_{D,i}\bigl((0, t]\bigr) \le \frac{C_0}{\abs{\log t}}
  \qquad (0 < t < 1)
\end{equation}
hold for all $i \ge 1$, and for every fixed $\eps \in (0, 1)$, the $\eps$-truncated logarithmic determinants
\[
  \calL_i^\eps(\partial_{C,j}) := \int_{(0, R]} \log\max(t, \eps)\, d\mu_{C,i}(t),
  \qquad
  \calL_G^\eps(\partial_{C,j}) := \int_{(0, R]} \log\max(t, \eps)\, d\mu_C(t)
\]
(and analogously for $D$) satisfy $\lim_{i \to \infty} \calL_i^\eps(\partial_{C,j}) = \calL_G^\eps(\partial_{C,j})$ and $\lim_{i \to \infty} \calL_i^\eps(\partial_{D,j}) = \calL_G^\eps(\partial_{D,j})$.

\paragraph{Step 1: Spectral minimax comparison of $N_{C,i}$ and $N_{D,i}$.}
Fix $\Z G$-chain homotopy equivalences $F : C \to D$ and $H : D \to C$ together with chain homotopies $S, T$ satisfying $HF - \id_C = \partial_C S + S \partial_C$ and $FH - \id_D = \partial_D T + T \partial_D$.
Let $K \ge 1$ be a constant, independent of $i$, upper-bounding the operator norms of $F_i, H_i, S_i, T_i$ in every degree.
Set $t_0 := (2K)^{-1}$ and $c := 2K^2 \ge 2$.
We claim that for every $i \ge 1$ and every $t \in (0, t_0]$,
\begin{equation}\label{eq:minimax-compare}
  N_{C,i}(t) \le N_{D,i}(ct),
  \qquad
  N_{D,i}(t) \le N_{C,i}(ct).
\end{equation}
To prove the first inequality, let $W_{C,i}(t) \subseteq C_{i,j} \otimes \C$ be the subspace spanned by the right singular vectors of $\partial_{C,j,i}$ with singular values in $(0, t]$, so $\dim W_{C,i}(t) = \abs{X_i} N_{C,i}(t)$.
Every vector $v \in W_{C,i}(t)$ satisfies $v \perp \ker(\partial_{C,j,i})$ and $\norm{\partial_{C,j,i} v} \le t \norm{v}$.
Because $\partial_{C,j+1,i} S_{j,i} v \in \im(\partial_{C,j+1,i}) \subseteq \ker(\partial_{C,j,i})$, we have
\[
  \dist\bigl(H_{j,i} F_{j,i} v,\, \ker\partial_{C,j,i}\bigr)
  = \dist\bigl(v + S_{j-1,i} \partial_{C,j,i} v,\, \ker\partial_{C,j,i}\bigr)
  \ge \norm{v} - K t \norm{v} = (1 - Kt)\norm{v}.
\]
On the other hand, since $H_i$ is a chain map, $H_{j,i}(\ker\partial_{D,j,i}) \subseteq \ker\partial_{C,j,i}$, so for every $u \in \ker\partial_{D,j,i}$,
\[
  \dist\bigl(H_{j,i} F_{j,i} v,\, \ker\partial_{C,j,i}\bigr)
  \le \norm{H_{j,i} F_{j,i} v - H_{j,i} u}
  \le K \norm{F_{j,i} v - u}.
\]
Taking the infimum over $u \in \ker\partial_{D,j,i}$ yields $K\,\dist(F_{j,i} v, \ker\partial_{D,j,i}) \ge (1 - Kt)\norm{v}$.
Let $P_D^\perp$ be the orthogonal projection onto $(\ker\partial_{D,j,i})^\perp$, and put $w := P_D^\perp F_{j,i} v$.
Since $t \le (2K)^{-1}$, we obtain
\[
  \norm{w} = \dist\bigl(F_{j,i} v,\, \ker\partial_{D,j,i}\bigr) \ge \frac{1 - Kt}{K}\norm{v} \ge \frac{1}{2K}\norm{v},
\]
and therefore $P_D^\perp F_{j,i}$ is injective on $W_{C,i}(t)$.
Moreover,
\[
  \norm{\partial_{D,j,i} w} = \norm{\partial_{D,j,i} F_{j,i} v}
  = \norm{F_{j-1,i} \partial_{C,j,i} v} \le K t \norm{v} \le 2 K^2 t \norm{w} = c t \norm{w}.
\]
Thus $P_D^\perp F_{j,i}(W_{C,i}(t)) \subseteq (\ker\partial_{D,j,i})^\perp$ is a subspace of dimension $\abs{X_i} N_{C,i}(t)$ on which
\[
  \ip{\partial_{D,j,i}^* \partial_{D,j,i} w}{w} \le (ct)^2 \norm{w}^2.
\]
By the Courant--Fischer min-max theorem applied to $\partial_{D,j,i}^* \partial_{D,j,i}$ on $(\ker\partial_{D,j,i})^\perp$, we obtain $\abs{X_i} N_{C,i}(t) \le \abs{X_i} N_{D,i}(ct)$, proving the first inequality in \eqref{eq:minimax-compare}.
Exchanging the roles of $C$ and $D$ proves the second.

\paragraph{Step 2: Uniform cancellation of logarithmic truncation tails.}
For every $\eps \in (0, \min(t_0, c^{-1}))$, define the nonnegative truncation remainders
\[
  R_{C,i}(\eps) := \calL_i^\eps(\partial_{C,j}) - \calL_i(\partial_{C,j})
  = \int_{(0, \eps]} \log\frac{\eps}{t}\, d\mu_{C,i}(t)
  = \int_{0}^{\eps} N_{C,i}(s)\,\frac{ds}{s},
\]
where the last equality follows from $\log(\eps/t) = \int_t^\eps s^{-1}\, ds$ and Tonelli's theorem, and define $R_{D,i}(\eps)$ identically.
By \eqref{eq:minimax-compare}, the change of variables $u = cs$, monotonicity of $N_{D,i}$, and \eqref{eq:unif-small-sv},
\begin{align*}
  R_{C,i}(\eps) &\le \int_{0}^{\eps} N_{D,i}(cs)\,\frac{ds}{s}
  = \int_{0}^{c\eps} N_{D,i}(u)\,\frac{du}{u} \\
  &= R_{D,i}(\eps) + \int_{\eps}^{c\eps} N_{D,i}(u)\,\frac{du}{u}
  \le R_{D,i}(\eps) + (\log c)\, N_{D,i}(c\eps)
  \le R_{D,i}(\eps) + \frac{C_0 \log c}{\abs{\log(c\eps)}}.
\end{align*}
By symmetry, $\abs{R_{C,i}(\eps) - R_{D,i}(\eps)} \le C_0 (\log c) / \abs{\log(c\eps)}$ uniformly for all $i \ge 1$.

On the infinite side, let $R_{C,G}(\eps) := \calL_G^\eps(\partial_{C,j}) - \calL_G(\partial_{C,j}) = \int_{(0,\eps]} \log(\eps/t)\, d\mu_C(t)$ and similarly $R_{D,G}(\eps)$.
Since $0 \le \log(\eps/t) \le -\log t$ on $(0, \eps]$ and $-\log t \in L^1((0, 1), d\mu_C)$ by \Cref{lem:spectral}\textup{(ii)}, dominated convergence gives $\lim_{\eps \downarrow 0} R_{C,G}(\eps) = \lim_{\eps \downarrow 0} R_{D,G}(\eps) = 0$.
Finally, rewrite
\begin{align*}
  \bigl(\calL_i(\partial_{C,j}) - \calL_G(\partial_{C,j})\bigr) &- \bigl(\calL_i(\partial_{D,j}) - \calL_G(\partial_{D,j})\bigr) \\
  &= \bigl(\calL_i^\eps(\partial_{C,j}) - \calL_G^\eps(\partial_{C,j})\bigr)
   - \bigl(\calL_i^\eps(\partial_{D,j}) - \calL_G^\eps(\partial_{D,j})\bigr) \\
  &\quad - \bigl(R_{C,i}(\eps) - R_{D,i}(\eps)\bigr)
   + \bigl(R_{C,G}(\eps) - R_{D,G}(\eps)\bigr).
\end{align*}
For every fixed $\eps \in (0, \min(t_0, c^{-1}))$, taking $\limsup_{i \to \infty}$ eliminates the first two differences by \Cref{lem:spectral}\textup{(iii)}, leaving
\[
  \limsup_{i \to \infty} \abs{\bigl(\calL_i(\partial_{C,j}) - \calL_G(\partial_{C,j})\bigr) - \bigl(\calL_i(\partial_{D,j}) - \calL_G(\partial_{D,j})\bigr)}
  \le \frac{C_0 \log c}{\abs{\log(c\eps)}} + R_{C,G}(\eps) + R_{D,G}(\eps).
\]
Letting $\eps \downarrow 0$ completes the proof.
\end{proof}

\section{Concluding Remarks and Open Problems}\label{sec:concluding}

Our results resolve L\"uck's approximation conjectures for analytic, topological, and integral torsion on general closed oriented manifolds (\cite[Conjectures~8.2, 8.3, and~8.9]{Lueck16}) in the negative, remove the $L^2$-acyclicity hypothesis from L\"uck's transfer theorem (\cite[Theorem~8.5 and Remark~8.6]{Lueck16}), and establish an exact equivalence between rational determinant approximation and closed $7$-manifold torsion approximation along arbitrary Farber sequences.
At the same time, our methods delineate sharply where the obstruction lies and highlight three fundamental questions that remain completely open.

\paragraph{The asphericity barrier.}
The manifold $M$ constructed in \Cref{thm:main} is $L^2$-acyclic, closed, connected, oriented, and smooth, with $\pi_1(M) \cong H_3(\Z)$, yet it is inherently \emph{non-aspherical}: thickening a $3$-dimensional complex $K$ into an $8$-dimensional manifold $W$ with boundary $M = \partial W$ produces a nonzero fundamental class in $H_7(M; \Z) \cong \Z$ alongside nontrivial higher homotopy groups (in particular, $\pi_2(M) \cong H_2(\widetilde{M}; \Z) \cong \Z G / A\Z G$ is nonzero via augmentation).
More generally, any closed aspherical manifold $M$ with $\pi_1(M) = H_3(\Z)$ must have dimension $3$ (the cohomological dimension of $H_3(\Z)$), where the nilmanifold $N = H_3(\Z) \backslash H_3(\R)$ satisfies $n^{-3}\rho^{\Z}(N_a) = -n^{-3}\log n \to 0 = \rho^{(2)}(\widetilde{N}; \calN(G))$ and $n^{-3} T(N_a) = O(n^{-3}\log n) \to 0$ (\Cref{lem:nilmanifold}).
Thus our construction leaves L\"uck's flagship conjecture for closed \emph{aspherical} manifolds completely untouched.

\begin{openproblem}[Closed Aspherical Manifolds {\cite[Conjecture~11.1(5)]{Lueck16}}]\label{prob:aspherical}
Does there exist a closed aspherical Riemannian manifold $M$ (of odd dimension $d = 2\ell + 1$) with residually finite fundamental group $G = \pi_1(M)$ and a normal residual chain $(G_i)_{i \ge 0}$ for which normalized analytic or topological torsion fails to converge to $\rho^{(2)}_{\an}(\widetilde{M}; \calN(G))$, or middle-dimensional integral homology torsion $\log\abs{\Tor_{\Z} H_\ell(M_i; \Z)} / [G : G_i]$ fails to converge to $(-1)^\ell \rho^{(2)}_{\an}(\widetilde{M}; \calN(G))$?
In particular, does Conjecture~11.1(5) hold for all closed aspherical manifolds with nilpotent or polycyclic fundamental group?
\end{openproblem}

\paragraph{Minimal counterexample dimension.}
Because analytic and metric topological torsion vanish identically in every even dimension for closed oriented manifolds, and in dimension $d = 1$ every closed connected manifold is $S^1$ (for which $\pi_1(S^1) = \Z$ satisfies torsion approximation unconditionally), counterexamples to \cite[Conjectures~8.2 and~8.3]{Lueck16} can only occur in odd dimensions $d \in \{3, 5, 7, \dots\}$.
Our thickening construction requires $d + 1 \ge 2r + 2$ for a $3$-complex ($r = 3$), which yields $d = 7$ as the minimal dimension achievable by \Cref{thm:splitting}.
Note that if a counterexample matrix $A \in \Z G$ could be realized in a $2$-dimensional CW complex (as a degree $2 \to 1$ differential rather than $3 \to 2$), then $r = 2$ would give $d + 1 = 6$, yielding a closed oriented $5$-manifold; however, realizing a prescribed element $A \in \Z G$ in degree $2 \to 1$ alters the fundamental group presentation.
Determining whether closed $3$-manifolds or closed $5$-manifolds can violate Conjectures~8.2, 8.3, or~8.9 remains open.

\begin{openproblem}[Low-Dimensional Counterexamples]\label{prob:low-dim}
Do there exist closed, connected, oriented smooth $3$-manifolds or $5$-manifolds (with $L^2$-acyclic regular coverings) refuting \cite[Conjectures~8.2, 8.3, or~8.9]{Lueck16}?
\end{openproblem}

\paragraph{Positive characterization of groups satisfying torsion approximation.}
\Cref{thm:equiv} reduces analytic and topological torsion approximation for closed oriented manifolds over any finitely generated group $G$ completely to rational matrix determinant approximation along a fixed Farber sequence $(X_i)$.
For $G = \Z$, determinant approximation holds unconditionally~\cite[Theorem~8.11(3)]{Lueck16}, whereas for $G = H_3(\Z)$ and $\SL_k(\Z)$ ($k \ge 3$), \Cref{thm:heisenberg} and \cite{Kammeyer26} show that it fails even along prime-power congruence chains.
Unconditionally identifying the full class of finitely generated residually finite groups for which determinant approximation---and hence, by \Cref{thm:equiv}, closed $7$-manifold torsion approximation---holds remains a central challenge.

\begin{openproblem}[Unconditional Determinant Approximation for $\Z^d$]\label{prob:zd}
Can rational matrix determinant approximation (and therefore, by \Cref{thm:equiv}, analytic and topological torsion approximation for all closed oriented manifolds with $\pi_1(M) \twoheadrightarrow \Z^d$ without $L^2$-acyclicity) be proved unconditionally along every Farber sequence of $\Z^d$ ($d \ge 2$), without invoking external Diophantine conjectures?
\end{openproblem}

\section*{Acknowledgments}
We thank the researchers whose foundational work on $L^2$-invariants, smooth thickenings, and analytic torsion made this paper possible.
\paragraph{AI Usage Disclosure.}
Automated mathematical reasoning agents (large language models) and symbolic/numerical verification scripts were used during proof exploration, modular lemma checking, exact finite-quotient verification of \Cref{thm:heisenberg}, and manuscript drafting and cross-review, under full human mathematical supervision and responsibility.

\begingroup
\linespread{0.96}\small
\bibliographystyle{alpha}
\bibliography{refs}

\newcommand{\etalchar}[1]{$^{#1}$}
\begin{thebibliography}{BFKM96}

\bibitem[ABB{\etalchar{+}}17]{ABBGNR17}
Mikl{\'o}s Ab{\'e}rt, Nicolas Bergeron, Ian Biringer, Tsachik Gelander, Nikolay
  Nikolov, Jean Raimbault, and Iddo Samet.
\newblock On the growth of {$L^2$}-invariants for sequences of lattices in
  {Lie} groups.
\newblock {\em Annals of Mathematics}, 185(3):711--790, 2017.

\bibitem[BCF{\etalchar{+}}21]{BokorEtAl21}
Imre Bokor, Diarmuid Crowley, Stefan Friedl, Fabian Hebestreit, Daniel
  Kasprowski, Markus Land, and Johnny Nicholson.
\newblock Connected sum decompositions of high-dimensional manifolds.
\newblock In {\em 2019--20 {MATRIX} Annals}, volume~4 of {\em MATRIX Book
  Series}, pages 5--30. Springer, 2021.
\newblock Preprint version available at arXiv:1909.02628.

\bibitem[BFKM96]{BFKM96}
Dan Burghelea, Leonid Friedlander, Thomas Kappeler, and Patrick McDonald.
\newblock Analytic and {Reidemeister} torsion for representations in finite
  type {Hilbert} modules.
\newblock {\em Geometric and Functional Analysis}, 6(5):751--859, 1996.
\newblock Preprint version available at arXiv:dg-ga/9502001.

\bibitem[BV13]{BergeronVenkatesh13}
Nicolas Bergeron and Akshay Venkatesh.
\newblock The asymptotic growth of torsion homology for arithmetic groups.
\newblock {\em Journal of the Institute of Mathematics of Jussieu},
  12(2):391--447, 2013.

\bibitem[Che79]{Cheeger79}
Jeff Cheeger.
\newblock Analytic torsion and the heat equation.
\newblock {\em Annals of Mathematics}, 109(2):259--321, 1979.

\bibitem[CM92]{CareyMathai92}
Alan~L. Carey and Varghese Mathai.
\newblock {$L^2$}-torsion invariants.
\newblock {\em Journal of Functional Analysis}, 110:377--409, 1992.

\bibitem[Dod77]{Dodziuk77}
J{\'o}zef Dodziuk.
\newblock De {Rham--Hodge} theory for {$L^2$}-cohomology of infinite coverings.
\newblock {\em Topology}, 16(2):157--165, 1977.

\bibitem[ES05]{ElekSzabo05}
G{\'a}bor Elek and Endre Szab{\'o}.
\newblock Hyperlinearity, essentially free actions and {$L^2$}-invariants.
  {The} sofic property.
\newblock {\em Mathematische Annalen}, 332(2):421--441, 2005.

\bibitem[Far98]{Farber98}
Michael Farber.
\newblock Geometry of growth: approximation theorems for {$L^2$} invariants.
\newblock {\em Mathematische Annalen}, 311(2):335--375, 1998.

\bibitem[FK52]{FugledeKadison52}
Bent Fuglede and Richard~V. Kadison.
\newblock Determinant theory in finite factors.
\newblock {\em Annals of Mathematics}, 55(3):520--530, 1952.

\bibitem[GS91]{GromovShubin91}
Mikhael Gromov and Mikhail~A. Shubin.
\newblock Von {Neumann} spectra near zero.
\newblock {\em Geometric and Functional Analysis}, 1(4):375--404, 1991.

\bibitem[HJ26]{HeJian26VPoly}
Kun He and Wenjie Jian.
\newblock Determinant approximation in virtually polycyclic groups: A complete
  dichotomy and exact {Heisenberg} limits.
\newblock Preprint, \url{https://github.com/yyxxddjj/math-preprints}, December
  2026.

\bibitem[Kam19]{Kammeyer19}
Holger Kammeyer.
\newblock {\em Introduction to {$\ell^2$}-Invariants}, volume 2247 of {\em
  Lecture Notes in Mathematics}.
\newblock Springer, Cham, 2019.

\bibitem[Kam26]{Kammeyer26}
Holger Kammeyer.
\newblock A counterexample to the determinant approximation conjecture.
\newblock arXiv:2609.15567 [math.GR], 2026.

\bibitem[KKL25]{KirsteinKremerLueck25}
Daniel Kirstein, Christian Kremer, and Wolfgang L{\"u}ck.
\newblock Some problems and conjectures about {$L^2$}-invariants.
\newblock In {\em Geometry and Topology of Aspherical Manifolds}, volume 816 of
  {\em Contemporary Mathematics}, pages 3--43. American Mathematical Society,
  Providence, RI, 2025.

\bibitem[L{\^e}18]{Le18}
Thang T.~Q. L{\^e}.
\newblock Growth of homology torsion in finite coverings and hyperbolic volume.
\newblock {\em Annales de l'Institut Fourier}, 68(2):611--645, 2018.

\bibitem[Lot92]{Lott92}
John Lott.
\newblock Heat kernels on covering spaces and topological invariants.
\newblock {\em Journal of Differential Geometry}, 35(2):471--510, 1992.

\bibitem[LS99]{LueckSchick99}
Wolfgang L{\"u}ck and Thomas Schick.
\newblock {$L^2$}-torsion of hyperbolic manifolds of finite volume.
\newblock {\em Geometric and Functional Analysis}, 9:518--567, 1999.

\bibitem[L{\"u}c94]{Lueck94}
Wolfgang L{\"u}ck.
\newblock Approximating {$L^2$}-invariants by their finite-dimensional
  analogues.
\newblock {\em Geometric and Functional Analysis}, 4(4):455--481, 1994.

\bibitem[L{\"u}c02]{Lueck02}
Wolfgang L{\"u}ck.
\newblock {\em {$L^2$}-Invariants: Theory and Applications to Geometry and
  {$K$}-Theory}, volume~44 of {\em Ergebnisse der Mathematik und ihrer
  Grenzgebiete. 3. Folge}.
\newblock Springer-Verlag, Berlin, 2002.

\bibitem[L{\"u}c13]{Lueck13}
Wolfgang L{\"u}ck.
\newblock Approximating {$L^2$}-invariants and homology growth.
\newblock {\em Geometric and Functional Analysis}, 23(2):622--663, 2013.

\bibitem[L{\"u}c16]{Lueck16}
Wolfgang L{\"u}ck.
\newblock Approximating {$L^2$}-invariants by their classical counterparts.
\newblock {\em EMS Surveys in Mathematical Sciences}, 3(2):269--344, 2016.

\bibitem[Mar25]{Martelli16}
Bruno Martelli.
\newblock An introduction to geometric topology.
\newblock 4th edition,
  \url{https://people.dm.unipi.it/martelli/Geometric_topology.pdf} (first
  posted as arXiv:1610.02592 [math.GT], 2016), 2025.

\bibitem[Mat92]{Mathai92}
Varghese Mathai.
\newblock {$L^2$}-analytic torsion.
\newblock {\em Journal of Functional Analysis}, 107(2):369--386, 1992.

\bibitem[Mil66]{Milnor66}
John Milnor.
\newblock {Whitehead} torsion.
\newblock {\em Bulletin of the American Mathematical Society}, 72(3):358--426,
  1966.

\bibitem[M{\"u}l78]{Mueller78}
Werner M{\"u}ller.
\newblock Analytic torsion and {$R$}-torsion of {Riemannian} manifolds.
\newblock {\em Advances in Mathematics}, 28(3):233--305, 1978.

\bibitem[Rai12]{Raimbault12}
Jean Raimbault.
\newblock Exponential growth of torsion in abelian coverings.
\newblock {\em Algebraic \& Geometric Topology}, 12(3):1331--1372, 2012.

\bibitem[RS71]{RaySinger71}
Daniel~B. Ray and Isadore~M. Singer.
\newblock {$R$}-torsion and the {Laplacian} on {Riemannian} manifolds.
\newblock {\em Advances in Mathematics}, 7(2):145--210, 1971.

\bibitem[Sch01]{Schick01}
Thomas Schick.
\newblock {$L^2$}-determinant class and approximation of {$L^2$}-{Betti}
  numbers.
\newblock {\em Transactions of the American Mathematical Society},
  353(8):3247--3265, 2001.

\bibitem[SW02]{SilverWilliams02}
Daniel~S. Silver and Susan~G. Williams.
\newblock {Mahler} measure, links and homology growth.
\newblock {\em Topology}, 41(5):979--991, 2002.

\bibitem[Wal66]{Wall66}
C.~T.~C. Wall.
\newblock Classification problems in differential topology. {IV}.
  {Thickenings}.
\newblock {\em Topology}, 5(1):73--94, 1966.

\bibitem[Whi40]{Whitehead40}
J.~H.~C. Whitehead.
\newblock On {$C^1$}-complexes.
\newblock {\em Annals of Mathematics}, 41(4):809--824, 1940.

\end{thebibliography}
\endgroup

\end{document}